\PassOptionsToPackage{unicode,hypertexnames=false}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
  a4paper,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{mathrsfs,bm}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
  \DeclareTextSymbolDefault{\textsection}{OMS}
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[expansion=false]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=25mm]{geometry}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{etoolbox}\makeatletter\patchcmd{\l@section}{1.5em}{3.2em}{}{}\patchcmd{\l@section}{1.0em}{0.6em}{}{}\makeatother
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Equivariant Iwasawa determinants: existence, finite specialization, and relative uniqueness},
  pdfauthor={requirebuzz},
  hidelinks,
  pdfcreator={LaTeX}}

\definecolor{ink}{HTML}{144961}
\usepackage{amsthm,fancyhdr}
\newcommand{\beginpaperpart}[1]{\clearpage\part{#1}\setcounter{section}{0}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\OO}{\mathcal O}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\FF}{\mathbf F}
\newcommand{\QG}{\mathcal Q}
\newcommand{\J}{\mathcal J}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\IBr}{\operatorname{IBr}}
\newcommand{\SK}{\mathrm{SK}_1}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Mat}{\operatorname{Mat}}

\newcommand{\Art}{\mathcal D}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}

\newcommand{\A}{\mathcal A}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\nr}{\operatorname{nr}}
\newcommand{\ver}{\operatorname{ver}}
\newcommand{\tr}{\operatorname{tr}}
\title{Equivariant Iwasawa determinants: existence, finite specialization, and relative uniqueness}
\author{Requirebuzz}
\date{30 December 2026}
\begin{document}\renewcommand{\labelitemi}{\ensuremath{\bullet}}\maketitle
\begin{abstract}We study existence of equivariant Iwasawa determinant classes with prescribed reduced norm and relative boundary, their finite specialization, and relative uniqueness. For odd primes, we treat the one-dimensional equivariant Iwasawa main conjecture in the formulation of Johnston--Nickel and its finite-layer consequence for the prescribed sign of the equivariant Tamagawa number conjecture at nonpositive Tate twists. At the prime two, we construct a single class with the prescribed Artin reduced norm and integral boundary for totally real one-dimensional towers, using the truncated ordinary global dual complex and its real-place correction. Neither existence argument assumes the vanishing of the cyclotomic $\mu$-invariant. We prove relative uniqueness when the Iwasawa group has open centre. For groups with an open normal $p$-adic lattice we also study the dependence of the prime-to-$p$ ambiguity on the finite action and on the coefficient field. The finite-layer consequence stated here is at odd primes.\end{abstract}

\section*{Introduction and scope}
\addcontentsline{toc}{section}{Introduction and scope}
The four parts address existence and relative uniqueness for the same pair of invariants, and finite specialization where applicable. The first part considers existence of a class with prescribed reduced norm and relative boundary for an arithmetic extension, and a consequent finite-layer specialization. The second asks how many classes can realize a prescribed pair, in a separate algebraic setting. The third determines more precisely how the ambiguity can depend on the finite action and on the coefficient field. The fourth proves existence at the prime two with the ordinary integral boundary. The arithmetic existence arguments do not depend on the relative uniqueness or coefficient-descent arguments.
 
For a coefficient ring $\mathcal O$ and a group $G$ with semisimple total quotient algebra $\mathcal Q$, a nonempty fibre of the pair of invariants is a torsor under the common kernel studied in Part II (Theorem~\ref{U:main} and Section~\ref{U:sec:base}). Existence in Parts I and IV can be combined with relative uniqueness in the open-centre setting of Part II. This means uniqueness for the pair, not vanishing of the full reduced-norm kernel. In particular, vanishing of the prime-to-$p$ ambiguity after enlarging coefficients in Part III does not imply vanishing over the original coefficient ring or settle the noncentral $p$-primary part. The case $\ell=2\ne p$ in Part III is distinct from arithmetic existence at $p=2$ in Part IV.

\paragraph{Version and provenance.}
The existence and finite specialization argument first appeared in the research-site note
\href{https://requirebuzz.github.io/results/integral-iwasawa-determinants/}{\emph{Integral Determinants in Equivariant Iwasawa Theory}}.
The algebraic starting point appeared in
\href{https://requirebuzz.github.io/results/iwasawa-relative-uniqueness/}{\emph{Relative Uniqueness for Iwasawa Algebras}}.
Part III adds the follow-up on sharp exponents, coefficient descent, and dimension thresholds. Part IV adds the proof first published in the research-site note
\href{https://requirebuzz.github.io/results/two-adic-equivariant-iwasawa-main-conjecture/}{\emph{Integral existence in the two-adic equivariant Iwasawa main conjecture}}.
This version preserves the scope of the finite specialization in Part I and does not replace the research-site first editions.

\tableofcontents
\beginpaperpart{Arithmetic existence and finite specialization}

Part I treats odd primes. Its arithmetic existence statement A and its finite-layer consequence B are distinct from the relative uniqueness statement in Part II and the dyadic existence theorem in Part IV.

\section{Main statements and
dependence}\label{E:main-statements-and-dependence}

\textbf{A. Existence theorem.} Let \(p\) be odd, \(K\) a
totally real number field and \(\mathcal L/K\) a totally real Galois
extension containing the cyclotomic \(\mathbf Z_p\)-extension
\(K_\infty\), finite over it and ramified at only finitely many places.
Put \(G=\operatorname{Gal}(\mathcal L/K)\),
\(\Lambda=\mathbf Z_p[[G]]\), and let \(\mathcal Q\) be its total
quotient algebra. For every finite \(S\) containing infinity and
ramification, the conclusion is \[
 \exists\zeta_S\in K_1(\mathcal Q),\qquad
 \partial\zeta_S=-[C_S],\qquad \operatorname{nr}(\zeta_S)=\Phi_S .
 \tag{A}
\] The normalization is precisely {[}JN, Conjecture 5.4{]}. In
particular \(C_S\) is the shifted compact complex in (5.2) there, and
\(\Phi_S\) is a central unit in the total algebra defined by all the
\(p\)-adic Artin functions. Uniqueness and vanishing of \(SK_1\) are
outside this statement.

\textbf{B. Finite-layer consequence.} Let \(L/K\) be a finite Galois
CM extension of a totally real field. Write
\(G_L=\operatorname{Gal}(L/K)\) and let \(j\) be complex conjugation.
For every odd prime \(p\) and integer \(r\le0\), put
\(e_r=(1-(-1)^r j)/2\). The conclusion is \[
 T\Omega_p(L/K,r)=0\quad\text{in}\quad
 K_0(e_r\mathbf Z_p[G_L],e_r\mathbf Q_p[G_L]).
 \tag{B}
\] This is the \(p\)-part of the equivariant Tamagawa number conjecture
for \(h^0(\operatorname{Spec} L)(r)\) in the stated sign. There is no
Sylow restriction in A or B. At zero this is the minus part and includes
leading coefficients when the truncated value is zero. No opposite-sign
or dyadic statement is intended. For totally real Galois extensions the
full negative odd result follows by adjoining an imaginary quadratic
field and projecting the plus part. In this last step the idempotent
projects to the identity and the quotient compatibility is the general
base-change property of the ETNC.

\textbf{Independent arithmetic result.} Stage I gives an exact shift by
\(h\) in each positive elementary-divisor exponent at \((p)\) over a
suitable cyclic degree \(p^h\) auxiliary field. One prime suffices
simultaneously for all characters of the fixed prime-to-\(p\) abelian
group. Formula (5) gives a common leading residue for the actual special
values with all nontrivial auxiliary characters and sufficiently
ramified cyclotomic twists. This uses the known abelian EIMC. It would
remain a separate argument if either nonabelian passage failed.

\subsection{Proof structure}\label{E:proof-structure}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Stage I computes an infinitesimal pairing on compact cohomology at the
  generic point in characteristic \(p\). Varying one Frobenius,
  including its variation by products of commutators, makes the pairing
  nonsingular. The essential input for A is only the bounded order in
  the new variable. The density refinement and the elementary-divisor
  and special-value formulas are independent additions.
\item
  In Stage II raw analytic and algebraic Möbius congruences are converted
  into a congruence on their quotient. An annihilator in a trace
  quotient cannot simply be cancelled. The auxiliary variable from Part
  I makes cancellation valid \textbf{after projection} back to the
  original tower.
\item
  Stage III proves a finite integral determinant criterion and applies it
  to this quotient. Its logarithmic part controls the coefficients, and
  the normalizer tests also exclude torsion. Compactness recovers one
  integral determinant on the infinite group. This finishes the
  proof of A.
\item
  Stage IV proves the implication from A to B at negative integers, and
  at zero with the additional known abelian minus leading term theorem.
  At zero we specialize into a quotient order on which the complex is
  acyclic. The missing characters are recovered by a trace divisibility
  argument, with a finite layer bound. We never invert a regulator on
  the unresolved characters.
\end{enumerate}

\textbf{Use of the literature.} {[}RW{]} provides an analytic trace
congruence, {[}JN{]} the already established abelian main theorem, the
characteristic complex, Artin formalism and elementary reduction, and
{[}CPT{]} the integral logarithm theorem. We do not use an earlier
private determinant or ETNC claim as a theorem. Stages II and III give
two versions of the labelled permutation argument, with ordinary group
coefficients at infinite level and Frobenius on unramified coefficients
at finite level. The parts use local notation. In particular \(T\)
denotes a variable in Stage I and a set of auxiliary places in Stage IV.
All group characters in characteristic zero are taken over splitting
fields.

\section{Stage I: A single auxiliary prime and elementary
divisors}\label{E:i-a-single-auxiliary-prime-and-elementary-divisors}

\subsection{Statement}\label{E:statement}

Let \(F\) be totally real, \(p\) odd, \(D/F\) totally real abelian with
group \(\Delta\) of order prime to \(p\), and \(F_\infty/F\) the
cyclotomic \(\mathbf Z_p\)-extension with group \(\Gamma\). Take finite
\(S\) containing the infinite, \(p\)-adic and ramified places. Write
\(T=\gamma-1\) for a topological generator, choose an unramified
splitting coefficient ring \(\mathcal O\) for \(\Delta\) with residue
field \(k\), and set \[
R=k[[T]],\qquad B=k((T)),\qquad
\mathfrak o=\mathcal O[[T]]_{(p)}.
\] For a character \(\eta\) of \(\Delta\) let \(X_\eta(1)\) denote the
\(\eta\)-component of the \(S\)-ramified abelian pro-\(p\) Iwasawa
module over \(DF_\infty\), extended to \(\mathfrak o\). It has finite
length. Write its nonzero elementary divisors as \(p^{a_{\eta,i}}\),
\(1\leq i\leq d_\eta\), \(a_{\eta,i}>0\). For a cyclic extension \(E/F\)
of order \(p^h\) disjoint from \(DF_\infty\), \(X_\eta(E)\) uses
\(DEF_\infty\), \(S_E=S\cup S_{\rm ram}(E/F)\), and the same
\(\Gamma\)-direction, forgetting the finite group
\(A=\operatorname{Gal}(E/F)\) after localization.

For every \(h\ge1\) a \textbf{single} prime \(v\notin S\) and a cyclic
degree \(p^h\) extension \(E/F\) totally ramified at \(v\), unramified
elsewhere and split completely at \(S\), can be chosen so that, for all
\(\eta\) simultaneously, \[
X_\eta(E)\simeq\bigoplus_{i=1}^{d_\eta}\mathfrak o/(p^{a_{\eta,i}+h})
\quad\text{as }\mathfrak o\text{-modules}.
\tag{1}
\] One may require \(v\) split in any prescribed finite Galois
extension. For fixed \(h\) the construction works for relative natural
density one among the primes splitting in an explicit finite Galois
extension \(L/F\) specified below. The \(\eta\)-component of the abelian
equivariant \(p\)-adic \(L\)-function \(\Phi_{S_E}\) in the
Johnston--Nickel convention belongs to \(\mathfrak o[A]\). Its reduction
in \(B[X]/X^{p^h}\), \(X=\sigma-1\) for a generator of \(A\), has order
exactly \(d_\eta\) if \(p^h>d_\eta\), and is zero otherwise. For any
linearly disjoint cyclic \(E/F\) of degree \(p^h\) as above, even
without the extra local conditions, one has \[
\operatorname{length}_{\mathfrak o}X_\eta(E)
\ \geq\ \operatorname{length}_{\mathfrak o}X_\eta(1)+h d_\eta .
\tag{2}
\] The elementary divisor assertion is about the localized Iwasawa
module only. It makes no assertion that any \(d_\eta\) is positive. In
particular this does not prove or refute cyclotomic \(\mu=0\).

\subsection{The compact complex and its
reductions}\label{E:the-compact-complex-and-its-reductions}

Write \(G=G_{F,S}\), let \(\bar g\) be the image in \(\Gamma\), and let
\(\omega\) be the mod-\(p\) cyclotomic character. Put \[
M_\eta(g)=\omega(g)\bar\eta(g)^{-1}\bar g^{-1},\qquad
N_\eta(g)=\bar\eta(g)\bar g
\] on \(B\), where character values on \(\Delta\) are reduced. Their
product is \(B(1)\). Use compact cochains in the cone convention \[
D(u,(x_w))=(du,(\operatorname{res}_w u-dx_w)).
\] The Tate-modified archimedean terms are acyclic and may be omitted
since \(p\) is odd. For \(M_\eta\) ordinary real local terms would also
be acyclic by oddness.

For \(E\) as in the statement, put \(C=\mathfrak o[A]\), \(A=C_{p^h}\)
or \(1\). The \(\eta\)-component of the compact complex of {[}JN,
(5.2){]} before shifting, localized over \(\mathfrak o\), has only
\(X_\eta(E)\) in degree two, of projective dimension at most one, by
{[}JN, (5.1), Proposition 5.2 and proof of Proposition 7.4{]}. Indeed
the extra trivial module is killed on inverting \(T\). The ring \(C\) is
local with maximal ideal \((p,X)\), so the complex has a minimal square
free presentation \(U(X)\) in degrees one and two, square by generic
torsion. By {[}JN, Theorem 1.1, Proposition 7.4(v){]} its determinant
generates the same ideal in \(C\) as \(\Phi_{S_E,\eta}\). These are
abelian inputs. Taking the \(\eta\)-component is extension of scalars
and a direct summand. The presentation base changes under augmentation
of \(A\) to the presentation for the smaller tower with the same \(S_E\)
by {[}JN, proof of Proposition 5.2(iii){]}. Removing unramified primes
outside \(S\) does not change that localized module. For example, the
kernel on removing such primes is generated by the abelianized pro-\(p\)
tame inertia images. Each decomposition group of \(DF_\infty/F\) there
is open since the Frobenius image in \(\Gamma\) has infinite order. The
sum of the relevant tame inertia images is therefore finitely generated
over \(\mathbf Z_p\), hence killed on localizing at \((p)\) by a monic
characteristic polynomial of the \(\gamma\) action on its free part and
the finite-module analogue on the torsion part. Equivalently use {[}JN,
Section~9, immediately after (9.3){]}.

The reduction of the complex modulo \(p\) computes compact cochains over
\(B[A]\) of \[
M_\eta\otimes_B B[A],\qquad
g\longmapsto M_\eta(g)(1+X)^{-\tilde a(g)}
\tag{3}
\] where \(\tilde a\) is the character cutting out \(E\) in the given
coordinates. The inverse and the Tate twist are those of {[}JN,
(5.2){]}. Indeed multiplication by \(p\) on integral cochains gives the
reduction triangle, as coefficients admit continuous set-theoretic
sections modulo \(p\). After reduction inversion of \(T\) gives
continuous \(B\)-cochains by boundedness of continuous images of compact
spaces. Derived reduction further to \(X=0\) and \(X^2=0\) agrees with
taking cochains with those coefficients. Here are details to exclude a
possible issue with unbounded cochains. Map the bounded free
representative quasi-isomorphically into the reduced cochains. For any
finite \(B[A]\)-module \(U\), compare the free representative tensored
with \(U\) to cochains with coefficients (3) tensored with \(U\). The
cones of comparison form exact triangles for short exact sequences of
\(U\) by continuous \(B\)-linear sections, and are uniformly bounded
below. The ring \(B[A]\) has a perfect identity-coefficient pairing.
Thus \(U\) embeds into a finite free module by dualizing a free cover of
its \(B\)-dual. In \(0\to U\to P\to U'\to0\) with \(P\) free the cone
for \(U\) is the cone for \(U'\) shifted by \(-1\). Iteration gives
acyclicity in each fixed degree. These comparisons respect the
connecting maps.

Write \(V_\eta=H^1_c(G,M_\eta)\) and \(W_\eta=H^1(G,N_\eta)\). Then
\(\dim_B V_\eta=d_\eta\) and \(H^2_c(G,M_\eta)=W_\eta^\vee\) also has
this dimension. The first equality follows from the minimal presentation
at \(A=1\) and the second from duality. For clarity about field
coefficients, use the \(R\)-lattices of the two characters. Their
ordinary and compact continuous cochain complexes are perfect over
\(R\). The inverse systems for \(R/T^j\) have surjective transitions on
cochains, and have finite bounded cohomology by finite Galois cohomology
and Poitou--Tate. The limit cohomology groups are compact, separated
since \(T^j\) kills the projection to level \(j\), and finite modulo
\(T\) by the exact sequence for multiplication by \(T\) on cochains.
Successive approximation then gives finite generation, hence perfection
over this DVR. The compact trace for \(R(1)\) is truncation onto
\(H_c^3=R\) via finite traces. Cup product into this trace identifies
the compact complex with the shifted \(R\)-dual of the ordinary complex
for the opposite character. Indeed the morphism reduces modulo \(T\) to
finite Poitou--Tate {[}Lim, Section~4.2 and Theorem 4.2.6{]}, using the trace
from \(k\) to \(\mathbf F_p\). To see the reduction, use bounded free
models mapping to the cochains, the multiplication-by-\(T\) triangles,
and the vanishing of compact degree four. Derived Nakayama and inversion
of \(T\) give the assertion. Similarly one obtains local Tate duality
with these coefficients.

At every finite place both characters have zero invariants because the
local cyclotomic direction is infinite. At an unramified prime away from
\(p\) the Frobenius eigenvalues are neither one nor the residue
cardinality, so \(H^1\) there vanishes by the unramified and tame
calculation. Consequently \(V_\eta\) embeds into ordinary \(H^1\) as the
kernel of the finite local restrictions. Adding primes outside \(S\)
preserves \(V_\eta,W_\eta\) canonically. Indeed any new cocycle vanishes
on added inertia because it is a local coboundary with inertia acting
trivially. A compact class gets the unique additional local primitives.

\subsection{The auxiliary character and the connecting
pairing}\label{E:the-auxiliary-character-and-the-connecting-pairing}

Enlarge \(S\) by the ramified primes of the prescribed finite splitting
extension and primes killing the \(p\)-part of the \(S\)-class group.
The preceding arguments justify undoing this enlargement at the end for
localized modules. At the enlarged tower the newly removed fixed primes
are unramified, their decomposition groups still open, so the same
justification applies there. The \(S\)-class condition gives injectivity
of \[
H^2(G,B(1))\longrightarrow\bigoplus_{w\in S_f}H^2(F_w,B(1)).
\] In fact the kernel with \(\mu_p\) coefficients is dual to everywhere
unramified \(\mathbf F_p\)-characters split at \(S\), by Poitou--Tate,
and this extends by finite scalar extension, limits and inversion of
\(T\) since the \(T\)-direction is constant.

Take a finite Galois extension \(L/F\), unramified off \(S\), containing
\(D\), the prescribed field, \(\mu_{p^h}\) and the \(p^h\)-th roots of
generators of the \(S\)-unit group. If \(v\notin S\) splits completely
in \(L\), the local units modulo \(p^h\)-th powers inject into \[
\mathbf A_F^\times\big/
  (F^\times(\mathbf A_F^\times)^{p^h}
    \prod_{w\in S}F_w^\times
    \prod_{w\notin S\cup\{v\}}\mathcal O_w^\times).
\] A global element in a relation has valuations divisible by \(p^h\)
away from \(S\), including at \(v\). Its principal \(S\)-ideal has a
\(p^h\)-th root that is principal by the \(S\)-class condition. Thus the
element is an \(S\)-unit times a \(p^h\)-th power, and is a local
\(p^h\)-th power at \(v\). The displayed quotient is finite by ray class
theory. A faithful character of the cyclic local subgroup of order
\(p^h\) extends to it by divisibility of \(\mathbf Q/\mathbf Z\), with
image in the \(p^h\)-torsion. Reciprocity gives
\(\tilde a:G_{F,S\cup\{v\}}\to\mathbf Z/p^h\) zero at old places and
surjective on inertia at \(v\). It cuts out the desired cyclic extension
disjoint from every Galois extension unramified there. Write \(a\) for
the mod-\(p\) character.

Fix \(\eta\) temporarily and omit it. Choose cocycles
\(\alpha\in V,\ \beta\in W\) with local primitives \(dx_w=\alpha_w\) at
the old places. The ordinary product \(\alpha\smile\beta\) has zero
local classes, so choose a continuous one-cochain \(c\) on \(G\) with
\(dc=\alpha\smile\beta\). Choose the data bilinearly on bases. At \(v\)
take arithmetic Frobenius \(g_v\) with a chosen prolongation in \(G\).
Then \(x_v=\alpha(g_v)/(M(g_v)-1)\) and the unramified cocycle
\(c_v-x_v\smile\beta_v\) has value \[
\mathcal B_v(\alpha,\beta)=
c(g_v)-\alpha(g_v)\beta(g_v)/(M(g_v)-1).
\tag{4}
\]

The connecting map on compact \(H^1\) for the deformation
\(M(1-\epsilon a)\), \(\epsilon^2=0\), paired with \(\beta\), is a
nonzero scalar times (4) independent of \(\alpha,\beta\). Indeed the
cone differential of the constant lift of \((\alpha,x)\), divided by
\(\epsilon\), is
\((-a\smile\alpha,(\operatorname{res}_w a\smile x_w)_w)\). After right
cup with \(\beta\) subtract \(D(a\smile c,0)\) to leave zero global
component and the negatives of \[
 \operatorname{res}_w a\smile(c_w-x_w\smile\beta_w).
\] The compact trace on these local classes is up to the fixed sign the
sum of invariants. The old terms vanish by splitting. At \(v\) the two
local \(H^1\) spaces are both two-dimensional as \(v\nmid p\) and
\(\mu_p\subset F_v\). Their unramified lines annihilate each other since
the unramified quotient has cohomological dimension one. Tate duality
thus pairs the ramified \(a\) nontrivially with the opposite unramified
line. This proves the formula, with all old cochains inflated from
\(G\).

\subsection{Choosing one prime for all
characters}\label{E:choosing-one-prime-for-all-characters}

Put \(H=\operatorname{Gal}(F_S/LF_\infty)\). Choose \(g\in G\) trivial
on \(L\) and nontrivial on \(F_\infty\), and set
\(u=\bar g^{-1}\in B^\times\), of infinite order. Then \(g\) is central
modulo \(H\) and acts on every \(M_\eta,N_\eta\) by \(u,u^{-1}\)
respectively. On \(H\) all these modules and \(B(1)\) are trivial.
Restriction from either ordinary \(H^1\) to \(H\) is injective by the
central element argument. A cocycle \(f\) vanishing on \(H\) descends
and satisfies \((s-1)f(x)=(x-1)f(g)\) where \(s=u\) or \(u^{-1}\), so is
a coboundary. For bases \(\alpha_i,\beta_j\) denote evaluation columns
by \(A_\eta(t)=(\alpha_i(t))_i\), \(C_\eta(t)=(\beta_j(t))_j\). Each
family separately spans \(B^{d_\eta}\) for \(t\in H\) by injectivity.
Choose \(s_{\eta,i},t_{\eta,i}\in H\) so that their respective columns
form bases.

On \(H\) one has \(c(st)=c(s)+c(t)-\alpha(s)\beta(t)\). Thus replacing
\(g\) in (4) by \(g[s,t]\), with \([s,t]=sts^{-1}t^{-1}\), adds
\(-A_\eta(s)C_\eta(t)^t+A_\eta(t)C_\eta(s)^t\) to the matrix. The
denominators and the cocycle values of \(\alpha,\beta\) at \(g\) do not
change. Products of commutators add these changes. Label the entire list
of pairs by \(\ell\) and form \[
g^*=g\prod_{\ell}[g^{n_\ell}s_\ell g^{-n_\ell},t_\ell].
\] The matrix for each \(\eta\) at \(g^*\) is its matrix at \(g\) plus
\[
\sum_\ell\left(
 -z_\ell A_\eta(s_\ell) C_\eta(t_\ell)^t
 +z_\ell^{-1} A_\eta(t_\ell) C_\eta(s_\ell)^t
\right),\qquad z_\ell=u^{n_\ell}.
\] The determinant as a Laurent polynomial has nonzero coefficient at
the product of the \(d_\eta\) variables assigned to \(\eta\), with all
other exponents zero. It is \((-1)^{d_\eta}\) times the product of the
two basis determinants, since all \(d_\eta\) linear choices must come
from those positive powers. Empty determinants equal one. The product of
the determinants is therefore nonzero as a polynomial, and has a nonzero
value on the grid of nonnegative powers of \(u\) by infinitude of the
latter. This produces a single \(g^*\) with every matrix invertible. All
denominators stay nonzero in a neighbourhood of \(g^*\). By continuity
choose a finite quotient retaining \(L\) so every element over the
chosen representative works. Chebotarev gives a positive-density set of
primes, with prolongations chosen to realize this representative. They
split in \(L\).

\subsection{Relative density one for the choice of
prime}\label{E:relative-density-one-for-the-choice-of-prime}

Fix \(h\) and the auxiliary field \(L\). The following strengthening of
the preceding choice argument does not require the compact groups in
question to be \(p\)-adic analytic. In
\(G_L^0=\operatorname{Gal}(F_S/L)\) discard the Haar-null subgroup \(H\)
with trivial image in \(\Gamma\). Fix any \(g\in G_L^0\setminus H\). For
\(K=\overline{[H,H]}\), the values of all the matrices (4) on \(gK\) are
their values at \(g\) plus a continuous additive homomorphism from \(K\)
into a finite product of matrix spaces over \(B\). Indeed
\(\alpha,\beta\) vanish on \(K\) and \(c|_K\) is additive for each pair.
The product of the determinants is a polynomial on the resulting
translated compact additive subgroup.

This polynomial does not vanish identically on any nonempty relatively
open subset. To see this, take any coset \(gk_0K'\) with \(k_0\in K\),
\(K'\) open in \(K\). Choose an open normal subgroup \(U\) of \(G\) with
\(U\cap K\subseteq K'\), and replace \(H\) in the choice of the basis
pairs by \(H'=H\cap U\). The evaluations on \(H'\) still span each
column space by the same restriction argument, using the larger finite
Galois field \(LF_S^U\) to obtain a central element modulo \(H'\) acting
by a nontrivial scalar. Conjugation by powers of the original \(g\)
preserves \(H'\). All commutators in the Laurent-polynomial construction
now belong to \(K'\). Applying the construction starting at \(gk_0\)
therefore gives a nonzero determinant product on this coset.

For any compact additive subgroup of a finite-dimensional vector space
over \(B\), a relatively Zariski closed subset of positive Haar measure
contains a nonempty relatively open set. In fact choose a minimal
relatively Zariski closed subset \(Z\) of positive measure inside it,
using Noetherianity. For all sufficiently small translations \(t\), the
intersection \(Z\cap(Z+t)\) has positive measure by continuity of
translations in \(L^1\). By minimality this intersection equals \(Z\).
Using both signs gives \(Z=Z+t\), proving the assertion. The assertion
also applies to translates. The pushforward of Haar probability on \(K\)
is Haar probability on its compact image. Thus the bad set has measure
zero on every such coset \(gK\), and hence on \(G_L^0\) by Haar
disintegration.

The bad set together with \(H\) is closed in \(G_L^0\) by continuity
away from \(H\). It is stable under \(G\)-conjugation. Indeed writing
(4) as \(\mathcal B(g)\), the cocycle identities and
\(dc=\alpha\smile\beta\) give
\(\mathcal B(xgx^{-1})=\omega(x)\mathcal B(g)\) for
\(g\in G_L^0\setminus H\). Explicitly, with \(u=M(g)\), \(a=\alpha(g)\),
\(b=\beta(g)\), the additive terms beyond \(\omega(x)c(g)\) in
\(c(xgx^{-1})\) are \[
-\alpha(x)N(x)b+(u^{-1}-1)\alpha(x)\beta(x)+u^{-1}M(x)a\beta(x),
\] exactly the additive terms beyond \(\omega(x)ab/(u-1)\) in the
fraction in (4). The original cochains are unramified at \(v\), so
changing a lift by inertia has no effect, and changing the prolongation
only conjugates Frobenius. Approximating the closed bad set from outside
by inverse images of its images in finite quotients of \(G\), finite
Chebotarev gives upper natural density zero. This proves the relative
density assertion.

\subsection{The elementary divisors}\label{E:the-elementary-divisors}

The minimal matrix \(U(X)\) has size \(d=d_\eta\) by augmentation and
reduction. Write a lift over the completion
\(\widehat{\mathfrak o}[[X]]\) as \(U_0+X D(X)\). For the chosen prime
\(D(0)\) is invertible modulo \(p\): its reduction is exactly the
connecting matrix via (3), as seen by lifting a vector through the dual
numbers and applying the differential. Consequently the reduction of
\(\det U(X)\) has order \(d\) before truncation, proving the statement
for \(\Phi\). For the stronger conclusion, let \(Z\) be the cokernel of
the lifted matrix. It is finite over \(\widehat{\mathfrak o}\) by
Weierstrass preparation, \(p\)-torsion-free by mod-\(p\) injectivity,
and free of rank \(d\) since \(Z/pZ\simeq B^d\). On this module \(X\)
acts by \(P\in p M_d(\widehat{\mathfrak o})\). Its cokernel is the
completed base module by augmentation. Imposing the cyclic relation
gives \[
 Z/((1+P)^{p^h}-1)Z=Z/p^hP Z .
\] Indeed factoring \(p^h P\) leaves a matrix congruent to the identity
modulo \(p\), since \(j-1-v_p(j)\ge1\) for \(2\le j\le p^h\) and odd
\(p\). The completed power series quotient by the cyclic relation is the
completed group ring by Weierstrass division. Thus all elementary
exponents shift by \(h\), and completion detects them. This proves (1).

For any disjoint \(E\), evaluate \(U(X)\) at all roots \(\zeta-1\) with
\(\zeta^{p^h}=1\). The determinant of the underlying
\(\mathfrak o\)-linear map is the product of the resulting determinants
by character decomposition over a splitting field. At \(1\) the
valuation is the base length. At a primitive \(p^j\)-th root each entry
has valuation at least \(1/\varphi(p^j)\) by minimality, so the
\(\varphi(p^j)\) roots of that order together contribute at least \(d\).
This proves (2). Equality for \(h\ge1\) is equivalent to invertibility
of the linear matrix modulo \(p\), as \(p\) has valuation strictly
greater than \(\zeta-1\) at every nontrivial root.

\subsection{A common leading residue for classical special
values}\label{E:a-common-leading-residue-for-classical-special-values}

Keep the auxiliary prime and extension of (1), with a chosen generator
\(\sigma\). Fix \(\eta\), write \(d=d_\eta\), \(X=\sigma-1\) and take
\(\psi\) of order \(p^j>1\) on \(A\). Set \(\pi=\psi(\sigma)-1\). Write
the localized pseudomeasure in the form \(\Phi_\eta=w(X)\det U(X)\) with
\(w\) a unit, lifting coefficients using the same generator. Since
\(U(0)\equiv0\bmod p\) and \(\pi^2\mid p\), the matrix \(U(\pi)/\pi\) is
integral with invertible reduction \(\overline{U_1}\), where
\(U_1=[X]U(X)\) denotes the linear coefficient. Hence \[
 \pi^{-d}(\eta\psi)\Phi_{S_E}\bmod\pi
 =\overline{w(0)}\det(\overline{U_1})=r_\eta(T)\in k((T))^\times .
\] The right side is the same for all nontrivial \(\psi\), including
those of smaller order. A different lift of a polynomial modulo
\((1+X)^{p^h}-1\) changes the linear coefficient by a multiple of \(p\).
For \(d<p^h\) the common residue is \([X^d]\overline{\Phi_\eta}\).

In fact \(r_\eta(T)\in k[[T]]\). To justify the assertion and an
effective range, use the identification with the unscaled abelian Serre
pseudomeasure in Stage II. Multiplication of the projected fraction by
\(T\) and by \(\pi\) each gives an integral series over
\(\mathcal O[\pi]\), by using respectively \(\gamma-1\) and \(\sigma-1\)
in the defining pseudomeasure property. When deflating, this property
follows by multiplying first by a group difference with nontrivial
cyclotomic projection and cancelling it in the total algebra. The two
parameters are relatively prime, so the projected fraction itself is
integral. Its divisibility by \(\pi^d\) at the height-one localization
therefore holds in the power series ring as well. Write \[
 r_\eta(T)=c_\eta T^{\lambda_\eta}+\cdots,\qquad
 \lambda_\eta\ge0,\qquad c_\eta\in k^\times .
\] For a character \(\theta\) of \(\Gamma\) of order \(p^n\), \(n\ge1\),
impose just \[
 \varphi(p^n)>\lambda_\eta\varphi(p^j).
\] Then for every positive multiple \(k_0\) of \(p-1\), in the fixed
embedding convention of {[}JN, Section~5.5{]}, one has \[
 \frac{\iota L_{S_E}(1-k_0,\iota^{-1}(\eta\psi\theta))}
 {(\psi(\sigma)-1)^d(\theta(\gamma)-1)^{\lambda_\eta}}
 \equiv c_\eta\pmod{\mathfrak m_{\mathbf C_p}} .
 \tag{5}
\] In particular the valuation normalized at \(p\) is \[
 \frac{d_\eta}{\varphi(p^j)}
      +\frac{\lambda_\eta}{\varphi(p^n)}.
\] Indeed at \(T=\theta(\gamma)\kappa(\gamma)^{k_0}-1\) the valuation is
\(1/\varphi(p^n)\), and \(T/(\theta(\gamma)-1)\) reduces to one. In the
integral series after division by \(\pi^d\), terms below degree
\(\lambda_\eta\) have coefficients divisible by \(\pi\) and hence
strictly higher valuation than the indicated leading term. Higher
degrees have strictly higher valuation as well. Apply interpolation with
\(\omega^{-k_0}=1\). The formula concerns actual imprimitive complex
values, with an embedding into \(\mathbf C_p\). The dependence of
\(c_\eta\) on generators and of the data on the chosen prime is allowed.

\subsubsection{A direct benchmark over the
rationals}\label{E:a-direct-benchmark-over-the-rationals}

Take \(F=D=\mathbf Q\), \(S=\{\infty,p\}\), and a prime \(q\) with
\(v_p(q-1)=h\ge1\). Take the degree \(p^h\) subfield of
\(\mathbf Q(\mu_q)\) as \(E\) without prescribing splitting at \(p\).
Here we prove the valuation formula directly, without invoking a
generic-prime argument. Write \(\Phi_0\) for the trivial cyclotomic
branch with \(p\) omitted. Then \(T\Phi_0\) is an integral unit.
Integrality is the pseudomeasure property. At
\(T=\kappa(\gamma)^{p-1}-1\) of valuation one, \(\Phi_0\) takes the
value \((1-p^{p-2})\zeta(2-p)\) of valuation \(-1\) by von
Staudt--Clausen. Thus the constant coefficient of \(T\Phi_0\) is a unit.
Under projection to \(\psi=1\) the enlarged measure is \[
 (1-q^{-1}(1+T)^a)\Phi_0,\qquad
 \kappa(\gamma)^a=q,\qquad v_p(a)=h-1.
\] For any nontrivial \(\psi\) its reduction modulo \(\pi\) coincides
with the reduction of this expression in \(k((T))\), by integrality
after multiplying by \(T\). Since the first factor has order \(p^{h-1}\)
modulo \(p\), the series for every such \(\psi\) has order
\(\lambda=p^{h-1}-1\) modulo \(\pi\). Thus \(d=0\) here, and the same
leading-term argument gives valuation \((p^{h-1}-1)/\varphi(p^n)\)
whenever \(n\ge j+h-1\). No novelty is claimed for this benchmark.

The companion computation evaluates the generalized Bernoulli formula
independently for \(p=3\), \(k_0=2\), \(q=7,19\) and \(n\le5\) in this
range. For \(M=q3^{n+1}\) and the resulting primitive even character
\(\xi\), it computes \(-\sum_{a=1}^{M}\xi(a)a^2/(2M)\) exactly. It
reduces the polynomial modulo the cyclotomic polynomial and changes
variable to \(\zeta_{3^n}-1\). The different basis exponents have
distinct fractional valuations, so the minimum gives the valuation
without rounding. All 72 equalities passed. This example does not
exhibit a positive cyclotomic \(\mu\)-invariant.

\section{Stage II: A transfer congruence for the normalised determinant, and
change of Euler
factors}\label{E:ii-a-transfer-congruence-for-the-normalised-determinant-and-change-of-euler-factors}

Fix an odd prime \(p\). The notation of Johnston--Nickel {[}JN,
Sections~4--5{]} is used for \(C_S\), \(\Phi_S\), the reduced norm and the
boundary. The group \(G\) is the Galois group of an admissible
one-dimensional totally real extension \(\mathcal L/F\) containing
\(F_\infty\), and \(S\) contains infinity and all ramified primes (in
particular those over \(p\)). Write \(\Lambda=\mathbf Z_p[[G]]\),
\(\mathcal Q\) for its total ring of fractions. Choose \[
 y\in K_1(\mathcal Q),\qquad \partial y=-[C_S],\qquad d=\Phi_S/\operatorname{nr} y .
\] Existence of \(y\) uses {[}JN, (4.2){]}. This choice does not assume
the main conjecture.

\subsection{1. Fixed normalization as places
vary}\label{E:fixed-normalization-as-places-vary}

Let \(v\notin S\) have absolute norm \(q\) and arithmetic Frobenius
\(f\in G\). Put \(E_v=1-q^{-1}f\). The cyclotomic image of \(f\) is
infinite since the projection of \(q>1\) to \(1+p\mathbf Z_p\) is
nontrivial. A positive power \(f^m\) is in a central open
\(\Gamma_0\simeq\mathbf Z_p\), so \(1-q^{-m}f^m\) is nonzero in the
coefficient domain. Hence \(E_v\) acts injectively on \(\Lambda\) and is
a unit of \(\mathcal Q\).

Use {[}JN, (5.2){]} with \(\mathcal T=\Lambda^\#(1)\), where arithmetic
Frobenius acts on coefficients by right multiplication by \(q f^{-1}\).
The open-closed triangle for compact supports gives \[
 C_{S\cup\{v\}}\longrightarrow C_S\longrightarrow
 R\Gamma(k(v),\mathcal T)[3]\longrightarrow C_{S\cup\{v\}}[1].
\] One can first apply the triangle to finite coefficient quotients
unramified at \(v\) on \(\operatorname{Spec}\mathcal O_{F,S}\) and pass
to derived inverse limits. The local term before shifting is the complex
with map \(1-q f^{-1}\) in degrees \(0,1\), by procyclic cohomology. Its
differential differs from \(E_v\) by the integral unit \(-q f^{-1}\).
After shifting, its cokernel is in degree \(-2\), so in the convention
of {[}JN, Sections~3,6.2, Remark 6.2{]}, \[
 [C_S]-[C_{S\cup\{v\}}]=\partial [E_v].
\]

For an Artin character \(\chi\), \(j_\chi(\operatorname{nr}E_v)\) equals
\(\det(1-q^{-1}\rho_\chi(f)\bar f)\), where \(\bar f\) is the cyclotomic
group element. Indeed the determinant of right multiplication on the
regular module in {[}JN, Section~4.4{]} is the usual determinant under
\(g\mapsto\rho_\chi(g)\bar g\). Equivalently, after extension to a
splitting coefficient field the last representation sends the central
\(\gamma_\chi\) of {[}JN, Section~4.3{]} to \(\gamma^{w_\chi}\) and is
irreducible, realizing the embedding \(j_\chi\). At
\(\bar g\mapsto\kappa(g)^k\) with \(k>0\) divisible by \(p-1\) this is
\[
 \det(1-q^{k-1}\rho_\chi(f)).
\] This multiplies the \(S\)-truncated \(L\)-value at \(1-k\) to give
the new one by {[}JN, (5.3)--(5.6){]}, since \(\omega^{-k}=1\) and
\(\kappa(f)^k=q^k\). Clearing denominators, equality on this infinite
set determines the power series by Weierstrass preparation. {[}JN,
(4.3){]} gives \[
 \Phi_{S\cup\{v\}}=\Phi_S\operatorname{nr} E_v .
\] In particular \(y_{S\cup\{v\}}=y_S[E_v]\) keeps \(d\)
\textbf{identical}, and any other choice changes it by an integral unit
determinant by {[}JN, (4.2){]}. No division by \(E_v\) in \(\Lambda\) is
asserted. This argument works before reducing to elementary groups.

\subsection{2. Abelian comparison without an inversion
ambiguity}\label{E:abelian-comparison-without-an-inversion-ambiguity}

Take \(G=\Delta\times\mathcal P\), with \(\Delta\) cyclic of order prime
to \(p\), \(\mathcal P\) pro-\(p\). Let \(H\supset\Delta\) be abelian,
normal and open, \(Q=G/H\). For \(U\le Q\) let \(V\) be its inverse
image. Write \(y_V,\Phi_V,d_V\) for restriction to \(V\), deflation to
\(V^{\rm ab}\) and evaluation as an abelian determinant. The kernel
\(V'\) is finite. These operations preserve the boundary and \(\Phi\) by
{[}JN, Propositions 5.2, 5.3{]} with the places above \(S\).
Consequently \[
 d_V\in\Lambda(V^{\rm ab})^\times
\] by the abelian case of {[}JN, Theorem 1.1{]} and the abelian
localization sequence. This statement is before height-one localization.

The pseudomeasure in {[}RW, Proposition 6{]} for \(V^{\rm ab}\) is
precisely \(\Phi_V\). To verify it let \(K=\mathcal L^V\) and use {[}RW
II, Section~1, Proposition 2{]} on its maximal abelian extension outside the
finite places above \(S\). For a finite-order character \(\chi\) through
\(V^{\rm ab}\), take \(h\) with nontrivial cyclotomic projection.
Evaluate the integral measure \((1-h)\lambda_K\) at
\(\chi\mathcal N^k\), where the norm character \(\mathcal N\) is \(q\)
at arithmetic Frobenius. In the finite approximations of that
proposition, \(\mathcal N^k\) cancels the inverse power of the norm and
summing the locally constant weights \(\chi\) gives \[
 (1-\chi(h)\mathcal N(h)^k) L_S(1-k,\chi) .
\] Here \(\lambda_K\) is unscaled, partial zeta values are understood in
the fixed \(p\)-adic embedding and \(S\) is pulled back to \(K\). For
the above \(k\), \(\mathcal N^k=\kappa^k\) factors through the totally
real quotient and the prefactor is nonzero. Thus the deflated measure
evaluated at \(\chi\kappa^k\) gives the same value as {[}JN,
(5.3)--(5.6){]}. In the abelian case \(j_\chi\) is induced by
\(g\mapsto\chi(g)\bar g\). Equality follows on clearing denominators as
in Section~1. In particular neither the group inversion nor an extra cyclotomic
twist occurs.

Use {[}RW, Proposition 6, Section~3{]} with {[}RW II, Theorem{]} on the finite
\(p\)-extension \(\mathcal L^H/F\), not the earlier all-cusps claim.
This step needs no \(\mu=0\). For clarity, in passing from the scaled
measures to the unscaled ones, if \(|U|=p^a>1\) and \(U\) is elementary
abelian, the valuation of \[
 \mu(1,U)\big(2^{-[K:\mathbf Q]}-2^{-[\mathcal L^H:\mathbf Q]}\big)
\] is at least \(a(a-1)/2+1+v_p([K:\mathbf Q])\ge v_p(|Q|)\) by the
lifting-the-exponent identity. For other nontrivial \(U\) the Möbius
coefficient vanishes. The difference after summing is \(|Q|\) times an
invariant, hence a trace. Indeed \([K:\mathbf Q]=[F:\mathbf Q]p^{s-a}\)
for \(p^s=|Q|\), and \(a(a-1)/2+1\ge a\). The common factor \(1-h_L\)
after transfer of the special-cusp measures has nontrivial cyclotomic
projection in \(h_L\) and is invertible after central localization. This
last fact follows by raising to a power in \(\Gamma_0\) with nontrivial
image modulo \(p\). Transfer commutes with the final deflation by the
coset formula of {[}RW, (3.3){]}. It follows that \[
 \sum_{U\le Q}\mu(1,U)\operatorname{ver}_{V,H}(\Phi_V)\in\operatorname{tr}_Q R,
 \qquad R=\Lambda(H)\otimes_{\mathbf Z_p[[\Gamma_0]]}\mathbf Z_p[[\Gamma_0]]_{(p)} .
\] By {[}RW, Remark B{]} central localization is the intended one. We
work in the uncompleted localization throughout.

\subsection{3. An integral-matrix proof of the algebraic
congruence}\label{E:an-integral-matrix-proof-of-the-algebraic-congruence}

For any \(Q\)-equivariant array \(x_U\in R^U\) write
\(a_S(x)=\sum_{U\ge S}\mu(S,U)x_U\) with \(S\) now a subgroup. If
\(x,y\) obey \(a_S\in\operatorname{tr}_{N_Q(S)/S}(R^S)\) at each
nontrivial \(S\), then \[
 a_1(xy)\equiv a_1(x)y_1+x_1a_1(y)-a_1(x)a_1(y)
 \pmod{\operatorname{tr}_Q R}.
\] In fact Möbius inversion expands the left side into \(a_S(x)a_T(y)\)
with \(S\cap T=1\). For nontrivial \(S,T\) express each term and its
conjugates as translates of the two trace witnesses on \(Q/S,Q/T\). The
diagonal orbits satisfying the intersection condition are free and
contribute full traces.

For a square matrix \(A\) over the centrally localized order of \(G\),
define \(Y_U(A)\) by restriction of the right multiplication matrix to
\(V\), ordinary determinant after abelianization, then transfer to
\(H\). The congruence \[
 a_1(Y(A))\in\operatorname{tr}_Q R
\] holds even for singular \(A\). First suppose the entries are finite
sums of group elements with nonnegative integer coefficients, considered
as distinct labelled occurrences. Index the rows on restriction to \(H\)
by \((q,i)\in Q\times\{1,\dots,n\}\). A term of the determinant is a
permutation with one occurrence of \(g\) from \(A_{ij}\) selected at
each row, sending \((q,i)\) to \((q\bar g,j)\). Its weight is its sign
times the product in \(H\) of \(r_q g r_{q\bar g}^{-1}\) for
representatives \(r_q\in G\). Representatives can even depend on the row
index, provided the same choice is used in the target column. Changing
them multiplies the source and target contributions by mutually
cancelling factors. Left translation of the labels \(q\) with the
occurrences retained gives a \(Q\)-action, and the weight changes by
conjugation in \(H\) by a lift of the translating element.

The terms fixed by \(U\) are exactly the lifts of decorated permutations
on \((U\backslash Q)\times\{1,\dots,n\}\). Indeed a single choice on
each orbit determines its equivariant lift because the row action is
free, and each orbit maps bijectively to the selected orbit. For a
source representative \(r_i\) and target representative \(r_j\), with
the coset indices suppressed, put \(v=r_i g r_j^{-1}\in V\). Lift the
representatives using \(w_a r_i\) and \(w_a r_j\) for \(w_a\)
representing \(a\in H\backslash V\). The product over that source orbit
is \[
 \prod_a w_a v w_{a\bar v}^{-1}=\operatorname{ver}_{V,H}(v).
\] The lifted sign is the downstairs sign because the orbit size is odd
and each internal right translation has odd order. Thus \(Y_U(A)\) is
the sum of the weights of the terms fixed by \(U\). Möbius inversion at
\(1\) leaves precisely the permutations with trivial stabilizer, proving
the trace assertion. Matrices over \(\Lambda(G)\) follow by density and
compactness of the unlocalized trace image. In particular multiplicity
of repeated integer coefficients has been accounted for by occurrences,
not by replacing each coefficient by a power.

To pass to the localization use induction on \(|Q|\). For \(S>1\) with
preimage \(W\) apply the smaller case to \((N_G(W)/W', W/W')\) and the
restricted, deflated matrix, and transfer from \(W^{\rm ab}\) to \(H\).
This yields the required condition on \(a_S\): only \(S\triangleleft U\)
can contribute since intersections of maximal subgroups of a finite
\(p\)-group are normal. Transfer through the quotient by \(W'\) has
identical coset representatives up to the map to \(W^{\rm ab}\), then
transfer to \(H\) is transitive. No inclusion \(W'\subseteq H\) is
required. All maps localize since on the central subgroup transfer
substitutes \(\gamma_0\mapsto\gamma_0^{[W:H]}\), injective on the
residual power series ring. Clear denominators by
\(\delta\in\mathbf Z_p[[\Gamma_0]]\setminus(p)\). The arrays for
\(\delta I\) and \(\delta A\) satisfy the assertion by the integral
case. Applying the product identity to \(Y(\delta A)=Y(\delta I)Y(A)\)
gives \(Y_1(\delta I)a_1(Y(A))\) in the trace. The first factor is the
invariant unit \(\delta^{n|Q|}\), proving the assertion. The case
\(Q=1\) is tautological.

Finally \(y\) can be represented by such a matrix, not necessarily
invertible in the order. At \((p)\) the trivial module in {[}JN,
(5.1){]} vanishes. By {[}JN, Proposition 3.2{]}, the remaining torsion
module \(X_S\) in degree \(-1\) has finite projective dimension. In an
unramified \(\Delta\)-block the residual order is a twisted group
algebra of \(\mathcal P/\Gamma_0\) over the residual coefficient field,
self-injective by the identity-coefficient pairing. It is local. The
augmentation ideal of the normal finite \(p\)-kernel of
\(\mathcal P\to\Gamma\) generates a nilpotent ideal with quotient the
field obtained by adjoining the residual cyclotomic parameter. Here take
\(\Gamma_0\) inside a split copy of \(\Gamma\) as in {[}JN, Section~4.1{]}. A
first syzygy of \(X_S\) is free over the central DVR. Its finite
resolution therefore reduces exactly modulo \(p\) and yields finite
projective dimension over the residual order, hence projectivity there.
Lifting a residual free basis and using Nakayama and freeness over the
central DVR gives a free syzygy. The square presentation now follows
from generic torsion, padding to the same size over the blocks. Its
boundary equals \(-[C_S]\) at this order. By the localization exact
sequence, multiplying after stabilization by an invertible matrix over
the order gives the image of the prescribed \(y\). This proof avoids any
convergence assertion for nonunit matrices.

\subsection{4. Cancellation after
projection}\label{E:cancellation-after-projection}

By Stage I, for every such tower, every coefficient block \(\eta\) of
\(\Delta\), and every sufficiently large \(h\) we can take an
independent extension with Galois group \(A=(\mathbf Z/p^h)^m\) as in
Stage I, with \(m=1\). Indeed take \(D\) cut out by the projection to
\(\Delta\), and note that the auxiliary inertia maps onto \(A\) and is
trivial in the old tower. This also covers order zero. What is needed is
just an upper bound, independent of \(h\), on the augmentation order of
the mod-\(p\) abelian pseudomeasure projected to \(\eta\), retaining the
full cyclotomic variable and \(A\). Enlarging \(S\) by primes unramified
in the old extension is allowed. In this paragraph \(d\) always means
the ratio, not an augmentation order.

Let \(X_U=\operatorname{ver}_{V,H}d_V\), \(Y_U=Y_U(y)\),
\(Z_U=\operatorname{ver}_{V,H}\Phi_V\). Then \(Z=XY\). We prove
\(a_1(X)\in\operatorname{tr}_Q R\) simultaneously for all towers by
induction on \(|Q|\). With \(Q=1\) there is nothing to prove. For
nontrivial subgroup indices the normalizer construction in Section~3 proves the
required trace conditions on \(a_S(X),a_S(Y)\) by induction and {[}JN,
Propositions 5.2--5.3{]}. More explicitly, for \(W/H=S\) the evaluation
at \(U/S\) in the smaller array is computed using \(V/W'\) for
\(W\le V\le N_G(W)\). Its abelianization is \(V/V'\) since
\(W'\subseteq V'\). Its transfer targets \(W/W'\). Postcomposition with
\(\operatorname{ver}_{W,H}\) commutes with conjugation by \(N_G(W)\) and
lands in \(S\)-invariants. This sends the smaller trace to the required
trace, even when \(W'\) is not contained in \(H\). The smaller quotient
is \(N_Q(S)/S\), of order strictly below \(|Q|\). Its fixed field is
still totally real and its tower still contains the cyclotomic
direction, since \(W'\) is finite and killed by that direction. Thus
Sections~2--3 give \[
 Y_1 a_1(X)\in\operatorname{tr}_Q R .
\] The desired congruence is unchanged by multiplying \(d\) by any
integral unit determinant. Indeed its array \(J\) satisfies every trace
condition by Section~3, so \(a_1(XJ)\equiv J_1a_1(X)\) modulo trace with
\(J_1\) an invariant unit. This uses only the induction for smaller
indices.

Apply the displayed relation also to \((G\times A,H\times A)\), using a
subscript \(h\). Write \(R_0=\mathcal O[[\Gamma_0]]_{(p)}\) with
\(\mathcal O=\mathbf Z_p[\eta(\Delta)]\) and \(k=\mathcal O/p\). In
\(B[A]\) with \(B=\operatorname{Frac} k[[\Gamma]]\), projection of
\((Y_h)_1\) modulo \(p\) by \(\eta\) and the cyclotomic quotient equals
\[
 \left(\overline{y_{\Delta\times\Gamma\times A,\eta}}\right)^{|Q|}.
\] Indeed restricting the matrix from Section~3 to \(H\times A\), then applying
the scalar homomorphism extending over \(G\times A\), gives the
determinant of the original representation tensored with the regular
representation of \(Q\). The latter has a filtration with trivial
factors over \(k\), which extends to free successive quotients over
\(B[A]\). The equality follows by block triangularity. The scalar map is
defined on the localized order because \(\Gamma_0\) injects into
\(\Gamma\) with open image. The target of the abelian projection is the
tower \(DEF_\infty/F\). Indeed \(\mathcal P\) maps onto \(\Gamma\)
because \(\Delta\) has order prime to \(p\), and the kernel of the
projection to \(\Delta\times\Gamma\) is finite. Deflation in the larger
tower keeps the full new \(A\). In this order the inner element differs
from the abelian pseudomeasure by multiplication by a unit by Section~2. Its
augmentation order \(d_h\) is therefore bounded independently of \(h\).

Choose \(p^e\) killing \((H\cap\mathcal P)/\Gamma_0\). The invariant
\(f_h=((Y_h)_1)^{p^e}\) belongs modulo \(p\) to \((R_0/p)[A]\) by
Frobenius. Its order there is \(D_h=p^e|Q|d_h\) for large \(h\), since
\(R_0/p\hookrightarrow B\) and the degrees in question are below
\(p^h\). Choose a lift \(c_h\in R_0[A]\). The difference \(c_h-f_h\) is
\(p\) times an invariant by torsion-freeness. In the invariants modulo
trace, annihilated by \(|Q|=p^s\), the class of \(a_1(X_h)\) is
therefore killed by \(c_h^s\).

Use the permutation basis given by representatives of
\((H\cap\mathcal P)/\Gamma_0\) lifted equivariantly. Any element of a
stabilizer sending a lift \(x\) to \(x\gamma\) with
\(\gamma\in\Gamma_0\) must fix it, since conjugation has finite order on
\(H\) and \(\Gamma_0\) is central torsion-free. The quotient of
invariants by trace is accordingly a sum of terms \(R_0[A]/p^b\), \(b\)
the \(p\)-valuation of a stabilizer order. For \(b>0\) map to the
polynomial ring over \(R_0/p^b\) truncated at total degree
\(M=p^{h-b+1}\) by sending generators to \(1+X_i\). This is valid since
\(v_p\binom{p^h}j\ge h-v_p(j)\ge b\) for \(0<j<M\). The multiplier has
order \(L=sD_h\) modulo \(p\), with \(bL<M\) for large \(h\). If it
kills \(z\), reduction modulo \(p\) forces \(z\) to vanish below degree
\(M-L\) modulo \(p\) by the leading form in the polynomial domain.
Truncate at \(M-L\) and divide \(z\) by \(p\) there, obtaining the same
annihilation problem modulo \(p^{b-1}\). Iteration shows its original
constant term is zero modulo \(p^b\). The argument includes \(L=0\). In
particular, for the cyclic choice here one may take any \(h\ge s\) with
\[
 p^{h-s+1}>s^2p^e|Q|d_\eta,\qquad p^h>\max\{d_\eta,p^e|Q|d_\eta\}.
\] Here \(d_\eta\) is the original number of elementary divisors in Part
I for \(D/F\), independent of \(h\). This choice works for
\(1\le b\le s\). No prime has to be fixed as \(h\) varies.

Deflating \(A\) to \(1\) thus sends \(a_1(X_h)\) to a trace. Transfer
commutes with this projection, since \(A\) lies in the target and the
coset sets are unchanged. The deflated \(y\) has the required boundary
for the enlarged set on the original tower. Section 1 and invariance
under integral unit determinants transport the congruence back to the
original data. Doing this for each block proves the induction. Finally
\(X\) is unlocalized and each orbit coefficient of \(a_1(X)\) is
divisible by the stabilizer order already over the original power series
ring because its \(p\)-valuation is detected at \((p)\). Thus the
resulting congruence is integral.

\section{Stage III: Integral determinant criterion and finite
descent}\label{E:iii-integral-determinant-criterion-and-finite-descent}

In this section \(p\) is odd and \(O\) is the integer ring of a finite
unramified extension \(E/\mathbf Q_p\), with Frobenius \(F\) acting on
coefficients. All group transfers below are extended linearly,
separately from \(F\). The notation \(\nu(U)\) means \(\log_p|U|\) for a
finite \(p\)-group \(U\).

\subsection{Labelled sets and the integral matrix
congruence}\label{E:labelled-sets-and-the-integral-matrix-congruence}

Let \(Q\) act on a commutative ring \(R\). Conjugation-equivariant
arrays \(x_U\in R^U\) are indexed by all subgroups of \(Q\). Write
\(a_S(x)=\sum_{U\ge S}\mu(S,U)x_U\). The conditions \[
 a_S(x)\in\operatorname{tr}_{N_Q(S)/S}(R^S)
 \qquad (S\le Q)                                                     \tag{F1}
\] are equivalent to the existence of a finite \(Q\)-set \(X\) with
equivariant labels \(b:X\to R\) such that \(x_U=\sum_{t\in X^U} b(t)\).
Indeed, Möbius inversion counts labels with exact stabilizer \(S\).
These points form free \(N_Q(S)/S\)-orbits. Conversely, for each
representative \(S\) of a conjugacy class of subgroups, choose a trace
witness \(b_S\in R^S\), and use the orbit \(Q/S\) with labels \(q b_S\).
This also proves closure under addition, multiplication and restriction
to any subgroup of \(Q\).

When \(R\) is finite free over a DVR fixed by \(Q\), the ring of arrays
satisfying (F1) contains inverses of its coordinatewise units. In fact
it is a full lattice in the array ring \(\prod_{[U]}R^{N_Q(U)}\), since
multiplying any array by \(|Q|\) gives (F1). Multiplication by such a
unit preserves the lattice and has unit determinant on the larger ring,
hence also on the lattice. Apply its inverse to the identity array.

Let \(C\triangleleft D\) be finite groups with \(Q=D/C\) a \(p\)-group.
For a square matrix \(B\) over \(O[D]\) and \(C\le V\le D\), let \(b_V\)
be the determinant after restricting the free modules to \(O[V]\) and
then abelianizing. With \(U=V/C\), put \[
 x_U=F^{\nu(U)}\operatorname{ver}_{V,C}(b_V)\in O[C^{\rm ab}].
\] These arrays satisfy (F1) with no invertibility assumption on \(B\).
This is a matrix form of Ritter--Weiss, arXiv:1004.2578, Proposition 5.
Here is a direct proof.

Quotient by \(C'\) first, which preserves cosets, commutes with the
determinant computation and leaves the target unchanged. We may assume
\(C\) abelian. By continuity we may expand the matrix entries as finite
labelled sums of terms \(a g\), where \(g\in D\) and \(a\) is a nonzero
Teichmüller lift. This follows from the expansion in base \(p\),
approximating modulo \(p^s\) by \(s\) digits and using repeated labels
for integer multiples. Work on column vectors, with left multiplication
on right modules. Choose representatives \(t_q\) of \(q\in Q\). In
computing \(b_C\), a term consists of a permutation of the basis
positions \((i,q)\) with a chosen summand \(ag\) of entry \((j,i)\) for
the arrow \((i,q)\mapsto(j,gq)\). Its weight is the sign times the
product over all arrows of \[
                    a\,t_{gq}^{-1}g t_q.
\] Changes of representatives cancel in this product. Right translation
of every \(q\) by \(h^{-1}\), retaining the chosen summands, gives a
left \(Q\)-action and conjugates the weight by \(h\).

The terms fixed by \(U\) are exactly the lifts of the terms for \(b_V\).
A labelled arrow on the quotient positions uniquely lifts, by using the
same summand on the entire source orbit. In each orbit choose
representatives \(t_{qU}r_u\) with \(r_u\) lifting \(u\in U\). For
\(v=t_{gqU}^{-1}g t_{qU}\in V\) the factors in \(C\) multiply to \[
                    \prod_{u\in U} r_{\bar v u}^{-1} v r_u
                       =\operatorname{ver}_{V,C}(v).
\] The scalar contributes \(a^{|U|}=F^{\nu(U)}a\). The permutation of
blocks has the sign of the quotient permutation since \(|U|\) is odd.
The permutations within blocks are translations by elements of odd order
and have sign \(+1\). Thus \(x_U\) is the sum of the weights fixed by
\(U\), proving (F1).

The same calculation applies to the restriction of a matrix from a
larger group to \(D\). The choice between right multiplication on row
vectors over left modules and left multiplication on column vectors over
right modules does not change the resulting abelian determinants. At a
linear character \(\lambda\) both give
\(\det((\operatorname{Ind}_V^D\lambda)(B))\). For example, using bases
\(t_q\) on the right and \(t_q^{-1}\) on the left, an arrow
\(g t_q=t_{gq}v\) becomes \(t_{gq}^{-1}g=v t_q^{-1}\) with exactly the
same coefficient \(v\). In matrix indices the resulting coefficient
arrays agree without inverting \(v\). It also applies to an integral
matrix over an Iwasawa group with abelian open normal subgroup \(C\),
finite \(p\)-group quotient and central open
\(\Gamma_0\simeq\mathbf Z_p\) in \(C\). Use the finite quotients by
\(\Gamma_0^{p^n}\). Compatible trace witnesses at all levels exist by
compactness: lift a witness for \(S\) at one level, if necessary taking
an \(S\)-invariant lift by a permutation basis. In detail, choose
representatives in \(C\) for \(C/\Gamma_0\) equivariantly. A stabilizer
must fix any representative, since it acts by translation by an element
of the torsion-free central subgroup and has finite order. Hence the
coefficient module is a permutation module over \(O[[\Gamma_0]]\), and
fixed vectors lift. Equivalently one may test trace membership on each
orbit coefficient, where it amounts to divisibility by the order of the
stabilizer in \(N_Q(S)/S\) acting on the set of \(S\)-orbits.

For localization at the prime \((p)\) in the central ring, clear a
common central denominator \(h\notin(p)\) in the matrix. The array of
\(hI\) is coordinatewise invertible in the localized ring, since the
substitution on \(T_0=\gamma_0-1\) is \(T_0\mapsto(1+T_0)^{|U|}-1\),
hence injective modulo \(p\), and \(F\) is an automorphism. The arrays
for \(hB\) and \(hI\) satisfy (F1), and their quotient satisfies it by
the lattice argument. The congruence extends by continuity to the
\(p\)-adic completion, since trace images are closed submodules in
finite modules over a complete DVR. If a prime-to-\(p\) central cyclic
factor \(\Delta\) is retained one can use \(O=\mathbf Z_p\) and the old
\(\Delta\)-coordinates throughout, or evaluate in each unramified
character block. In the latter coordinates transfer raises elements of
\(\Delta\) to \(|U|\), giving the Frobenius on that block.

\subsection{A finite criterion using only
normalizers}\label{E:a-finite-criterion-using-only-normalizers}

Let \(P\) be a finite \(p\)-group. Let \(a\) be a multiplicative map on
the additive group of virtual characters of \(P\) with values in
\(\overline{\mathbf Q}_p^\times\), equivariant for
\(\operatorname{Gal}(\overline{\mathbf Q}_p/E)\). For each \(V\le P\)
suppose \(u_V\in O[V^{\rm ab}]^\times\) satisfies \[
         \lambda(u_V)=a(\operatorname{Ind}_V^P\lambda)
         \qquad(\lambda\text{ linear}).
\] These elements are unique and conjugation-equivariant by Fourier
inversion.

\textbf{Proposition.} There is a unit of \(O[P]\) with determinant tuple
\(a\) if and only if for one representative \(C\) of each conjugacy
class of nontrivial proper subgroups, setting \(D=N_P(C)\) and
\(Q=D/C\), one has \[
 \sum_{C\le V\le D}\mu(1,V/C)F^{\nu(V/C)}
           \operatorname{ver}_{V,C}(u_V)
           \in\operatorname{tr}_{Q} O[C^{\rm ab}].                  \tag{F2}
\] Necessity follows from the integral matrix calculation applied after
restriction to \(D\). The restriction determinant evaluated at a linear
character equals the induced determinant by the coset description of
induction.

For sufficiency we first deduce (F2) for every
\(1\ne C\triangleleft D\le P\) by descending induction on \(|C|\), the
case \(C=P\) being automatic. For the full normalizer \(D=N_P(C)\)
consider the array of terms \(x_{V/C}\) inside the sum without \(\mu\).
The hypothesis gives (F1) at \(1\). For \(1<S\le Q\) let \(W/C=S\).
Apply induction to \((W,N_D(W))\), then apply
\(F^{\nu(S)}\operatorname{ver}_{W,C}\). Transfer is transitive and
equivariant, its image fixed by \(W\), and \(\mu(S,U)=0\) unless
\(S\triangleleft U\), by the maximal subgroup formula for the Möbius
function of a \(p\)-group. This yields (F1) at \(S\). Restrict the
labelled set to any subgroup of \(Q\) to deduce (F2) for all smaller
\(D\). The resulting conditions persist on division by any integral unit
determinant by (F1) and the necessity argument.

Lift \(u_P\) to a unit of \(O[P]\) by the local augmentation criterion
and divide by its determinant, arranging \(u_P=1\). For \(1\ne g\in P\),
use \(C=\langle g\rangle\), \(D=C_P(g)\) and \(Q=D/C\). Its array \(x\)
belongs to the ring \(\mathcal B\) of (F1), now with trivial action on
\(O[C]\). With \(\rho\) running over the \(p\) characters of \(C/C^p\)
acting by \(c\mapsto\rho(c)c\), set \(L(z)=\prod_\rho\rho(z)\). This
polynomial in the coefficients of \(z\) is defined over
\(\mathbf Z_p[C]\) by Galois invariance. The polynomial \(z^p-L(z)\) has
all coefficients divisible by \(p\), by reducing first modulo
\(\zeta_p-1\) and then contracting to \(\mathbf Z_p\). Here \(Q\) acts
trivially on \(O[C]\), so coefficient extraction in the group basis
sends (F1) arrays to (F1) arrays over \(O\). Therefore the integral
coefficient polynomial \((z^p-L(z))/p\) can be evaluated on these
coefficient arrays. Since \(L(x)\) is a coordinatewise unit, the inverse
lemma gives \[
              \frac1p\log\big(x^p/L(x)\big)\in\mathcal B .
\] Its coordinates equal the coefficients of \(\log x_U\) outside
\(C^p\), with the others set to zero. This follows by evaluating the
\(p\)-adic logarithm on characters, killing roots of unity, and summing
twists. On \(1+p\mathcal B\) it is the usual convergent series.

When \(U\ne1\) has nonzero Möbius weight, transfer sends \(v\) to
\(v^{|U|}\) since \(C\) is central in \(V\). If this generates \(C\),
the order of \(v\) is \(|V|\), so \(V\) is cyclic, and the elementary
abelian group \(U\) has order \(p\). Otherwise the coordinate is
supported on \(C^p\). At the coefficient of \(g\), (F1) at \(1\)
therefore says \[
 [g]\log u_C-\sum_{h^p=g} F([h]\log u_{\langle h\rangle})\in |Q|O.
\] Every root commutes with \(g\) and generates its own cyclic
overgroup.

Let \(X\in E[\operatorname{Conj}(P)]\) have \(\chi(X)=\log a(\chi)\) for
all irreducible \(\chi\), using character table inversion. Its image in
\(E[P^{\rm ab}]\) vanishes since \(u_P=1\). Induction and Fourier
inversion give \([g]\log u_C=|Q|X_{[g]}\). A conjugacy class of roots of
\(g\) contributes \(|C_P(g)|/|C_P(h)|\) roots, each with coefficient
factor \(|C_P(h)|/(p|C|)\). Consequently \[
       (1-\Psi/p)X\in\phi(\mathfrak a),
       \qquad \Psi(b[t])=F(b)[t^p],
\] where \(\phi\) sends elements to conjugacy classes and
\(\mathfrak a=\ker(O[P]\to O[P^{\rm ab}])\). The identity coefficient
follows by augmentation, and \(\phi(\mathfrak a)\) is the full integral
kernel of projection to the abelianization. By Chinburg--Pappas--Taylor,
arXiv:0904.2563, (3.2), Lemma 3.2 and Theorem 3.16, there is
\(v\in1+\mathfrak a\) with \((p-\Psi)\phi(\log v)=(p-\Psi)X\). On the
augmentation kernel \(\Psi\) is nilpotent, hence division by \(\det v\)
makes all logarithms zero and preserves \(u_P=1\).

Descend on \(|C|\) to show \(u_C=1\). For \(C<P\) take
\(C\triangleleft D\) of index \(p\) by the normalizer property. Then
\(u_D=1\) and induction of the trivial character shows that \(u_C\) has
augmentation one. Each character value has zero logarithm and is a unit,
hence a root of unity. The unit \(u_C\) thus has finite order, so is a
group element by loc. cit., Theorem 3.14 applied to the abelian group
\(C^{\rm ab}\). It is fixed by \(D/C\). If \(C\ne1\), (F2) gives
\(u_C-1\) in the trace ideal, impossible for distinct fixed elements
since their coefficients in a trace are divisible by \(p\). For \(C=1\)
augmentation suffices. All residual coordinates are \(1\) by monomiality
of finite \(p\)-groups.

\subsection{Passage to the infinite
group}\label{E:passage-to-the-infinite-group}

Apply Johnston--Nickel, arXiv:2010.03186, Theorem 11.14 for reduction to
\(p\)-elementary subquotients at an odd prime. Equivalently use the
first injection of Theorem 11.5 on central units modulo integral reduced
norms. No injectivity of relative \(K_0\) is invoked. For
\(\mathcal G=\Delta\times\mathcal P\), let \(\Gamma_0\) be a central
open copy of \(\mathbf Z_p\), and form
\(B_n=\mathcal G/\Gamma_0^{p^n}=\Delta\times P_n\). For \(d\) the
characteristic defect, the restriction of \(j_\chi(d)\) to induced
linear characters equals the abelian unit evaluated at the inducing
character with the cyclotomic variable retained, by (4.3) and the
restriction and quotient rules immediately following it. In particular
it belongs to the unit group of a power series ring over some finite
coefficient extension by monomiality. Evaluating at cyclotomic
augmentation yields the finite tuple in each unramified \(\eta\)-block.
There is no direct evaluation of arbitrary fractions at augmentation.

For \(1\ne C\triangleleft D\le P_n\) take inverse images
\(\widehat C,\widehat D\) including \(\Delta\). The commutator
\(\widehat C'\) is finite, so the unlocalized defect congruence on
\((\widehat D/\widehat C',\widehat C/\widehat C')\) projects to (F2),
preserving cosets and yielding the coefficient Frobenius from transfer
on \(\Delta\). Thus the proposition gives one unit for each block and
hence a unit of \(\mathbf Z_p[B_n]\) with the required determinants. The
images of \(\Lambda(\mathcal G)^\times\) in these finite group ring unit
groups are surjective by the local augmentation criterion in each block.
The unramified blocks are the Galois orbits of the prime-to-\(p\)
characters. On a representative \(\eta\) the linear unit \(u_V\) is the
projection of \(d_{\widehat V}\) to \(V^{\rm ab}\) with \(\Delta\)
evaluated at \(\eta\). Indeed evaluating at a finite linear character of
\(V\) is induction from \(\widehat V\) followed by cyclotomic
augmentation. Thus these units do give the input required for every
subgroup, with a single Galois-equivariant tuple. The nonempty closed
conditions on \(\Lambda(\mathcal G)^\times\) giving all determinants at
level \(n\) are nested, hence have a common unit \(u\) by compactness.
For each open-kernel \(\chi\), the function
\(j_\chi(d/\operatorname{nr}u)-1\) vanishes at all finite-order
cyclotomic characters by the type W rule before (4.3). Weierstrass
preparation over a fixed finite coefficient extension makes it
identically zero. The isomorphism in (4.3) proves
\(d=\operatorname{nr}u\).

The \(p\)-elementary subquotients in this reduction have the required
form. If the quotient by a central open \(\mathbf Z_p\) is
\(\Delta\times P\), the preimage of the cyclic \(\Delta\) is abelian and
its prime-to-\(p\) torsion lifts \(\Delta\) isomorphically, by the
primary decomposition of this abelian profinite group. This lift is
central since commutators with it lie in the torsion-free central
kernel. The preimage of \(P\) is pro-\(p\) and complementary. Thus
{[}JN, Theorem 11.14{]} applies. On the elementary towers the element
\(yu\) has boundary \(-[C_S]\) and reduced norm \(\Phi_S\), proving the
existence assertion A by that theorem.

\section{Stage IV: Specialization and the integral ETNC for Tate
motives}\label{E:iv-specialization-and-the-integral-etnc-for-tate-motives}

This part is a separate implication. Suppose the \textbf{existence}
assertion of the one-dimensional EIMC holds on the real cyclotomic tower
used below. For \(r=0\) we also use the abelian minus ETNC at zero
{[}BBDS, Theorem B(a){]}. We explain the descent without division by a
regulator and without a characteristic-element specialization at a pole.

\subsection{The datum at finite level}\label{E:the-datum-at-finite-level}

Let \(L/K\) be finite Galois, \(K\) totally real, \(L\) CM, \(p\) odd,
\(r\leq0\), \(k=1-r\), and \(j\) complex conjugation. Put
\(e_r=(1+(-1)^k j)/2\). By functoriality we can first enlarge \(L\) to
\(L(\mu_p)\), a Galois CM extension, and then project back {[}EN,
Section~5.3{]}. Write \(L\) for this enlargement. Let \(L_\infty=LK_\infty\),
let \(L_n\) have degree \(p^n\) over \(L\) in this tower, and write \[
 \mathcal D=\operatorname{Gal}(L_\infty/K),\quad
 G_n=\operatorname{Gal}(L_n/K),\quad
 Z=\operatorname{Gal}(L_\infty/L),\quad
 \mathcal G=\mathcal D/\langle j\rangle .
\] The group \(Z\) is central by the embedding into
\(\operatorname{Gal}(L/K)\times\operatorname{Gal}(K_\infty/K)\), and
maps isomorphically to its image in \(\mathcal G\). The full cyclotomic
character \(\chi_{\rm cyc}=\omega\kappa\) factors through
\(\mathcal D\). Choose \(S\) containing infinity, primes over \(p\) and
ramification and take \(T\) outside \(S\) containing primes of two
different residue characteristics. These choices work at every layer,
including the torsion-free condition for modified units.

Use \(R_n=e_r\mathbf Z_p[G_n]\), \(A_n=R_n[1/p]\). Under
\(\iota:\mathbf C\simeq\mathbf C_p\), our analytic coordinates are \[
 \Theta_{n,\rho}(r)=
 \iota L_S(r,\iota^{-1}\check\rho)\,
 \prod_{v\in T}\det(1-q_v^k\rho(f_v^{-1})),
\] where \(f_v\) is arithmetic Frobenius, \(q_v=Nv\), and \(\rho\) is in
the \(e_r\) block. At zero write \(\Theta_n^*\) for the tuple using the
first nonzero complex coefficients. Put \[
 B_n=R\Gamma(\mathcal O_{K,S},R_n^\#(k)),\qquad
 D_n=\operatorname{cone}\left(B_n\longrightarrow
    \bigoplus_{v\in T} R\Gamma(k(v),R_n^\#(k))\right)[-1].
\] Here \(k(v)\) denotes the residue field. On a free coefficient module
the action is right multiplication by the inverse group element times
the Tate character.

We recall precisely the finite comparison being used. At \(r<0\), {[}Ni,
Theorem 5.10{]} and {[}JN, proof of Theorem 12.4{]} give concentration
of \(D_n\) in degree two with finite cohomologically trivial group. The
ETNC in this sign is equality of the reduced determinant of a square
presentation and \(\Theta_n(r)\) modulo \(\operatorname{nr}K_1(R_n)\).
No abelian-Sylow assumption enters this equivalence. At \(r=0\) use the
minus part of the canonical leading term class {[}BS, Lemma 7.4, (38),
Proposition 11.3 and the ensuing comparison in Section~11.2{]}. The
trivialization is the complex Dirichlet map on rational cohomology
transported to \(\mathbf C_p\). We need the class only on a rational
quotient where this cohomology is zero. Here are details fixing the
degree and eliminating a possible ambiguity about the map at \(T\).

Let \(W_T\) be the compact Weil complex in the notation of {[}BKS,
Proposition 2.4, (6){]} with the nonabelian construction as in {[}BS,
proof of Lemma 7.4{]}. Its derived linear dual shifted by \(-2\) is the
integral regulator complex \(C_T^{\rm reg}\) in degrees zero and one for
our auxiliary \(T\). With \(T\) first empty, the rational correction
term in (6) dies after derived \(p\)-completion. The remaining compact
complex is \(R\Gamma_c(\mathcal O_{L_n,S},\mathbf Z_p)\) by reduction
modulo \(p^a\) and inverse limit, using the constant-sheaf
multiplication-by-\(p^a\) triangles. The Weil complex is perfect so
completion is tensoring by \(\mathbf Z_p\). Artin--Verdier duality
therefore identifies the minus part of the completed
\(C_{\varnothing}^{\rm reg}\) with \(B_n[1]\). Ordinary infinite-place
terms at twist zero are killed by the minus projector.

Let \(F_T\) be the \(p\)-part of the direct sum of residue
multiplicative groups above \(T\). The triangle
\(W_{\varnothing}\to W_T\to F_T^\vee[-2]\) after completion, dualized
and shifted by \(-2\), gives on the minus part \[
 F_T^-[-1]\longrightarrow (\mathbf Z_p\otimes C_T^{\rm reg})^-
 \longrightarrow B_n[1]\longrightarrow F_T^-[0] .
\] Here
\(\operatorname{Ext}^1_{\mathbf Z_p}(F_T^\vee,\mathbf Z_p)=F_T\). By
Shapiro and the finite field computation the first term is the direct
sum of the local complexes below. Thus on any rational quotient where
\(B_n\) is acyclic, the regulator complex has the same relative
determinant as \(D_n[1]\), by multiplicativity. No identification of the
connecting arrows is required. The shifts here agree with the units
occurring in degree one of the mapping fibre {[}BS, (59){]} and degree
zero of the regulator complex {[}BS, Lemma 7.4{]}. This calculation
avoids relying on an implicit shift in (61).

For a perfect complex acyclic in a rational summand, use the determinant
\textbf{even to odd} of its split differential, meaning differential on
the complements of cycles and inverse differential on boundaries. We use
stable integral identifications of the two parity sums. Their choice
changes the determinant by an integral \(K_1\) image. Thus a two-term
map in degrees \(0,1\) gives its usual determinant. In the boundary
convention where a module in degree zero has positive class, this is the
determinant of the \textbf{negative} of the complex class. In \(D_n[1]\)
the local factor is the determinant of \(1-q_v^k f_v^{-1}\), since the
triangle is \[
 \bigoplus_{v\in T} R\Gamma(k(v),R_n^\#(k)) \longrightarrow
 D_n[1]\longrightarrow B_n[1]\longrightarrow .
\] Each local differential is injective with rational inverse since
\(q_v^k>1\) and the Frobenius has finite order. In a rational summand
where \(B_n\) is acyclic the finite obstruction, up to a uniform inverse
convention, is thus the ratio of the analytic value to the even-to-odd
determinant for \(D_n[1]\). In using a projection of orders below we
take the relative class over that projected order, not a list of
separate equalities modulo maximal-order units. The regulator supplies
no map on a zero cohomology space.

\subsection{Specializing on the full acyclic
quotient}\label{E:specializing-on-the-full-acyclic-quotient}

Let \(\Lambda=\mathbf Z_p[[\mathcal G]]\), with \(C_S\) on
\(L_\infty^+/K\) as in {[}JN, (5.2){]}. The map \[
 \tau_{n,k}:\Lambda\longrightarrow R_n,\qquad
 \bar x\longmapsto\chi_{\rm cyc}(x)^k e_r x_n
 \quad (x\in\mathcal D)
\] is well-defined since the two signs from \(j\) cancel. Its derived
base change of \(C_S\) is \[
 C_n=R\Gamma_c(\mathcal O_{K,S},R_n^\#(r))[3].
\] Indeed the inverse action changes the twist \(1\) to \(1-k\). More
explicitly the kernel of the surjection on orders is generated by the
central non-zero-divisor \(z^{p^n}-\chi_{\rm cyc}(z)^{kp^n}\) for a
generator \(z\) of \(Z\). This follows by monic power series division
and the basis indexed by \(\mathcal G/Z\), or by twisting and taking the
finite quotient. The resulting two-term resolution computes derived base
change. On continuous compact cochains it gives precisely the cochains
with quotient coefficients, since the quotient module is finite free
over \(\mathbf Z_p\) and the coefficient surjection admits continuous
\(\mathbf Z_p\)-linear sections. This is the coefficient change in
{[}JN, proof of Proposition 5.2{]} with the twist included. The
archimedean sign is \((-1)^{r+k}=-1\). By finite-level Poitou--Tate
duality, \[
 R\operatorname{Hom}_{\mathbf Z_p}(C_n,\mathbf Z_p)\simeq B_n .
\] The dual is contragredient, identified with the group-ring dual by
the identity-coefficient pairing. In particular the even-to-odd
determinant of \(B_n[1]\) on an acyclic quotient is that of \(C_n\) with
involution \(\#\), modulo integral determinants. Dualizing transposes
each split map and reverses the direction of parity, and the shift
reverses parity once more. Any determinant of minus identity on a
rational boundary in this acyclic calculation is an integral
determinant. Its projective class in the rational algebra is an
alternating sum of the images of the integral term classes by downward
splitting, so the determinant is the corresponding product of
determinants of minus identity on those terms.

For \(r<0\) use the full order. For \(r=0\) choose \(m\) so that
\(Z^{p^m}\) is contained in the decomposition groups at every finite
prime of \(S\). This is possible since each such group is open. Away
from \(p\) use the infinite order of the cyclotomic Frobenius, and at
\(p\) use the infinite local cyclotomic tower. For \(n>m\) set
\(Z_{m,n}=Z^{p^m}/Z^{p^n}\) and take \[
 b=1-|Z_{m,n}|^{-1}\sum_{z\in Z_{m,n}} z,\qquad
 R'_n=bR_n,\qquad A'_n=bA_n.
\] Here and below \(b=1\) for \(r<0\). The quotient \(R'_n\) is the
\textbf{image order}, not its normalization. On the high part \(b\),
\(D_n\) is rationally acyclic at zero. Indeed odd rational \(S\)-units
and the transposed Selmer module rationally have the character of the
minus part of the \(S\)-place module. Infinite places contribute
nothing, and the finite permutation modules are trivial on \(Z_{m,n}\).
The complex order-of-vanishing formula gives nonzero
\(L_S(0,\check\rho)\) there. The same rational acyclicity for
\(B_n,C_n\) follows from the local triangle and duality. At \(r<0\) it
follows on the full block from {[}Ni{]}.

We now justify the use of the EIMC on this entire quotient at once.
Write \(\mathcal Z=\mathbf Z_p[[Z]]\) and let \(z\) generate \(Z\).
Regard \(Z\) as the indicated subgroup of \(\mathcal G\). On
\(\mathcal Z\) the map to \(A'_n\) is evaluation at \[
 z\longmapsto \chi_{\rm cyc}(z)^k \xi,\qquad
 \xi^{p^n}=1,
\] with \(\xi^{p^m}\ne1\) when \(r=0\). Localize \(\mathcal Z\) away
from the union of the finitely many kernels of these evaluations. For
\(r<0\) include every root, including the trivial one. These kernels are
height-one primes by Weierstrass preparation. The residue algebra of
\(\Lambda\) at their product, after this localization, is \(A'_n\). More
explicitly, the residue of the central ring is the product of the fields
\(\mathbf Q_p(\xi)\), one per Galois orbit, by the Chinese remainder
theorem. The algebra map onto \(A'_n\) is surjective since the images
include the scaled group basis. The two sides have equal ranks over this
central product, as lifts of \(\mathcal G/Z\) correspond to
representatives of \(\mathcal D/(\langle j\rangle Z)\) and the sign cuts
out one of each pair. This proves the assertion without assuming the
tower a direct product.

Take a bounded projective representative of \(C_S\) with a stable
identification of its parity sums, possible by the boundary equality in
the EIMC. At the indicated semilocal base it becomes split exact. In
fact after reduction at each maximal ideal it is acyclic by the
preceding identification. Starting from the top degree, Nakayama gives
surjectivity of the last differential and its projective target permits
splitting. Continue downwards. The even-to-odd isomorphism over this
localization therefore gives a \(K_1\) element whose generic boundary is
\(-[C_S]\). After extension to the total algebra its quotient with the
EIMC element comes from \textbf{one} element of \(K_1(\Lambda)\) by
exactness. We can thus adjust the isomorphism stably by that integral
element to give generic reduced norm \(\Phi_S\). The residue gives the
determinant of \(C_n\) modulo \(\operatorname{nr}K_1(R'_n)\). This
construction never specializes a fraction with an unspecified
denominator.

For the coordinate \(\rho\) of \(B_n[1]\), duality requires evaluation
for \(\check\rho\). The finite character on \(\mathcal G\) is
\(\chi=\check\rho\,\omega^k\), and the cyclotomic parameter in
\(j_\chi\) is evaluated at \(\kappa^k\). Indeed the split determinant is
computed on \(g\mapsto\chi(g)\bar g\), so the adjusted isomorphism is
regular here. The restriction of the central denominators is nonzero at
the specialization by their construction. Equations (5.3)--(5.6) of
{[}JN{]} give \[
 L_{p,S}(1-k,\check\rho\,\omega^k)
    =\iota L_S(r,\iota^{-1}\check\rho).
\] For \(r<0\) this is direct. For \(r=0\) the linear interpolation at
zero suffices. To see this, decompose \(\check\rho\) by Brauer induction
projecting to its central character on \(\langle j\rangle Z_{m,n}\).
Each term can be taken induced from a linear character of a subgroup
containing that central group. Indeed extend from a subgroup \(U\) to
\(U\langle j\rangle Z_{m,n}\) by the selected central character if it
agrees on the intersection, and discard the term otherwise. This is
precisely projection of the induced character to that central type. Each
inducing character is odd, nontrivial on \(Z_{m,n}\), and its base field
is totally real. There is no zero at any place of the pulled-back \(S\)
by the decomposition-group choice. After twisting by \(\omega\), apply
{[}JN, (5.4){]} at zero to each linear character and use induction of
the \(p\)-adic functions and complex Artin formalism. Thus even virtual
subtraction uses only nonzero values. Including the \(T\) terms proves
the projected comparison.

This proves the claimed ETNC implication for every \(r<0\). For \(r=0\)
the remaining argument concerns the full leading term class, not the
equality just proved on the quotient.

\subsection{Recovering the missing leading terms at
zero}\label{E:recovering-the-missing-leading-terms-at-zero}

Let \(\alpha_n\) be the canonical finite minus ETNC obstruction class.
It maps to zero over the order \(R'_n\) by the projected comparison.
Work with \(\mathbf C_p\) coefficients on the rational side, using
{[}BS, Section~11{]} with \(\iota\) fixed. The rational relative group injects
into this group by the reduced norm isomorphism over local fields and
the relative exact sequence. Also \(K_0(R_n)\to K_0(A_n)\) is injective
by independence of projective characters. Represent \(\alpha_n\) by an
invertible central tuple. Its restriction to the high coordinates comes
from \(K_1(R'_n)\). Since \(R_n\) is semilocal, its units surject onto
the units of \(R'_n\). Indeed the Jacobson radical maps into the radical
of the quotient, and modulo the radical the quotient merely deletes
simple factors. Units generate \(K_1\) of semilocal rings. Correcting by
the lift gives a representative \(a_n\) such that \[
 (a_n)_\rho=1\quad\text{whenever }\rho|_{Z_{m,n}}
                        \text{ is nontrivial}.
\] Extend the tuple by \(1\) in the plus part. No compatibility of these
choices in \(n\) is needed.

For \(U\le G_0\) containing \(j\), let \(U_n\) be its full inverse
image. Its abelianization contains \(Z_{m,n}\) injectively, since
commutators are trivial in the cyclotomic quotient and \(Z_{m,n}\)
injects there. When \(j\) survives in \(U^{\rm ab}\), restriction to
\(U_n\) and projection to \(U_n^{\rm ab}\) give a CM abelian extension
of a totally real field. By {[}EN, Section~5.3{]} and {[}BBDS, Theorem B(a){]}
the corresponding minus class vanishes. Thus a unit
\(v_n\in\mathbf Z_p[U_n^{\rm ab}]^\times\) exists with \[
 \lambda(v_n)=a_n(\operatorname{Ind}_{U_n}^{G_n}\lambda)
\] for all odd linear \(\lambda\), and with value \(1\) on the even
components. Here a tuple is extended multiplicatively to virtual
characters. For \(\lambda\) nontrivial on \(Z_{m,n}\) all induced
constituents retain this central character. Hence \(v_n-1\) is supported
in Fourier coordinates trivial on \(Z_{m,n}\). It is invariant under
translation by that group, as can be seen after extending scalars to
\(\mathbf C_p\). Its \textbf{integral group-basis coefficients} are
therefore constant along its cosets. In particular \[
 \operatorname{pr}_{U^{\rm ab}}(v_n)
       \in 1+p^{n-m}\mathbf Z_p[U^{\rm ab}].
\] For any odd irreducible of \(G_0\), use Brauer induction projected
just to the sign of \(j\) as above. Every inducing subgroup and odd
linear character meets exactly the preceding condition on
\(U^{\rm ab}\). Inflation to \(G_n\) commutes with induction from full
preimages. Evaluating the congruences and multiplying with the integral
Brauer coefficients gives \[
 \operatorname{pr}_{G_0}(a_n)\longrightarrow 1
         \quad\text{in every coordinate}.
\] All projected tuples represent the same class \(\alpha_0\) by
quotient functoriality. Their common coset of the integral determinant
group is closed, since \(R_0^\times\) is compact and maps onto the
determinant image. Therefore \(\alpha_0=0\). This proves the implication
at zero, including characters whose \(S\)-truncated values vanish. It
does not prove nonvanishing of the Gross regulator. In fact the proof
makes no identification of a complex leading coefficient with a
\(p\)-adic derivative.

\subsection{An explicit finite bound for
descent}\label{E:an-explicit-finite-bound-for-descent}

The last limit can be replaced by a single layer. Set \(t=v_p(|G_0|)\)
and \(n\ge m+t+1\). In a finite splitting field the projected tuple is
congruent to \(1\) modulo \(p^{t+1}\). To make the following argument
over \(\mathbf Q_p\) one can work from the start with the rational minus
obstruction, which is rational by {[}EN, Section~5.2{]}. Equivalently any
representative of its image over \(\mathbf C_p\) differs from a rational
one by integral determinants and is therefore rational. For a projected
coordinate \(a_\rho\), its logarithm divided by \(\rho(1)\) lies in
\(p\mathcal O_{\overline{\mathbf Q}_p}\) since \(\rho(1)\) divides
\(|G_0|\). The exponential gives a Galois-equivariant root \(b_\rho\),
with \(v_p(b_\rho-1)\ge t+1-v_p(\rho(1))\). Consequently \[
 1+\sum_{\rho\ \mathrm{odd}}(b_\rho-1)
       \frac{\rho(1)}{|G_0|}\sum_{g\in G_0}\rho(g^{-1})g
       \quad\in 1+p\mathbf Z_p[G_0].
\] Its determinant tuple is the projected tuple. The factor \(\rho(1)\)
in the idempotent exactly pays for extracting the root. This gives the
same conclusion with that one value of \(n\). The earlier closedness
proof needs no explicit bound.

The recovery argument can also be read as a detection statement. A class
at level \(n\) having zero image both in the high quotient and on the
indicated abelian subquotients has zero projection at level zero once
\(n\ge m+t+1\), provided its projection is rational. The high quotient
alone cannot supply this assertion. For example a scalar \(p\) on the
trivial coordinate of a cyclic group of order \(p^n\) and \(1\) on all
other coordinates has zero high class but nonunit augmentation. The
analogous minus example is obtained by adding a central factor of order
two and using its sign in place of the trivial coordinate. It fails the
abelian test. This is a group-ring example, with no claim of motivic
realization.

\section{Stage V: Comparisons, checks and points for
review}\label{E:v-comparisons-checks-and-points-for-review}

\textbf{One-dimensional EIMC.} Johnston--Nickel {[}JN, arXiv v3, 6
December 2024{]} formulate the existence question in Conjecture 5.4.
Theorem 5.5 records the case with the vanishing \(\mu\) hypothesis from
Ritter--Weiss and Kakde. Corollary 1.2 removes this hypothesis for
abelian Sylow pro-\(p\) and includes uniqueness. Their Theorem 1.3 is
the corresponding result for negative twists with abelian Sylow. The
present proof uses the abelian result with exactly its stated
hypotheses. The analytic input from Ritter--Weiss is the congruence, not
their conclusion with \(\mu=0\).

\textbf{Same-day preprints.}
\href{https://zenodo.org/records/25698628}{Wu--Peng, EIMC v1.0.0}
require injectivity of abelianization on the \textbf{set} of \(p\)-th
powers of the full Sylow pro-\(p\) subgroup. They also give uniqueness,
and a separate rational \(SK_1\) assertion under centrality.
\href{https://zenodo.org/records/25698968}{Wu--Peng, Tate twists v1.0.1}
require \(P^p\cap P'=1\) for \(P^p\) the \textbf{subgroup} generated by
the powers. These conditions should not be conflated. Both are violated
by the group \(P=\langle a,b\mid a^9=b^3=1,\ bab^{-1}=a^4\rangle\) at
\(p=3\), or its product with a central cyclotomic group in the infinite
case. Our existence proof does not impose either condition. We
claim no extension of the uniqueness conclusion. Neither preprint is
used as a premise.

\textbf{Check on a nonabelian group.} In this example take the centre
\(C=\langle a^3\rangle=P'=P^3\). For \(Q=P/C\) the subgroups have
weights \(1,-1,3\) according as they have order \(1,3,9\). The transfer
from the inverse image \(V\) to \(C\) is \(v\mapsto v^{[V:C]}\) by
centrality. The companion script tests the integral matrix congruence
for 160 elements of \(\mathbf Z[P]\), including 80 with zero
augmentation. Of these, 136 give divisibility by \(9\) but not by \(27\)
in at least one coefficient. It also checks 3,688 binomial valuations.
These are algebra checks, not examples of a nonzero arithmetic
obstruction. The separate 72 Dirichlet value checks in Stage I do not
test noncommutative descent.

\textbf{Review priorities.} The most consequential step in Stage I is the
identification of the first-order compact connecting map with (4). In
Stage II it is essential that the trace calculation hold at every
intermediate normalizer and that the auxiliary extension survive the
abelian projection before applying Frobenius powers. In Stage IV the base
change must be made on the entire image order, and the specialization of
an adjusted parity isomorphism must be used instead of evaluation of an
arbitrary \(K_1\) fraction. A failure of the leading-term comparison at
zero would not affect the negative twists. Neither finite descent step
is used for A. Part I does not prove \(\mu=0\) or give a finite-layer result
at \(p=2\).

\subsection{Sources by proof step}\label{E:sources-by-proof-step}

\begin{itemize}
\tightlist
\item
  {[}JN{]} H. Johnston and A. Nickel,
  \href{https://arxiv.org/pdf/2010.03186}{An unconditional proof of the
  abelian equivariant Iwasawa main conjecture and applications}. See
  \href{https://preprint.press.jhu.edu/ajm/sites/default/files/AJM-johnston-nickel.pdf}{publisher's
  preprint}. Use Sections~4--5 for conventions, Proposition 7.4 for the abelian
  height-one comparison, Section~11 for elementary reduction, Section~12 for the
  finite formulation.
\item
  {[}RW{]} J. Ritter and A. Weiss,
  \href{https://arxiv.org/pdf/1004.2578}{On the ``main conjecture'' of
  equivariant Iwasawa theory}, Propositions 5--6, Remark B and Section~3. {[}RW
  II{]} \href{https://arxiv.org/pdf/1001.2091}{Congruences between
  abelian pseudomeasures, II}, Theorem, Proposition 2 and the
  special-cusp argument.
\item
  {[}Lim{]} M. F. Lim,
  \href{https://arxiv.org/pdf/1104.1484}{Poitou--Tate duality over
  extensions of global fields}, Theorems 4.1.2 and 4.2.6. We use finite
  duality, local invariants, and compatibility of the cup and trace
  maps. Other standard inputs in Stage I are class field theory,
  Chebotarev, and the \(S\)-unit theorem.
\item
  {[}CPT{]} T. Chinburg, G. Pappas and M. J. Taylor,
  \href{https://arxiv.org/pdf/0904.2563}{The determinantal image}, Section~3,
  especially Theorems 3.14 and 3.16. The coefficient ring in Stage III is
  unramified with its Frobenius automorphism.
\item
  {[}BF{]} D. Burns and M. Flach,
  \href{https://www.maths.tcd.ie/EMIS/journals/DMJDMV/vol-06/21.html}{Tamagawa
  numbers for motives with (non-commutative) coefficients}, Doc. Math. 6
  (2001), 501--570. {[}EN{]} N. Ellerbrock and A. Nickel,
  \href{https://arxiv.org/pdf/2203.12945}{Integrality of Stickelberger
  elements and annihilation of natural Galois modules}, Sections~5.2--5.3,
  rationality and functoriality in the required signs.
\item
  {[}Ni{]} A. Nickel,
  \href{https://arxiv.org/pdf/1109.5525}{arXiv:1109.5525}, Theorem 5.10
  and proof, with \(n=1-r>1\), \(S\) containing the \(p\)-adic places
  and nonempty \(T\) away from \(S\).
\item
  {[}BKS{]} D. Burns, M. Kurihara and T. Sano,
  \href{https://arxiv.org/pdf/1407.6409}{On zeta elements for the
  multiplicative group}, Proposition 2.4. {[}BS{]} D. Burns and T. Sano,
  \href{https://nms.kcl.ac.uk/david.burns/web_page/sbGm.pdf\#page=76}{On
  non-abelian zeta elements for Gm}, author manuscript, Lemma 7.4 and
  Section~11.2 for the nonabelian comparison. See pp.~76--77 in the indexed
  copy. The numbering is version dependent and the old author URL can
  redirect to the current homepage.
\item
  {[}BBDS{]} D. Bullach, D. Burns, A. Daoud and S. Seo,
  \href{https://dominikbullach.github.io/scarcity.pdf}{Dirichlet
  L-series at zero and the scarcity of Euler systems}, Theorem B(a),
  abelian CM over totally real after inverting two. Used only in
  recovery of the missing coordinates at zero.
\end{itemize}

\beginpaperpart{The common kernel and relative uniqueness}

\section{What the two invariants determine}

Let $K$ be a finite extension of $\QQ_p$ with ring of integers $\OO$ and
residue field $k$. Write $\Lambda_G=\OO[[G]]$ for a compact $p$-adic Lie
group $G$. When $G$ has an open normal lattice $L\simeq\ZZ_p^d$, write
$\QG_G$ for its semisimple total quotient ring, described in
Section~\ref{U:sec:base}. Use the relative group for the ring map
$\Lambda_G\to\QG_G$ and put
\[
 \J(G)=\ker\left(K_1(\QG_G)
 \xrightarrow{(\Nrd,\partial)}
 Z(\QG_G)^\times\times K_0(\Lambda_G,\QG_G)\right).
\]
Thus $\J(G)=\SK(\QG_G)\cap\operatorname{im}K_1(\Lambda_G)$ by exactness.
Every nonempty fibre of the displayed map is a torsor for $\J(G)$.

\begin{thm}[Relative uniqueness]\label{U:main}
If $G$ has an open centre, then $\J(G)=1$. In particular this holds for
every extension of $\ZZ_p^d$ by an arbitrary finite normal subgroup, with
no splitting hypothesis, for all $d\ge0$, $p$ and $K$.
\end{thm}

One-dimensional equivariant Iwasawa theory asks for a common preimage
of analytic and algebraic data. See the introduction and Lemma 3B of
Ritter--Weiss \cite{U:RW}. Theorem~\ref{U:main} gives uniqueness whenever the
two specified invariants are fixed. It makes no assertion of arithmetic
existence. The full reduced Whitehead group need not be controlled by this
argument. In fact the relative boundary embeds that entire group into
relative $K_0$ in the setting of the theorem.

For a normal lattice $L$ set
\[
 \Delta=G/L,\qquad C=C_G(L),\qquad N=C/L,\qquad V=G/C.
\]
The finite group $V$ acts faithfully on $L$ and acts on the isomorphism
classes of simple $kN$-modules. Write $\J(G)_\ell$ for the $\ell$-primary
subgroup. For the formula below use a sufficiently large splitting
$p$-modular system. More explicitly we require splitting fields for
$\Delta$ and its subgroups in both characteristics and for the twisted
stabilizer algebras in Section~\ref{U:sec:cliff}. We require $K$ to contain
all roots of unity of each order $h$ used below and of order the exponent
of the Sylow $\ell$-group under study.
We allow intertwiners rescaled to have root-of-unity
multipliers over $K$. These finite requirements can always be met by a
finite extension. No descent of the formula to arbitrary smaller fields is
asserted.

\begin{thm}[Finite actions]\label{U:finite}
For arbitrary coefficients, $|V|$ annihilates $\J(G)$.
Suppose $\ell\ne p$ and a Sylow $\ell$-subgroup of $V$ is abelian.
Under the splitting assumptions, for each representative
$\psi\in\IBr(N)/V$ choose a Sylow $\ell$-subgroup $T_\psi$ of $V_\psi$,
the stabilizer of $\psi$. On $T_\psi$ take the alternating pairing of the
Clifford multiplier of $\psi$, with radical $R_\psi$. Set
\[
 h_\psi=\sqrt{|T_\psi/R_\psi|},\qquad
 e_\psi=\exp(T_\psi/R_\psi),\qquad q_\psi=h_\psi/e_\psi .
\]
With the trivial group assigned exponent one, there is an isomorphism
\begin{equation}\label{U:formula}
 \J(G)_\ell \simeq
 \prod_{\psi\in\IBr(N)/V}\ZZ/q_\psi\ZZ .
\end{equation}
If $p\nmid |V|$ and every Sylow subgroup of $V$ is abelian, this
determines the whole group.
\end{thm}

In a symplectic decomposition with pair orders
$\ell^{a_1}\ge\cdots\ge\ell^{a_r}>1$, the order $q_\psi$ is the product of
all pair orders except the largest, with empty product one. In particular
there is no $\ell$-obstruction if the abelian Sylow $\ell$-subgroup needs at
most three generators. Section~\ref{U:ex} gives sharp examples.

\section{Inverting only the coefficient prime}\label{U:sec:p}

Let $\Art(G)$ be the kernel on $K_1(\Lambda_G)$ of the determinants of
all finite-image continuous representations over $\overline{\QQ}_p$,
using the given coefficient embedding. A prime on a profinite group
denotes its closed derived subgroup.

\begin{thm}\label{U:pinv}
Let $P$ be a pro-$p$ Sylow subgroup of $G$. Suppose $P'$ is finite, or
$p\ge5$ and $P'$ has a finite normal subgroup with procyclic quotient.
Then
\[
 \Art(G)=\ker\bigl(K_1(\Lambda_G)\longrightarrow
                         K_1(\Lambda_G[1/p])\bigr).
\]
No splitting condition on $K$ is needed.
\end{thm}

\subsection*{Finite inputs}
For a finite group $F$, use $\Art(F)$ in the same sense. We use Oliver's
two results as stated in Izychev--Venjakob \cite[Theorems 2.23 and 2.43]{U:IV}.
For a finite $p$-group $F$, $\Art(F)$ is isomorphic to
\[
 \widetilde B_0(F)=H_2(F,\ZZ)\big/\sum_{A\le F,\ A\ {\rm abelian}}
                      \operatorname{im} H_2(A,\ZZ).
\]
For any finite $F$, $\Art(F)$ is generated by the images of the corresponding
kernels for subgroups $D\times T$, with $D$ cyclic of order prime to $p$
and $T$ a $p$-group, under extension of scalars. These are the
$p$-elementary groups of \cite[p.~12]{U:Ol}. In particular the kernels are
finite, since $\OO[D]$ is a product of integer rings of unramified extensions.
Here one can identify the finite determinant kernel with the kernel of
passage to $K_1(K[F])$ by the classical local-field theorem on reduced
Whitehead groups. For the integral description over $\ZZ_p$ see also
\cite[Theorem 1.7 and Section 6]{U:CPT}.

\begin{lem}\label{U:cp}
For finite $p$-groups $F$, $\Art(F)=1$ if $F'$ is cyclic, or if
$p\ge5$ and $F'$ is generated by at most two elements.
\end{lem}
\begin{proof}
If $\widetilde B_0(F)$ is nonzero, take a commutativity-preserving
central stem cover by \cite[Theorem 4.2]{U:JM}, and quotient by a subgroup
of index $p$ in its kernel. This gives a finite $p$-group $E$ mapping
onto $F$ with central kernel of order $p$ contained in $E'$. Any two
commuting elements of $F$ have commuting lifts and hence all their
lifts commute. Thus no nonidentity element of the kernel is a single
commutator. But $E'$ needs at most one more generator than $F'$.
By \cite[Theorem A]{U:FH} in the two-generator case, including $p=2$,
or \cite[Theorem A]{U:H} in the three-generator case for $p\ge5$, every
element of $E'$ is a single commutator. This gives the contradiction.
\end{proof}

\subsection*{The pro-$p$ argument}
By continuity for adic rings \cite[Proposition 1.5.1]{U:FK},
\begin{equation}\label{U:adic}
 K_1(\Lambda_G)=\varprojlim_U K_1(\OO[G/U]),\qquad
 \Art(G)=\varprojlim_U\Art(G/U).
\end{equation}
Indeed one first takes finite ring quotients modulo a power of a
uniformizer and an open normal subgroup, then applies the same continuity
to the finite group orders. Completed group rings of compact $p$-adic Lie
groups are adic, as is also seen using a normal open finitely generated
pro-$p$ subgroup and its augmentation ideal together with a uniformizer.
See \cite[Section 2]{U:Wit} for the continuity statement.

First take $G=P$ pro-$p$. Choose $H\lhd P$ finite with $(P/H)'$
trivial, or procyclic for $p\ge5$. In the infinite finite-by-procyclic
case the kernel of the map from $P'$ onto $\ZZ_p$ consists of its
torsion elements and is characteristic in $P'$. Work by induction on
$|H|$, for all such pairs simultaneously. The case $H=1$ follows from
Lemma~\ref{U:cp} on finite quotients.

Choose a maximal $P$-normal abelian subgroup $A$ contained in $H$.
Then $C_H(A)=A$. Otherwise the nonzero elementary abelian subgroup
of elements of order dividing $p$ in the centre of $C_H(A)/A$ has a
nonzero $P$-fixed vector. The inverse image of its line is a larger
$P$-normal abelian group, since it centralizes $A$ and is cyclic modulo
$A$. If $A$ is cyclic then $P'$ centralizes it. Thus $P'\cap H$ is
cyclic and $P'$ needs at most one generator in the abelian quotient
case and two in the procyclic derived quotient case. Lemma~\ref{U:cp}
again applies at every finite level.

Now suppose $A$ is noncyclic. In $K[A]$, sum the absolute character
idempotents with a common kernel $B$ to obtain $e_B$. Each sum is
rational and $B\ne1$, since finite subgroups of a field's multiplicative
group are cyclic. Put $S=N_P(B)$, an open subgroup containing $A$,
and $R_X=\Lambda_X[1/p]$. Orthogonality gives
\[
 e_B R_P e_B=e_B R_S,\qquad e_B R_S\simeq\bar e_B R_{S/B}.
\]
The second identification uses $e_B b=e_B$ for $b\in B$ and the
averaging idempotent of $B$. The sum over the $P$-orbit of $e_B$
is a central idempotent, and $e_B$ is full in that block.

For clarity, on right modules the Morita functor on this block is
$M\mapsto M e_B$. Applied to a projective $R_P$-module it is restriction
to $R_S$ followed by the $e_B$-projection. Thus on $K_1$ it is precisely
restriction, deflation to $S/B$, and projection to $\bar e_B$. Restriction
of an integral determinant-kernel class stays in the kernel by evaluating
on induced finite-image representations. Deflation does so by inflation.
These operations commute with inverting $p$, by freeness for restriction
and scalar extension for deflation. Since $B$ is nontrivial and normal in $S$, the finite normal subgroup
$(S\cap H)/B$ has smaller order, and the quotient embeds in $P/H$.
Induction kills the class in every orbit block, proving the assertion
for pro-$p$ groups.

\subsection*{From finite induction to closed subgroups}
Fix a normal open pro-$p$ subgroup $U$ of $G$. For each $p$-regular
element of $G/U$ choose a lift $c$ of the same order and a pro-$p$
Sylow subgroup $P_c$ of $C_G(c)$. Write $D_c=\langle c\rangle\times P_c$.
There are finitely many choices to retain. For each open normal $B\le U$,
every $p$-elementary subgroup of $G/B$ is conjugate into the image of
some $D_c$. Indeed existence and conjugacy of complements to the pro-$p$
kernel in the preimage of a cyclic $p'$-subgroup give the choice of $c$
and conjugacy at level $B$. Also $C_G(c)\to C_{G/B}(cB)$ is onto.
An element centralizing $cB$ conjugates $\langle c\rangle$ to another
complement in $B\langle c\rangle$. Adjusting by $B$ makes it centralize
$c$ since the order is unchanged. The complement assertions follow
from finite Schur--Zassenhaus and compactness. Sylow conjugacy now gives
the claim.

By finite induction and transitivity, the maps
\[
 \prod_c\Art(D_c/(D_c\cap B))\longrightarrow\Art(G/B)
\]
are surjective. They commute with projection since all component maps
are induced by ring maps. The inverse limit is onto by compactness of
the products of finite sets of lifts, as finitely many constraints can
be met at one common deeper level. Equation~\eqref{U:adic} applies also
to $D_c$, with the intersections cofinal. No openness of $D_c$ is
required for extension of scalars. Each $P_c$ is contained in a
conjugate of $P$ and inherits the hypothesis. Decomposing
$\OO[\langle c\rangle]$ into unramified factors reduces each $D_c$ to
the pro-$p$ argument over those factors. All images therefore die
after inverting $p$. The opposite inclusion follows by evaluation in
characteristic zero. This proves Theorem~\ref{U:pinv}.

\begin{cor}[Canonical localization]\label{U:ore}
Under the hypotheses of Theorem~\ref{U:pinv}, let $\OO=\ZZ_p$ and
$\pi:G\to\Gamma\simeq\ZZ_p$ be onto. In the canonical localization at
$S^*=\bigcup_{j\ge0}p^jS$ for $\ker\pi$, a class in $K_1$ is determined
by its relative boundary and the determinants of the twists
$g\mapsto\rho(g)\pi(g)$ for all Artin $\rho$, taken as fractions in
the $\Gamma$ variable.
\end{cor}
\begin{proof}
Here $S$ consists of the $s$ for which $\Lambda_G/\Lambda_Gs$ is
finitely generated over $\Lambda_{\ker\pi}$. Use \cite[Theorem 2.4 and
Lemma 3.3]{U:CF} for the localization and twists. Here the boundary is
valued in relative $K_0$ for the localization map, equivalently in the
$K_0$ of perfect complexes acyclic after localization. We do not assume
identification with the Grothendieck group of all finitely generated
torsion modules. By the relative exact sequence, a ratio with trivial
boundary lifts to $K_1(\Lambda_G)$. Each twisted determinant of this
lift equals one already in the power series ring, since it does so
in its field of fractions. Augmenting gives all ordinary finite
determinants. Theorem~\ref{U:pinv} applies since $p$ is inverted.
\end{proof}

\section{The generic ring and restriction}\label{U:sec:base}

Write $A=\OO[[L]]$, $M=\Frac A$, $F=M^V$. A choice of section of
$\Delta$ gives a crossed product $A* \Delta$ with factor set in $L$.
Inverting nonzero elements of $A^V$ gives
\[
 \QG_G=M*\Delta,\qquad \dim_F\QG_G=|V||\Delta|.
\]
Indeed each nonzero denominator in $A$ divides the product of its
$V$-translates. The algebra is semisimple by averaging a projection
over $\Delta$ in characteristic zero. A regular element of the order
remains regular here and is thus a unit by finite dimensionality.
This identifies the total quotient ring without choosing a completion.

\begin{proof}[Proof of Theorem~\ref{U:main}]
If $G$ is finite-by-$\ZZ_p^d$ with finite kernel $H$, then $G'$ is
finite. In a topologically finitely generated group with finite derived
group the centralizers of a finite generating set are open, so the centre
is open. Conversely an open centre gives a finite derived group by
Schur's theorem, hence an epimorphism $\pi:G\to\Gamma\simeq\ZZ_p^d$
with finite kernel by removing the torsion of the abelianization.
Take $L$ central and torsion free, so it maps isomorphically onto an
open subgroup of $\Gamma$.

Take an integral lift of a joint-kernel class. For any Artin
representation $\rho$ over a sufficiently large finite $K'/K$, with
stable lattice, twist by $g\mapsto \rho(g)\pi(g)$ over
$\OO_{K'}[[\Gamma]]$. On $L$ this is a diagonal sum after extending
scalars, each term an injective lattice inclusion followed by a
finite-order twist (or first the twist on $L$, then inclusion).
Consequently each nonzero element of $A$ acts invertibly over the
fraction field. The representation extends to $\QG_G$. In every such
representation a class of reduced norm one has determinant one, by
scalar extension to an algebraic closure and decomposition into simple
modules. Augmenting the integral determinant shows that the lift
belongs to $\Art(G)$. Theorem~\ref{U:pinv} kills it in $\QG_G$.
\end{proof}

For $T\le V$ let $G_T$ be the inverse image in $G$, $F_T=M^T$ and
$Q_T=\QG_{G_T}$. Write $J_T=\J(G_T)$. If $T\le S\le V$, then
\begin{equation}\label{U:res}
 Q_S\otimes_{F_S}F_T
 \ \simeq\ \End_{Q_T}((Q_S)_{Q_T})\simeq \Mat_{[S:T]}(Q_T),
 \quad (a\otimes b)x=axb.
\end{equation}
In fact $M\otimes_{F_S}F_T\simeq\prod_{S/T} M$ supplies the projectors
onto the right $Q_T$-summands indexed by left cosets. Left multiplication
gives all the matrix entries between them. The dimensions agree.
The scalar extension on $K_1$ followed by Morita equivalence is restriction.
Its reverse transfer is induction by the inclusion of rings, as is
seen by taking the projector onto the identity coset. Both preserve
reduced norm one: restriction is scalar extension followed by Morita
equivalence, and transfer multiplies the split determinants over the
embeddings of the coefficient field. Both preserve integral
images by coset freeness. Consequently
\begin{equation}\label{U:coh}
 \Ind_T^S\Res_T^S=[S:T]\quad\text{on }J_S
\end{equation}
in additive notation. The ordinary double coset decomposition of the
bimodule $Q_S$ gives the Mackey formula. For $T=1$, $G_T=C$ has open
centre, so $J_1=0$. This proves the exponent bound in
Theorem~\ref{U:finite}.

\section{One abelian Sylow subgroup}\label{U:sec:cliff}

For now take $V=S$ an abelian $\ell$-group with $\ell\ne p$.
Use the splitting hypotheses of Theorem~\ref{U:finite}. They include
all subgroups encountered below. Write $\Irr$ and $\IBr$ for simple
modules over $K$ and $k$, respectively.

\subsection*{Splitting the lattice extension}
Put $a=v_p(|\Delta|)$ and $L'=p^{-a}L$. The map
$H^2(\Delta,L)\to H^2(\Delta,L')$ is zero since it identifies with
multiplication by $p^a$ and $|\Delta|$ kills positive degree cohomology.
Changing the section by an $L'$-valued cochain gives an embedding
$G\to G'=L'\rtimes\Delta$ inducing the identity on $\Delta$.
Here $G'$ denotes the enlarged group only in this section.
Write $M'=\Frac\OO[[L']]$, $F'=(M')^S$. Since $S$ acts faithfully on
$M$, Galois theory gives $M F'=M'$ and $M\otimes_F F'=M'$.
Indeed the subgroup of $\operatorname{Gal}(M'/F')$ fixing $M$ is trivial,
and $[M:F]=[M':F']=|S|$. Thus
\[
 [F':F]=[M':M]=p^{ad},\qquad
 \QG_G\otimes_F F'\simeq\QG_{G'} .
\]
The latter map is onto by the section description and is an isomorphism
by dimension. Transfer back multiplies by $p^{ad}$, so it detects $J_S$,
which is killed by $|S|$. The enlarged lattice will be used only for
detection. All realizing integral units will be constructed over $G$.

\subsection*{Clifford pairings}
For a simple $N$-module $\theta$ over either field, write $W=S_\theta$
and choose lifts $s_w$ in $\Delta$ for $w\in W$. Put
$f(w,t)=s_ws_ts_{wt}^{-1}\in N$. Choose intertwiners $P_w$ implementing
conjugation by $s_w$ on $\theta$. Schur's lemma gives
\[
 P_wP_t=\beta(w,t)\theta(f(w,t))P_{wt}.
\]
Write $\alpha=\beta^{-1}$ and $b(w,t)=\alpha(w,t)/\alpha(t,w)$.
The radical and all numerical invariants are unchanged upon inverting
$b$. The multiplier may be taken root-valued by rescaling, since
$|W|$ kills its cohomology class and we may adjoin finitely many roots.
Write $R,h,e,q$ for the invariants of this pairing as in
Theorem~\ref{U:finite}. We use them for ordinary and modular modules.

For the twisted group algebra with basis $u_w$ and multiplication
$u_wu_t=\alpha(w,t)u_{wt}$ the centre has basis $u_r$ for $r\in R$.
It is split and the algebra is free of rank $|W/R|$ over the centre.
Averaging proves semisimplicity, so all its simple modules have dimension
$h$. An isotypic summand for $\theta$ is a tensor product of $\theta$
with its multiplicity space, on which the action after removing $P_w$
is this twisted action. Inducing from the stabilizer gives all simples
above the orbit, without repetition. Indeed restriction of a simple
to the normal subgroup is semisimple, since the sum of translates of a
simple submodule fills it. Conversely the distinct translated isotypic
spaces force simplicity of the induction from a simple multiplicity
space. In particular, in either characteristic,
\begin{equation}\label{U:cl}
 \tau|_N=h_\theta\!\sum_{\theta'\in S\theta}\theta',\qquad
 \Ind_N^\Delta\theta=h_\theta\!\sum_{\tau\mid\theta}\tau ,
\end{equation}
where $\tau\mid\theta$ means lying above its orbit. For the second
identity the induced module is semisimple, since it is so on $N$ and
one can average an $N$-linear projection over $S$.

\subsection*{What constant matrices contribute}
In the split enlargement the generic algebra is $M'\rtimes\Delta$.
For each $\eta\in\Irr(N)/S$ the orbit block, after removing the orbit
matrix units and the matrix algebra of $\eta$, is
\[
 B=M'*_\alpha W,\qquad u_w x=w(x)u_w\quad(x\in M').
\]
Indeed in the stabilizer block the elements $P_w^{-1}s_w$ centralize
the $\eta$ matrix algebra and have factor set $\alpha$. The same
reduction on the constants gives $B_0=K^\alpha W$. The field $M'^W$
is the centre of $B$, and $B$ is central simple of degree $|W|$ by
the crossed product construction.

\begin{lem}\label{U:corner}
For a primitive matrix idempotent $f$ of $B_0$, the algebra $D=fBf$
is a division algebra of degree $h$. The kernel of
$K^\times\to K_1(D)$ is exactly $\mu_e(K)$. In particular a constant
matrix over $K[\Delta]$, with ordinary determinants $d_\chi$, contributes
in the $\eta$-block the class of the scalar $\prod_{\chi\mid\eta}d_\chi$
in $D$, with reduced norm $(\prod_{\chi\mid\eta}d_\chi)^{h_\eta}$.
\end{lem}
\begin{proof}
Choose formal parameters $Y_1,\ldots,Y_d$ in $\OO[[L']]$ diagonal for
$W$. Indeed the augmentation cotangent module is the scalar extension
of $L'$. The character projectors of $W$ are integral, and lifting an
eigenbasis by those projectors gives parameters by the invertible linear
term criterion. Their characters generate $\widehat W$ by faithfulness.
In particular every character occurs on a monomial. Conjugation by such
monomials realizes every character twist of $B_0$. These twists permute
the central blocks transitively since their central characters differ
by characters of $R$ extending to $W$. All primitive matrix idempotents
of $B_0$ are therefore conjugate in $B$.

Every element of $D$ can be cleared by a nonzero $W$-invariant
power series, using the product of the translates of a denominator.
Expand the numerator by monomials. For a monomial $Y^a$ of character
$\lambda_a$, the space $fY^a B_0 f$ vanishes if $\lambda_a$ is
nontrivial on $R$, by commuting $u_r$ across the monomial.
Otherwise choose $t_a$ with $\lambda_a(w)=b(t_a,w)$, possible by
nondegeneracy on $W/R$. Then $z_a=Y^a u_{t_a}$ centralizes $B_0$,
and the space is exactly $K z_a f$ since $fB_0 f=Kf$.
The homogeneous generators are invertible in the corner and satisfy
\[
  [z_a f,z_c f]=b(t_a,t_c)^{-1}f ,
  \qquad [x,y]=xyx^{-1}y^{-1}.
\]
Order monomials by total degree with lexicographic tie breaking.
Least terms multiply without cancellation. This proves that $D$ is a
domain and hence a division ring. It also defines multiplicative initial
terms on fractions, since we clear by central series and their leading
monomials have trivial character. The leading term of any product of
commutators is in $\mu_e f$. Conversely the displayed commutators generate
that whole group, by the definition of $e$ and the availability of all
characters. This proves the scalar assertion using
$K_1(D)=D^\times_{\rm ab}$.

There are $|R|h$ orthogonal conjugate primitive matrix idempotents
summing to one in $B_0$. Hence $\deg D=|W|/(|R|h)=h$. A determinant
placed on a single diagonal entry of any simple matrix factor of the
constants maps to the same scalar in this common division corner.
Restoring the orbit and $\eta$ matrix units preserves that statement by
Morita equivalence. This proves the formula with no extra multiplicity.
\end{proof}

The leading term argument computes only the image of scalars. Compare
Hazrat--Wadsworth \cite[Corollary 3.6(ii)]{U:HW} for the whole group of
a totally ramified graded division algebra. No identification of the
full group of a valued completion with that of our field is used.

\section{Which constants have integral lifts}\label{U:mod}

Continue with $V=S$ an abelian $\ell$-group. Let $D_N=(d_{\eta\psi})$
be the decomposition matrix of $N$ with ordinary rows and modular
columns, and $D_\Delta$ the analogous matrix. Write $\bar D_N$ for
its map on vectors constant on $S$-orbits, so
\[
 (\bar D_N)_{\eta\psi}=\sum_{\psi'\in S\psi}d_{\eta\psi'} .
\]
Write $\overline{D_N^t}$ for restriction of the transpose, which need
not be the transpose of the restriction. For $\tau\in\IBr(\Delta)$ lying
above $\psi$, applying reduction to \eqref{U:cl} and comparing the
multiplicity of $\tau$ gives
\begin{equation}\label{U:mat}
 \sum_{\chi\mid\eta}(D_\Delta)_{\chi\tau}
   = \frac{h_\psi}{h_\eta}(\bar D_N)_{\eta\psi}
   =: E_{\eta\psi}.
\end{equation}
In particular $E$ is integral.

\begin{lem}\label{U:lift}
Let $x$ be an invertible matrix over $\Lambda_G$ and let $a_\tau\in k^\times$
be its determinant on the simple modules of $k\Delta$. Set
\[
 t_\psi=\prod_{\tau\mid\psi}a_\tau,\qquad
 y_\eta=\prod_\psi t_\psi^{E_{\eta\psi}} .
\]
If $x$ has generic reduced norm one, then $y_\eta^{h_\eta}=1$ for
all $\eta$. Every tuple $(a_\tau)$ satisfying these equations occurs
for such a lift. Two generic classes of reduced norm one represented
by integral matrices agree exactly when their $y_\eta$ agree modulo
$\mu_{e_\eta}(k)$ for all $\eta$.
\end{lem}
\begin{proof}
The semisimple quotient of $\Lambda_G$ is $k\Delta/\Jac(k\Delta)$.
Indeed the augmentation ideal of the normal pro-$p$ group $L$ lies in
the radical after reduction, as seen on every finite quotient. Together
with a uniformizer these ideals are topologically nilpotent in the
adic topology. The remaining radical is nilpotent at the finite level.
Denote the full radical by $I$.

After adding identity matrices and multiplying by elementary matrices
lifted from the semisimple quotient, the reduction of $x$ has one
entry $a_\tau$ and all other diagonal entries one in each simple
matrix block. This uses the determinant description of $K_1$ over
a product of matrix rings over fields. Lift the chosen orthogonal
diagonal idempotents to orthogonal idempotents $f_\tau$ by completeness.
With $[a]$ the Teichm\"uller lift, take
\[
 u=1+\sum_\tau([a_\tau]-1) f_\tau .
\]
It has order dividing $m=|k|-1$, and the remaining factor is congruent
to one modulo $I$.

In the split enlargement let $u_0$ be obtained from $u$ by killing $L'$.
Then $u$ and $u_0$ are conjugate, since
$m^{-1}\sum_{j=0}^{m-1}u^j u_0^{-j}$ intertwines them and is one
modulo the lattice augmentation ideal. On an ordinary $\chi$, the
determinant of $u_0$ is the Teichm\"uller lift of
$\prod_\tau a_\tau^{(D_\Delta)_{\chi\tau}}$, by reduction on a stable
lattice and the order bound. Lemma~\ref{U:corner} and \eqref{U:mat} give the
generic class of $u$ over the enlargement as the scalar $[y_\eta]$
in each division corner.

To compare an arbitrary $x$ with this lift, extend the enlarged generic
algebra to $M'$. Its split factors are indexed by the ordinary simples
$\eta$ of $N$. Explicitly use the right $M'[N]$-module $M'\rtimes\Delta$
and tensor on the right with the left module $M'\otimes_K\eta$.
Left multiplication gives a representation whose matrices on integral
elements have entries in $\OO[[L']]$ in coset bases with a stable
lattice for $\eta$. At lattice augmentation it becomes
$\Ind_N^\Delta\eta$. These representations detect the reduced norm
by \eqref{U:res} for the enlarged group with $T=1$. Thus the determinants
after specialization and reduction of $x$ and $u$ agree. For $x$ of
norm one this says $y_\eta^{h_\eta}=1$. Conversely these equalities
force the norm of $u$ to be one, since they hold on Teichm\"uller
lifts and field extension detects the reduced norm.

Finally, any $v\equiv1\bmod I$ of reduced norm one has an $|S|$-th
root $w\equiv1\bmod I$ by the binomial series, since $p\nmid |S|$.
The split determinants of $w$ are $|S|$-th roots of unity, hence
constants. Their reductions after augmentation are one because the
radical acts trivially on simple factors of every finite module over
$k\Delta$. As $p\nmid |S|$, these determinants are one. Thus $[w]\in J_S$
and $[v]=[w]^{|S|}=1$ by \eqref{U:coh}. This applies to the factor left
after removing $u$. Detection after lattice enlargement and
Lemma~\ref{U:corner} finish the proof.
\end{proof}

\subsection*{Removing the ordinary decomposition matrix}
The product $\overline{D_N^t}\bar D_N$ is the restriction of the Cartan
matrix $D_N^tD_N$ to the invariant vectors. This matrix is invertible
over $\ZZ_\ell$, since the determinant of the Cartan matrix is a power
of $p$ by Brauer's theorem \cite[Section 10.2]{U:Webb}. Its inverse
commutes with $S$, so the restriction is invertible there as well.
The same argument works over $\ZZ/(|k|-1)$ since $|k|-1$ is prime to $p$.
By \eqref{U:mat} the equations $y_\eta^{h_\eta}=1$ are therefore equivalent
to $t_\psi^{h_\psi}=1$ for every $\psi$.

Choose compatible primitive $\ell$-power roots in $k$ through the
orders needed. Write $t_\psi=\zeta_{h_\psi}^{r_\psi}$. Then
$y_\eta=\zeta_{h_\eta}^{(\bar D_N r)_\eta}$ by \eqref{U:mat}.
Since $e_\eta\mid h_\eta$, Lemma~\ref{U:lift} detects the numerator
$(\bar D_N r)_\eta$ modulo $q_\eta$. The following step is needed to
determine the kernel of this operation on the modular side.

\begin{lem}\label{U:div}
For every pair of orbits,
\[
 q_\eta\mid(\bar D_N)_{\eta\psi}q_\psi,\qquad
 q_\psi\mid(\overline{D_N^t})_{\psi\eta}q_\eta .
\]
\end{lem}
\begin{proof}
For a pairing $b$ on an abelian $\ell$-group $W$ use $h(b),e(b),q(b)$
as before. The map $f_b:W\to\widehat W$ defined by $b$ has image of
order $h(b)^2$ and exponent $e(b)$. A nondegenerate alternating
quotient splits into orthogonal cyclic pairs by choosing an element of
maximal order and a partner pairing to a root of the same order,
then passing to the orthogonal complement.

If $A\le W$, then $h(b|_A)$ divides $h(b)$ and
$h(b)/h(b|_A)$ divides $[W:A]$. Indeed restricting the domain and
then restricting characters each loses at most a factor $[W:A]$
in image size. Also $q(b|_A)$ divides $q(b)$, since the new
nondegenerate quotient is a subquotient of the old one. The ordered
cyclic exponents of a subquotient decrease term by term, as follows
by counting generators of the successive $\ell^j$-multiples for
quotients and dualizing for subgroups. Removing the largest pair
gives the claim. Since $e(b|_A)\mid e(b)$, we also have
\[
 q(b)\mid[W:A]\,q(b|_A).
\]
On a common group the following inequalities are useful:
\[
 h(b_1 b_2)\le h(b_1)h(b_2),\qquad
 q(b)=\min_{c} h(b/c),
\]
where $c$ ranges over pairings with at most one nontrivial cyclic
pair. The first follows from containment of images in a sum.
For the second remove the largest pair to attain the bound. Conversely
$\operatorname{im}f_b\cap\operatorname{im}f_c$ has at most two
generators and exponent at most $e(b)$, so its order is at most
$e(b)^2$. Modulo $\operatorname{im}f_c$ the image of $f_b$ agrees
with that of $f_{b/c}$. This proves the lower bound. It follows that
\begin{equation}\label{U:ineq}
 q(b_1)\mid h(b_1/b_2)\,q(b_2),
\end{equation}
since these are powers of the same prime.

Fix representatives $\eta,\psi'$ and set $A=S_\eta\cap S_{\psi'}$.
On $A$ the two pairings can be compared by reduction of roots of
unity. The integer $d_{\eta\psi'}$ is divisible by
$h((b_\eta/b_{\psi'})|_A)$. To see this, take a lattice in $\eta$
stable under $N$ and the projective intertwiners over $A$. Such a
lattice exists by summing translates, since the multiplier is
root-valued and the generated matrix group is finite. On reduction,
filter by powers of $\Jac(kN)$, which the intertwiners preserve.
In each semisimple layer the multiplicity space of $\psi'$ has
projective $A$-action by composing the two intertwiners in opposite
directions on the Hom space. The factors from $f(w,t)\in N$ cancel
by $N$-linearity, leaving the quotient multiplier or its inverse.
Every such multiplicity space has dimension divisible by the indicated
$h$, by the twisted algebra calculation. Adding the dimensions proves
the assertion.

Partition $S\psi$ into $S_\eta$-orbits. The orbit of $\psi'$ contributes
$[S_\eta:A]d_{\eta\psi'}$ to $(\bar D_N)_{\eta\psi}$.
Restriction of $q_\eta$, then \eqref{U:ineq} and divisibility for the
multiplicity, give
\[
 q_\eta\mid [S_\eta:A]q(b_\eta|_A)
 \mid [S_\eta:A]d_{\eta\psi'}q_{\psi'} .
\]
Summing gives the first conclusion. Interchanging the two roles in
the orbit count and inverting the quotient pairing gives the second.
\end{proof}

It follows that $\bar D_N$ induces an injection from
$\prod_\psi\ZZ/q_\psi$ into $\prod_\eta\ZZ/q_\eta$. Indeed the reverse
map induced by $\overline{D_N^t}$ composes with it to the restricted
Cartan matrix. This composite is an automorphism on the first product by
Cayley--Hamilton, since its determinant is prime to $\ell$ and the
matrix preserves the indicated lattice. Every numerator $r_\psi$
is attained, by assigning $t_\psi$ to one $\tau$ above $\psi$ and one
to the others in Lemma~\ref{U:lift}. Thus
\begin{equation}\label{U:small}
 J_S\simeq\prod_{\psi\in\IBr(N)/S}\ZZ/q_\psi\ZZ,\qquad
 [x]\longmapsto(r_\psi\bmod q_\psi)_\psi .
\end{equation}
This also proves that the coordinates do not depend on the integral lift.

\section{Stable elements and the formula for general actions}

Return to arbitrary $V$ and assume $S\in\operatorname{Syl}_\ell(V)$
is abelian. All subgroups of $S$ satisfy \eqref{U:small} with the same
$N$, using compatible roots. Write $q_\psi(A)$ for the invariant
computed on $A\le V_\psi$ when $A$ is an abelian $\ell$-group.

For $T\le S$, restriction to $T$ takes the coordinate for $S\psi$
to its reduction modulo $q_\psi(T_\psi)$ in the $T\psi$ coordinate,
where here $T_\psi=T\cap V_\psi$. Indeed the determinant of the
restricted matrix at a simple module downstairs is the determinant
upstairs on its induction. This follows by the coset basis and remains
true on reduction since $L$ acts trivially on all the induced modules
in question. For any simple $\tau$ above $S\psi$, the total number
with multiplicity of constituents of its restriction above $T\psi$
is $h_\psi(S\cap V_\psi)/h_\psi(T_\psi)$ by comparison on $N$ in
\eqref{U:cl}. Frobenius reciprocity applies with ordinary multiplicities
here because the modules under consideration are semisimple on $N$
and the index of $N$ is prime to $p$ in both finite groups.
Thus $t_\psi$ is raised to this ratio, giving reduction of its numerator.
Conjugation permutes the coordinates by transport of simple modules.

By \eqref{U:coh}, restriction identifies $(J_V)_\ell$ with the stable
elements of $J_S$. For completeness, an element $x$ is stable if for
$g\in V$ the restrictions of $x$ and $\,{}^g x$ to $S\cap{}^g S$ agree.
Necessity is functoriality. Conversely the double coset formula gives
\[
 \Res_S^V\Ind_S^V x
 =\sum_{g\in S\backslash V/S}[S:S\cap{}^g S]\,x
 =[V:S]\,x .
\]
The index is invertible on $J_S$, and induction of an $\ell$-element
is an $\ell$-element. This proves sufficiency.

For each $V$-orbit choose $\psi_0$ with $S\cap V_{\psi_0}$ Sylow
in $V_{\psi_0}$, by Sylow conjugacy. A stable tuple is determined by
this coordinate on the orbit. Indeed for $\psi=g\psi_0$ one can
multiply $g$ on the right by an element of $V_{\psi_0}$ so that
$g^{-1}(S\cap V_\psi)g\le S\cap V_{\psi_0}$. The stability equality
on $S\cap{}^g S$ then reads at $\psi$ as precisely reduction of the
chosen coordinate. Conversely assigning all those reductions satisfies
every stability equality, since further restriction is reduction again
and conjugation preserves the pairing invariants. This proves
Theorem~\ref{U:finite}.

\section{Sharpness and an integral witness}\label{U:ex}

\begin{cor}\label{U:sharp}
Fix a faithful action of a finite abelian group $V$ on a lattice $L$.
For $\ell\ne p$, the $\ell$-part of the ambiguity vanishes for every
extension with this action and sufficiently large splitting coefficients
if and only if the $\ell$-rank of $V$ is at most three.
\end{cor}
\begin{proof}
At rank at most three any nondegenerate alternating quotient has
at most one cyclic pair. At rank at least four, pull back the
central extension of $\FF_\ell^4$ by $\FF_\ell$ with multiplication
\[
 (a,b,c)(a',b',c')=(a+a',b+b',c+c'+a\cdot b'),\qquad
 a,b\in\FF_\ell^2,\quad c\in\FF_\ell ,
\]
along a surjection $V\to\FF_\ell^4$. Use the resulting group
$\Delta$ in $G=L\rtimes\Delta$. Then $N=\FF_\ell$ and each nontrivial
character gives two symplectic pairs of order $\ell$ on the Sylow
subgroup. Thus $\J(G)_\ell\simeq(C_\ell)^{\ell-1}$.
\end{proof}

More generally with $a,b\in\FF_\ell^r$ and the faithful action of
$V=\FF_\ell^{2r}$ one obtains $(C_{\ell^{r-1}})^{\ell-1}$ for $r\ge1$.
Such a lattice exists for every $p\ne\ell$, for instance by using the
regular permutation lattice. Thus the exponents of the simultaneous
kernels are unbounded as the rank varies.

\paragraph{A witness over the original field.}
Let $p=5$, $K=\QQ_5$, $r=2$, $\ell=2$. Let $V=\FF_2^4$ act on
$L=\ZZ_5^4$ by independent coordinate sign changes. Use the displayed
group of order $32$, let $z=(0,0,1)$ and put $B=\{(0,b,0)\}$.
For $i\in\ZZ_5$ with $i^2=-1$, define
\[
 f=\frac{1-z}{2}\cdot\frac{1}{4}\sum_{b\in B}b,\qquad
 u=1+(i-1)f\ \in\ \ZZ_5[\Delta]^\times .
\]
The trivial central character gives the sixteen linear characters, and
the nontrivial one gives the degree-four representation on functions on
$\FF_2^2$ by translations and signs. In detail one may take
$(a,b,c)\varphi(t)=(-1)^{c+b\cdot t}\varphi(t+a)$.
The signs separate the four points and translations are transitive,
so the image spans the full matrix algebra in both characteristics.
The idempotent $f$ has rank one there and zero elsewhere.
All subgroups have exponent dividing four. The field contains $\mu_4$,
and for the indicated central characters the intertwiners can be
taken to be one, with sign multipliers. The twisted algebras on
subgroups are split as the corresponding central blocks of the
preimages. Thus the splitting requirements hold already over $\QQ_5$.
The corresponding $h=4,e=2$ give $\Nrd(u)=1$ and the nontrivial
class of $i$ modulo $\{\pm1\}$ by Lemma~\ref{U:corner}. Integrality gives
$\partial[u]=0$. Thus $\J(G)=C_2$ and $1,[u]$ are distinct preimages
of the same pair. The corner argument alone detects this example.
Adding a central $\ZZ_5$ direction preserves it, since the finite action
data and formula do not change.

\section{Scope and comparison}

The finite-group and continuity inputs were used as stated. No
unpublished result is required. The finite-group observation in
Lemma~\ref{U:cp} is a short consequence of the cited theorems. The
principal steps here are descent after inverting $p$, calculation of
the integral image inside the generic scalar classes, and its passage
to modular stabilizers and stable elements.

Ritter--Weiss \cite[Lemma 3B, Proposition 3C]{U:RW} compare the integral
determinant with the reduced norm in dimension one and give integral
vanishing for a finite abelian $p$-kernel in that setting. Forr\'as
\cite{U:For} treats the decomposition problem for higher-dimensional
semidirect products. The public first edition \cite{U:Wild} treats
absolute reduced norms and some examples with fixed boundary.
Theorem~\ref{U:main} allows arbitrary finite kernels and arbitrary rank
simultaneously. Theorem~\ref{U:finite} treats actions on the lattice,
including cases in which fixing the boundary fails to give uniqueness.
For $\ell=p$ the root extraction and the prime-to-degree detection in
Section~\ref{U:sec:cliff} do not yield a classification. Nonabelian
Sylow subgroups at the prime under study and descent to smaller
coefficient fields also remain open in this argument.

\beginpaperpart{Sharp exponents and coefficient descent}

\section{Results}
Let $K/\Q_p$ be finite with integer ring $\OO$ and residue field $k$.
Suppose $G$ has an open normal lattice $L\simeq\Z_p^d$.
Put $\Lambda=\OO[[G]]$, $M=\Frac\OO[[L]]$ and
\[
 \Delta=G/L,\qquad N=C_G(L)/L,\qquad V=\Delta/N .
\]
The semisimple total quotient algebra $\QG$ is the crossed product
of $M$ with $\Delta$, with factor set from the extension. Indeed,
localizing at the nonzero elements of $\OO[[L]]^V$ gives this algebra
by taking orbit products of denominators. It is semisimple by averaging,
and regular elements become units. Set
\[
 \J_K(G)=\ker\left(K_1(\QG)\xrightarrow{(\Nrd,\partial)}
 Z(\QG)^\times\times K_0(\Lambda,\QG)\right).
\]
By localization this is the part of $\SK(\QG)$ coming from $K_1(\Lambda)$.
Write a subscript $\ell$ for primary torsion and fix $\ell\ne p$.

\begin{thm}[Finite data]\label{D:data}
For every $K$, $\J_K(G)_\ell$ is a finite group determined by $K$ and
the finite pair $(\Delta,N)$. For a fixed pair the chosen faithful
action of $V$, the lattice rank, and the class of the lattice extension
do not enter. If a Sylow $\ell$-subgroup $S$ of $V$ is abelian and
$\mu_{\exp S}\subset K$, the group is given by the finite test in
Theorem~\ref{D:arithmetic}. The test allows $p\mid|\Delta|$. If $S$ is abelian, fix the faithful action of $V$ on $L$ and vary the
finite kernel and extension. For any $K$ the largest possible exponent is
$m_3m_5m_7\cdots$, where $m_i$ are its cyclic factor orders in decreasing
order, padded by ones (Theorems~\ref{D:optimal} and \ref{D:rootfree}).
\end{thm}

\begin{thm}[Dimension threshold]\label{D:small}
Let $S$ be a Sylow $\ell$-subgroup of $V$. Suppose $S$ admits a faithful representation of degree at most three in
characteristic zero. There is a finite extension $K_0/\Q_p$ such that
$\J_K(G)_\ell=1$ for every finite $K\supseteq K_0$. In particular, if
$d\le3$, the entire prime-to-$p$ part vanishes after sufficiently enlarging
coefficients. If also $p\nmid |V|$, the two invariants determine the
class whenever it exists.
\end{thm}

\noindent
Only finitely many splitting fields, roots of unity and scalar normalizations
are needed, as specified in Section~\ref{D:sec:small}. In rank four the
example of Section~\ref{U:ex} and Theorem~\ref{U:finite} has a surviving factor
$C_2$ over all sufficiently large coefficients.
Write $C_j=\Z/j\Z$, with $C_1$ trivial.

\begin{thm}[Rank three over the original field]\label{D:family}
For $m=\ell^a>1$ choose a prime $p\equiv 1+m\bmod m^2$. There is a split
$G=\Z_p^3\rtimes\Delta$, with $|\Delta|=m^4$ and $V=C_m^3$, such that for
the unramified extension $K/\Q_p$ of degree $b$,
\begin{equation}\label{D:formula}
 \J_K(G)\ \simeq\
 \prod_{n\mid m}\left(C_{n/\gcd(n,b)}\right)^{\varphi(n)} .
\end{equation}
In particular the exponent over $\Q_p$ is $m$, and extension to degree
$m$ kills the entire group. For $m=2$ one may take $p=3$.
\end{thm}

Dirichlet's theorem supplies such primes. This is a failure of injectivity
under scalar extension for the common kernel itself. Unbounded exponent
here allows $p$ to vary.

\paragraph{Input from the earlier paper.}
We take as given Theorem~\ref{U:finite} (first assertion; see also \cite{D:RU}), in its first
edition of 28 December 2026, that $|V|$ kills $\J_K(G)$ under exactly the
lattice hypothesis above. We also use the restriction--induction identity
of Section~\ref{U:sec:base} for preimages of subgroups of $V$, with arbitrary
coefficients. These inputs apply equally to each open subgroup containing
$L$. They enter the elimination of the radical and the Sylow restriction.
The reference to rank four uses the split formula in that paper.
We do not use a vanishing assertion for absolute $\SK$.

\section{Detection by finite subgroups of the quotient}
Write $B_k=k\Delta/\Jac(k\Delta)$ and $D_\Delta=K_1(B_k)$, a product
of multiplicative groups of finite fields. A tuple $a$ gives a determinant
$\det_a(U)$ on every finite-dimensional $\overline k\Delta$-module $U$ by
taking the product over composition factors with the appropriate field
embeddings. For an ordinary absolutely irreducible $\eta$ of $N$, write
$\bar\eta$ for reduction of a stable lattice over a finite splitting
extension, in the Grothendieck group. Set
\begin{equation}\label{D:A}
 \A_\Delta=\{a\in (D_\Delta)_\ell:
 \det_a(\Ind_N^\Delta\bar\eta)=1\text{ for all }\eta\}.
\end{equation}
Reduction is well-defined here by Brauer character theory.

\begin{lem}\label{D:radical}
There is a natural surjection $\A_\Delta\to\J_K(G)_\ell$. For a subgroup
$H\le\Delta$, restriction of a class to its inverse image $G_H$ is represented by
the tuple $r_H a$ defined by $\det_{r_Ha}(U)=\det_a(\Ind_H^\Delta U)$.
\end{lem}
\begin{proof}
The radical $I$ of $\Lambda$ is the preimage of $\Jac(k\Delta)$.
Indeed the augmentation ideal of the normal pro-$p$ group $L$ is
nilpotent in characteristic $p$ on finite quotients, and $\Lambda$ is
complete for the resulting topology. Thus $1+I$ is pro-$p$.
Every tuple lifts to a finite prime-to-$p$ order unit, of $\ell$-power
order for an $\ell$-tuple. Lift a diagonal matrix with one specified entry
in each simple factor, then take a limit of powers congruent to one
modulo its order and tending to zero $p$-adically. Two integral matrices
giving the same tuple differ after stabilization and elementary operations
by a matrix in $1+\Mat(I)$.

For the norm test enlarge $L$ to $L'=|\Delta|^{-1}L$. The extension
splits after pushout since $|\Delta|$ kills $H^2(\Delta,L)$ and the map
into $L'$ identifies with multiplication by $|\Delta|$. For
$M'=\Frac\OO[[L']]$ the new algebra is obtained by the central field extension
$M^V\subset (M')^V$. Indeed $M$ and $(M')^V$ generate $M'$ by Galois
correspondence for $M'/(M')^V$, and the dimensions agree. Thus norm one
can be tested there. After adjoining splitting constants and extending
to the lattice field, the simple tests are left multiplication on
\[
 (M'\rtimes\Delta)\otimes_{M'[N]}(M'\otimes_K\eta)
\]
with scalar extensions understood. The coset projectors in
$M'\otimes_{(M')^V} M'$ give the full matrix algebra over $M'[N]$.
The lattice field admits constant extensions as fields by embedding in
iterated Laurent series. On integral matrices the tests have integral
entries, and at lattice augmentation give the induced representations.
The determinant of a finite prime-to-$p$ order lift is a root of unity,
hence constant after extending coefficients. It equals one exactly when
its reduction does. This gives \eqref{D:A} and the same criterion on all
prime-to-$p$ tuples.

If $v\in1+\Mat(I)$ has norm one, take its $\ell^j$-th root in that
pro-$p$ group. Its norm in every test is an $\ell^j$-th root of unity
reducing to one, so is one. Thus the class of $v$ has zero $\ell$-part
by the bounded exponent from \cite{D:RU}. Every norm-one integral
representative satisfies the determinant equations on reduction. Its
finite lift therefore also has norm one. Taking primary parts proves
well-definedness, multiplicativity and surjectivity. For restriction,
coset freeness preserves integral representatives. Both restriction and
induction preserve norm one, since over an algebraic closure of $M^V$
both algebras become products of matrix algebras and the two functors
give products of determinants. Reduction of the coset construction
gives the stated formula.
\end{proof}

\begin{prop}[Prime-to-$p$ detection]\label{D:detect}
Let $\Gamma$ be the preimage of $S$ in $\Delta$. The restrictions to
$G_H$ for $H\le\Gamma$ of order prime to $p$ jointly detect
$\J_K(G)_\ell$.
\end{prop}
\begin{proof}
Restriction to $G_\Gamma$ is injective on this group by the
restriction--induction formula and $\ell\nmid[V:S]$. For each cyclic
subgroup $C\le\Gamma$ of order prime to $p\ell$, take
$H_C=C P$ with $P$ a Sylow $\ell$-subgroup of $N_\Gamma(C)$, and write
$\pi_C$ for the permutation character of $\Gamma/H_C$.
If $g$ is $p$-regular and $C$ is generated by its prime-to-$\ell$ part, then
\[
 \pi_C(g)\equiv |(\Gamma/H_C)^C|=[N_\Gamma(C):H_C]\not\equiv0\pmod\ell .
\]
Indeed the $\ell$-part acts on the $C$-fixed cosets, and a conjugate
of $C$ contained in $H_C$ must equal $C$. Thus
$P_0=1-\prod_C(1-\pi_C^{\ell-1})$ is $1$ modulo $\ell$ at every
$p$-regular element. If $B$ is the finite set of its values there,
$m_0=\prod_{b\in B}b$ is prime to $\ell$ and
$m_0-\prod_{b\in B}(b-P_0)$ has zero constant term in $P_0$ and
takes the constant value $m_0$ there. Products of permutation characters
decompose by orbits with stabilizers of order prime to $p$.
Equality of Brauer characters therefore gives
\[
 m_0[{\bf 1}]=\sum_H n_H[\overline k[\Gamma/H]]
 \quad\text{in }G_0(\overline k\Gamma),\qquad p\nmid |H|.
\]
For an integral matrix $x$ representing a class in question over
$G_\Gamma$, the tuple of $\Ind_H^\Gamma\Res_H^\Gamma x$ on a module
$U$ is its determinant on $U\otimes\overline k[\Gamma/H]$.
This follows from $\Ind_H^\Gamma\Res_H^\Gamma U$ and the coset basis.
Tensor the displayed identity by each $U$ and apply Lemma~\ref{D:radical}
to the resulting equality of tuples, taking $\ell$-parts. This expresses
$m_0[x]$ as the same sum of induced restrictions. This proves detection.
\end{proof}

\begin{proof}[Proof of the first assertion of Theorem~\ref{D:data}]
For $H$ as in Proposition~\ref{D:detect}, put $N_H=H\cap N$ and
$S_H=H/N_H$. Now $G_H=L\rtimes H$ since multiplication by $|H|$ on
$L$ is invertible. A finite-order lift of $r_Ha$ can be taken in
$\OO H$. The action on the lattice variables can be made linear over
$\OO$ by averaging a section of the augmentation ideal onto its cotangent
space and using the formal inverse function theorem. Let $U$ denote the
resulting faithful linear representation of $S_H$ in the variables.
The kernel for constants in $K_1(KH)$ of passage to $K_1(M\rtimes H)$
equals the corresponding kernel for $K(U)\rtimes H$. Indeed, the latter
embeds in the former, which maps by substitution $X_i\mapsto z X_i$
into $(K(U)\rtimes H)((z))$ with $z$ central. For a semisimple algebra,
extension to central Laurent series is injective on $K_1$ by the
leading coefficient in each division component and Morita invariance.

Two faithful representations have the same kernel by passage to their
direct sum. Over $K(U)$ the additional variables have a basis of
$S_H$-invariant linear forms by Galois descent for $K(U)/K(U)^{S_H}$.
Their adjunction is purely transcendental and central, hence injective
on $K_1$ by the same Laurent argument. One may therefore use the
regular representation each time. Lemma~\ref{D:radical} and
Proposition~\ref{D:detect} now give the assertion. This argument gives
invariance in general, without claiming a finite decision algorithm
for arbitrary rational crossed products.
\end{proof}

\section{A finite calculation without splitting the finite kernel}
For this section assume $S$ abelian and $\mu_{\exp S}\subset K$. Fix a
test group $H$ as in Proposition~\ref{D:detect}. Write $X=\widehat{S_H}$.
Let $X$ act on $B=KH$ by the character twists $\theta_x(g)=x(g)g$.
Because $p\nmid |H|$, $\OO H$ is a product of matrix algebras over
unramified integer rings. One way to see this is to lift a system of
matrix units from the semisimple finite group algebra over $k$. A
primitive diagonal corner has residue a finite field, and lifting a
generator by its separable polynomial gives the unramified ring.
The ranks agree by reduction. Central idempotents lift centrally since
averaging gives surjectivity on centres and these commutative rings are
complete.

In each $X$-orbit of simple factors choose $B_i=\Mat_r(T)$, with
$T/K$ unramified. Define
\[
 Y=\operatorname{Stab}_X(i),\qquad
 Z=\ker(Y\longrightarrow\Gal(T/K)),\qquad
 E=T^Y,\quad t=[T:E]=|Y/Z|.
\]
For $z\in Z$ take $c_z\in B_i^\times$ inducing $\theta_z$ by conjugation.
Let $\beta(z,w)=[c_z,c_w]\in T^\times$ and set
\begin{equation}\label{D:numbers}
 R=\rad\beta,\qquad h=\sqrt{|Z/R|},\qquad
 j=\exp\big((Y^t R)/R\big),\qquad
 Y^t=\{y^t:y\in Y\}\subset Z .
\end{equation}
The values of the alternating pairing are in $K$ since their orders
divide $\exp S$. Transport the determinant entries of $r_Ha$ for this
orbit to the selected residue field via the twists, and take the product
of their residue norms to the residue field $k_E$. Denote the result by
$d_i(a)$. This is independent of transport since different choices act
through $\Gal(T/E)$.

\begin{thm}[Arithmetic test]\label{D:arithmetic}
The exact finite answer in Theorem~\ref{D:data} is
\begin{equation}\label{D:test}
 \J_K(G)_\ell\simeq
 \A_\Delta\big/
 \{a\in\A_\Delta:\ d_i(a)^j=1\ \forall H,i\}.
\end{equation}
For $p\nmid|\Delta|$ and $V=S$, it suffices to take $H=\Delta$.
In this case the answer is the direct product over those orbits of
\begin{equation}\label{D:single}
 \mu_h(E)/\mu_j(E)\ \simeq\ C_{\gcd(h,|k_E|-1)/j}.
\end{equation}
\end{thm}

\begin{proof}
We give the two calculations underlying the test.

\paragraph{Geometric multiplicity.}
Choose an embedding of $T$ and let $\chi$ be the corresponding
absolutely irreducible $H$-module. The stabilizer of $\chi$ in $X$ is
$Z$. Under conjugation by $H$ on $\End_{N_H}(\chi)$ the character spaces
are precisely the intertwining lines indexed by $Z$, each of dimension
one by Schur's lemma. Thus this endomorphism ring has a twisted group
basis given by the $c_z$ (possibly with inverse character convention).
Its centre has basis indexed by $R$. Each simple factor has dimension
$|Z/R|$ over the algebraic closure, since the algebra is free of this
rank over its centre. It follows that $\chi|_{N_H}$ has multiplicity
$h$ at every constituent. All the irreducibles over the same $H$-orbit
of constituents are twists of one another, by
$\Ind_{N_H}^H\Res_{N_H}^H\chi=\bigoplus_{x\in X}x\chi$ and reciprocity.
Consequently in the norm test of Lemma~\ref{D:radical} the determinant is
the $h$-th power of the product over a geometric twist orbit.
The geometric constituents of $B_i$ in this orbit are the $t$ embeddings
over the chosen embedding of $E$. The other factors in the rational
orbit contribute their transported embeddings. Thus the required
condition is $d_i(a)^h=1$, including its field conjugates.

\paragraph{The exact commutator subgroup on constants.}
We may work over rational functions by the preceding section.
Choose diagonal variables. Laurent monomials realize every character
of $S_H$ by faithfulness. Use the weight convention that conjugation
by a monomial of weight $x$ acts on $B$ as $\theta_x$.
The orbit sum of the central idempotents is central in the crossed
product. A primitive diagonal idempotent $f$ of $B_i$ is full in this
summand by conjugating with monomials and constant matrix units.

For a monomial $m$ of weight $x$ the homogeneous space $fBm f$
vanishes unless $x\in Y$. Otherwise it is one-dimensional over
$fBf=T$ and each nonzero member is invertible in the corner. Indeed,
a constant invertible matrix carries $\theta_x(f)$ to $f$, giving an
invertible homogeneous element in the corner after compression.
Finite sums have multiplicative leading terms for any additive total
ordering of the exponent lattice. Localizing by nonzero invariant
polynomials reaches the rational crossed product, by orbit products.
The corner is therefore a domain finite over the central invariant
field, hence a division ring. The leading-term map on its units is
multiplicative, by writing elements with invariant denominators.
In particular a constant is a product of commutators exactly when it is
one in the group of homogeneous units. Matrix reduction and transport
send the given constant determinants to a single element of $T^\times$
whose norm to $E$ is the Teichm\"uller lift of $d_i(a)$.

For $z\in Z$ use the normalized unit $c_z^{-1}m_z$ compressed by $f$,
where $m_z$ has weight $z$. Before compression it centralizes $B_i$ in
its block. For $y\in Y$ choose a homogeneous unit of weight $y$ as above.
Conjugating the normalized unit by this one multiplies it by
$\theta_y(c_z)^{-1}c_z$, a scalar since the automorphisms commute.
If $y$ generates $Y/Z$, the norm of that scalar is
\[
 \theta_{y^t}(c_z)^{-1}c_z=\beta(y^t,z)^{-1}.
\]
For $y\in Z$ the norm is $\beta(y,z)^{-t}$. The homogeneous group is
generated by these lifts for $Z$, one lift of a generator of $Y/Z$,
central monomials of trivial weight, and $T^\times$. Each commutator
has degree zero. Its norm is unchanged under conjugation. Commutators
with $T^\times$ give the entire kernel of $N_{T/E}$ by cyclic Hilbert 90,
with the trivial extension included. Thus the norms of constant
commutators and their products generate exactly
$\beta(Y^t,Z)=\mu_j$, by perfect duality modulo $R$. In particular
$j\mid h$ by the elementary divisors of a nondegenerate alternating
pairing. All roots in this subgroup are in $K$.

It follows that the constants of norm one vanish exactly under the
test \eqref{D:test}, by Proposition~\ref{D:detect}. For $H=\Delta$ the
residue norms are onto and one determinant entry per orbit can be
chosen independently. This proves \eqref{D:single}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{D:family}]
Use the group on $C_m\times C_m\times C_{m^2}$ with multiplication
\[
 (i,j,k)(i',j',k')=(i+i',j+j',k+k'+mji').
\]
The bilinear correction gives associativity. Let $u,v,w$ be the three
coordinate generators. The central subgroup $N=\langle w^m\rangle$
has quotient $C_m^3$, acting diagonally by three independent characters
on $\Z_p^3$ since $\mu_m\subset\Z_p^\times$.
For a character of $N$ with $\eta(w^m)=\zeta$ of order $n$, the
corresponding constant algebra has
\[
 vu=\zeta uv,\qquad u^m=v^m=1,\qquad w^m=\zeta,\qquad w\text{ central}.
\]
Its geometric central characters are the values on $u^n,v^n,w$.
The first two values lie in $K$. On the possible values of $w$ the
$p^b$-power Frobenius acts by multiplication by $\zeta^b$, since
$p^b\equiv1+bm\bmod m^2$. There is one rational twist orbit per $\eta$,
and $E=K$. In the coordinates dual to the three generators this gives
\[
 Z=\mu_n^2\times1,\qquad Y=\mu_n^2\times\langle\zeta^b\rangle,\qquad
 t=n/\gcd(n,b).
\]
The twist pairing on $Z$ is perfect since conjugation by $u,v$
implements the two generators with primitive commutator. Thus $h=n$
and $j=n/t$. Formula \eqref{D:single} gives \eqref{D:formula}. There is no
other primary part by the exponent bound.
\end{proof}

\paragraph{An integral witness.}
For $p=3,m=2$ the nontrivial central summand of $\Z_3\Delta$ is
$\Mat_2(\Z_3[i])$, with $w=i$ and $u,v$ given by a sign matrix and a
swap matrix. In this summand take $\operatorname{diag}(a,1)$ where $a$
is the Teichm\"uller lift of $1+i$ in the residue field of order nine,
and take the identity elsewhere. Its determinant has norm $-1$ to
$\Q_3$ since $(1+i)(1-i)=2$ in the residue field. Here $h=t=2$ and
$j=1$. Hence its reduced norm is one, its boundary is zero, and its
class is nontrivial. This computation uses the residue sign, not the
rational number $2$ as a norm in characteristic zero.

\section{The optimal exponent for a fixed action}\label{D:opt}
Separate the problem of varying coefficients for a given group from
varying the finite kernel at a fixed coefficient field. These operations
give different answers.

\begin{thm}\label{D:optimal}
Fix any faithful action of a finite group $V$ on a $\Z_p$-lattice $L$.
Suppose a Sylow $\ell$-subgroup $S$ of $V$ is abelian with elementary
divisors $m_1\ge m_2\ge\cdots$ in decreasing order, padded by ones.
If $\mu_{m_1}\subset K$, the largest possible exponent of
$\J_K(G)_\ell$ over groups inducing this action on $L$ is exactly
\[
 B(S)=m_3m_5m_7\cdots.
\]
It is attained by a split lattice extension. The construction for the
lower bound, giving a cyclic direct factor of this order, works for
arbitrary $K$ and even with $S$ replaced there by any abelian
$\ell$-subgroup of $V$.
\end{thm}

\begin{proof}
In \eqref{D:numbers} let $b_i$ be the elementary divisors of $Y/R$ in
decreasing order. Since $Z/R$ has cyclic quotient in $Y/R$, its elementary
divisors $a_i$ satisfy the interlacing inequalities
$b_i\ge a_i\ge b_{i+1}$. Indeed the number of elementary divisors of
order at least $\ell^j$ is the generator rank of the subgroup of
$\ell^{j-1}$-th powers. For the two groups these ranks differ by at most
one, since the latter power groups also have cyclic quotient and
subgroups of finite abelian groups cannot have larger rank.
Since $a_{2i-1}=a_{2i}$, both equal $b_{2i}$. It follows that
\[
 h=\prod_i b_{2i},\qquad
 t=|Y/R|/h^2,\qquad j=b_1/t,\qquad h/j=\prod_{i\ge1} b_{2i+1}.
\]
Here the third equality uses cyclicity of the quotient of order $t$,
so $t\mid b_1$. Since $Y/R$ is a subquotient of $\widehat S$,
$b_i\mid m_i$. Each test target in \eqref{D:test} has exponent dividing
$B(S)$ by \eqref{D:single} applied to $H$, proving the upper bound.

For the construction let $S\le V$ be any abelian $\ell$-subgroup.
The trivial case $S=1$ is immediate. Write $d_i=m_{2i-1}$, $c_i=m_{2i}$
for the pairs up to the last nontrivial odd entry. In the odd coordinate
groups of $S$ take
\[
 t_i=\prod_{j\ge i}d_j/c_j,\qquad
 r_i=d_i/t_i\pmod {d_i}.
\]
These are integral since $d_i\ge c_i\ge d_{i+1}$ are powers of the same
prime. Set $r$ equal to this vector with even coordinates zero and
$R_0=\langle r\rangle$. Then $|R_0|=t_1$ and
$S/R_0\simeq\prod_i C_{c_i}^2$. Indeed in the odd dual coordinates
with generators $x_i$ evaluating on $r$ as $1/t_i$ in $\Q/\Z$,
the characters $x_{i+1}-(d_i/c_i)x_i$ (last $x_{i+1}=0$) annihilate $r$.
They have orders $c_i$, are independent by successive coordinates,
and counting proves the assertion. Choose a perfect alternating pairing
on this quotient and write $\beta_0$ for its pullback. Choose a character
$\rho$ of $S$ primitive on $R_0$.

Take a finite unramified extension $E/K$ with $n=|k_E|-1$ divisible by
$m_1$ and $\prod c_i$, and with $m_1\mid\binom n2$. These conditions are
possible by taking the residue degree sufficiently divisible. Use a
cyclic kernel $C=\langle z\rangle$ of order $n$, and the faithful
character $\eta(z)=\zeta_n$. Then $K(\zeta_n)=E$ by the residue field.
Identify the pairing values with powers of $\zeta_n$. Make a central
extension $\widetilde S$ of $S$ by $C$ with that commutator form and
with lifts of the coordinate generators $e_i$ satisfying
\[
 u_i^{m_i}=z^{a_i'},\qquad
 \zeta_n^{a_i'n/m_i}=\rho(e_i).
\]
To prescribe such lifts, use the sum of the coordinate
carry cocycles with coefficients $a_i'$ and the strictly triangular
bilinear cocycle for the commutators. Each bilinear entry has order
dividing both corresponding moduli, so this is well-defined and gives
the indicated kernel without extra relations.

At $\eta$, the geometric simple components correspond to the possible
central characters on the lifts of $R_0$. For a monomial lift $u_s$
of $s\in R_0$, its $n$-th power has value $\rho(s)$ under $\eta$.
Indeed the commutator corrections are killed by $\binom n2$ and the
remaining powers are prescribed above. The residue Frobenius of $E$
therefore translates the characters by $\rho|_{R_0}$, since its power
is $1+n$ on these roots of unity. This is a single orbit of length
$t_1$. In the block over $E$ with central character $\eta$, the full
twist group is $Y=\widehat S$ and $Z=R_0^\perp$. The twist pairing
on $Z$ is nondegenerate by conjugation with the $u_s$ for $s\in S$,
using the perfect pairing modulo $R_0$. Thus the $R$ of \eqref{D:numbers}
is trivial and $h=\prod_i c_i$. The calculation \eqref{D:single} on this
block gives exactly $C_{B(S)}$. This calculation is valid over the
stated $K$ because the integral orbit block of $C$ is the unramified integer
ring of $E$, by the description of $\eta$, and the entire corresponding
corner is the $\eta$-block over that ring. Equivalently one may extend
to $E$ and project to $\eta$. This gives an isomorphism on that orbit block,
as seen on the basis of lifts of $S$. In particular no descent by
taking fixed points of a Whitehead group is being assumed.

Finally put $I=V/S$. Choose representatives $v_i$, with $v_S=1$.
For a normalized cocycle $\alpha$ defining $\widetilde S$ use the
permutation module $C^I$ and the cocycle on $V$ given by
\[
 d(g,i)=v_i^{-1}g v_{g^{-1}i},\qquad
 \widetilde\alpha(g,g')_i=\alpha(d(g,i),d(g',g^{-1}i)).
\]
The cocycle equation follows from
$d(gg',i)=d(g,i)d(g',g^{-1}i)$. Take this extension $\Delta$ of $V$
and set $G=L\rtimes\Delta$. The rational character orbit supported at
the coordinate $S$ and faithful there has stabilizer exactly $S$ in $V$.
Its idempotent is integral since $p\nmid |C|$. The sum of its translates
is a central idempotent of the integral and generic rings. The corner
at the chosen coordinate is full in each orbit summand (conjugate
idempotents), and projection onto this coordinate recovers exactly
the block for $\widetilde S$ just computed. The other kernel coordinates
act trivially and only $S$ survives compression. Morita invariance,
or using the same matrix units in both rings, identifies the two
relative kernels on this summand. This proves the direct-factor assertion
even if $p$ divides $|V|$.
\end{proof}

For example, with $S=C_\ell^3$ and fixed $K$ containing $\mu_\ell$, the
largest exponent is $\ell$ regardless of how many higher roots of unity
$K$ already contains. With the extension fixed, Theorem~\ref{D:small}
instead makes the group disappear over sufficiently large coefficients.

\subsection{Descent of the optimal bound}

\begin{thm}\label{D:rootfree}
The optimal exponent in Theorem~\ref{D:optimal} holds for every finite
extension $K/\Q_p$ and every $\ell\ne p$ with $S$ abelian.
\end{thm}

\begin{proof}
Only the upper bound remains. By Section 2 take a test group $H$
and work over rational functions, with $D=S_H$ abelian. We spell out
the descent because adjoining roots and checking vanishing there would
lose precisely the type of class occurring in Theorem~\ref{D:family}.

\paragraph{One orbit over its field of definition.}
Write $X=\operatorname{Hom}(D,\overline K^\times)$. In $\overline K H$
take an $X$-orbit of simple factors. It corresponds to one $H$-orbit
of absolute constituents on $N_H$ by the argument in Section 3.
Its idempotent sum is primitive central in the generic crossed product
over the invariant field with algebraically closed constants. This
follows by splitting over the variable field and taking the orbit
of the matrix factors of $\overline K(U)[N_H]$.
Let $E$ be the field of definition of the selected orbit sum. It is
unramified by $p\nmid |H|$. We can work on this one orbit over $E$.
Indeed the summand over $K$ for the sum of all conjugates maps
isomorphically to the chosen summand over $E$ considered as a
$K$-algebra. After extending to $\overline K$ the map just matches the
conjugate summands. This applies to both the constant and the generic
algebras. Write $B$ for the selected constant ring and $A$ for the
generic one, central simple over its centre $F$. This centre contains
$E(U)^D$ and can be strictly larger. The field $F$ is regular over
$E$ since the chosen generic summand stays simple over algebraically
closed constants. Denote the scalar extensions to algebraically
closed constants by bars.

Let $Z\le X$ be the stabilizer of a geometric factor. The alternating
pairing $\beta$ on $Z$ from implementing twists on that factor is the
same on every factor, by commutativity of $X$. Write $R=\rad\beta$,
$h=\sqrt{|Z/R|}$ and $e_0=\exp(Z/R)$. For arithmetic Frobenius $\sigma$
over $E$, with residue cardinality $q$, we have
\[
 \beta(z,w)^q=\beta(z^q,w^q)=\beta(z,w)^{q^2}.
\]
All field and character data here are unramified. Thus $e_0\mid q-1$.
Each geometric primitive idempotent has generic reduced rank $h$ by the
multiplicity calculation in Section 3.

\paragraph{Comparing rational factors.}
A rational simple factor of $B$ has centre $T$, unramified of degree
$t$ over $E$, and a primitive idempotent $f$ of generic reduced rank
$ht$. We choose $f$ integral using the matrix units of Section 3. A determinant $a\in T^\times$ on this factor has norm in $A$
equal to $N_{T/E}(a)^h$. Its class in $K_1(A)$ depends only on
$N_{T/E}(a)$ because an automorphism of $FT/F$ is inner on the embedded field
in $fAf$ by Skolem--Noether, and Hilbert 90 applies. The same norm
gives the same class even on different factors for unit determinants.
Indeed, for centres $T,T'$ use $P=TT'$. Lift $a$ by the norm from
$P/T$, possible on units by unramifiedness. Multiplication by this lift
on $P$ over $T$ has determinant $a$. The two regular embeddings of
$FP$, using $T$ and $T'$, lie in stabilized corners of the same reduced
rank $h[P:E]$. Identify the corners by conjugacy of the idempotents
and then the embeddings by Skolem--Noether. Taking the determinant
over $T'$ gives the same norm to $E$ as required. Hence the norm-one
constant images of units are parametrized by a quotient of $\mu_h(E)$,
using any chosen primitive idempotent $f$ as above. In particular if $h=1$ we are done.

\paragraph{The arithmetic shift.}
Assume $h>1$, so $q\equiv1\bmod\ell$. Choose a geometric constituent
$i$ of the selected rational factor, and $\chi\in X$ with
$\theta_\chi(i)=\sigma(i)$ on factor idempotents. Put $Y=\langle Z,\chi\rangle$.
The length $t$ of the Frobenius orbit is the least positive $a$ with
$\chi^{s_a}\in Z$, where $s_a=1+q+\cdots+q^{a-1}$. Put
$r=|Y/Z|$ and $j=\exp(Y^r R/R)$. If $\ell$ is odd or $q\equiv1\bmod4$,
the elementary lifting of exponent formula gives $v_\ell(s_a)=v_\ell(a)$
and $t=r$. In general $t\mid r$ by the same valuation formula for odd
$\ell$ and by the valuations below for $\ell=2$. We show
that the preceding parametrization kills $\mu_j$. This suffices by the
interlacing calculation in Theorem~\ref{D:optimal}.

\paragraph{Descending the commuting operators.}
For each $z\in Z$, extend $\beta(-,z)$ to a character $\lambda_z$ of
$X$. There is a unit $c_z\in\overline B$ implementing $\theta_z$ and
satisfying
$\theta_x(c_z)=\lambda_z(x)c_z$ for all $x\in X$. Indeed, on the
chosen factor use any implementing matrix. On its $x$-translate use
$\lambda_z(x)^{-1}$ times the transported matrix. Independence of the
transporter is exactly the condition on $Z$. Let $m_z$ be a nonzero
rational eigenfunction inducing $\theta_z$ by conjugation. Set
$U_z=c_z^{-1}m_z$. It commutes with $\overline B$. For any weight $x$
and constant matrix $b$, we have
\begin{equation}\label{D:eigen}
 (b m_x)U_z=\lambda_z(x)^{-1}U_z(b m_x).
\end{equation}
These operators can be rescaled by central factors to lie in $A$.
Indeed, on the variable field conjugation by $U_z$ is the action of
a fixed element of $D$ by applying
\eqref{D:eigen} to eigenfunctions and using $X^\vee=D$. The eigenfunctions span the variable
field over the invariant field. Thus the conjugation action is defined
over $E$ on both generators of $\overline A$, the variable field and
the constants $\overline B$. All Galois conjugates of $U_z$ differ
from it by central factors. Hilbert 90 over a finite Galois enlargement
of constants gives the asserted rescaling, which preserves \eqref{D:eigen}.

The $U_z$ commute with $f$ and $T$. The commutators of their compressions
give the scalars $\beta(w,z)^{-1}$, whose norms from $T$ generate
$\beta(Z^t,Z)$. It remains to produce the contribution of $\chi$.

\paragraph{Cycling the factors.}
Over algebraically closed constants, $f=\sum_{i'=0}^{t-1} f_{i'}$
with $f_{i'}$ primitive in the $\sigma^{i'}$-translate of the chosen
factor and $\sigma f_{i'}=f_{i'+1}$ cyclically. For each $z$ put
$\xi_z=\lambda_z(\chi)^{-1}$. Then
$\xi_z^{s_t}=\beta(\chi^{s_t},z)^{-1}$ belongs to $\mu_{e_0}$, so
$\xi_z^{q^t-1}=1$. These scalars therefore lie in $T$ in the selected
embedding. In $f\overline A f$ choose an invertible cyclic array of
arrows $f_{i'}\to f_{i'+1}$, one in each indicated space and zero
elsewhere, of the form $b_{i'}m_{\chi^{q^{i'}}}f_{i'}$.
Such arrows exist because the weight carries the source factor to the
target factor and a constant matrix can identify the primitive
idempotents there. Each arrow is invertible between its two corners.

By \eqref{D:eigen} this array $P_0$ satisfies
\[
 P_0(fU_z)=(fU_z)P_0\,d_z,\qquad
 d_z=\sum_{i'=0}^{t-1}\xi_z^{q^{i'}} f_{i'}\in T^\times
 \quad(z\in Z).
\]
These are simultaneous linear equations over $F$ on $fAf$.
We may also require the array to send the $i'$-th summand to the
next one. This is the linear equation $P_0 b=\sigma^{-1}(b)P_0$
for all $b\in T$, with the indicated cyclic order of embeddings.
The reduced norm polynomial on their solution space is not identically
zero by the displayed construction. Since $F$ is infinite, there is
an invertible solution over $F$. Thus each $d_z$ is a multiplicative
commutator in the corner. Its norm to $E$ is
$\beta(\chi^{s_t},z)^{-1}$. Thus the norms already account for
$\beta(Z^t,Z)$ and $\beta(\chi^{s_t},Z)$.
When $v_\ell(s_t)=v_\ell(r)$ these generate $\beta(Y^r,Z)=\mu_j$ since
$t\mid r$ and $r\mid s_t$. This settles all cases except possibly
$q\equiv3\bmod4$, $\ell=2$. Then $e_0=2$. For even $a$,
$v_2(s_a)=v_2(q+1)+v_2(a)-1$ and for odd $a$ the valuation is zero.
By minimality of $t$, a strict overshoot $v_2(s_t)>v_2(r)$ is possible
only for $t=2$ and $r\ge2$. We may moreover assume that
$w=\chi^r\notin R$, since otherwise $j=1$.

\paragraph{The quadratic exception.}
We now show that the parameter $-1\in E^\times$ is killed even in this
case. Here $T/E$ is unramified quadratic, $T=E(i)$ with $i^2=-1$.
Choose $\lambda_w$ to be trivial on $\chi$, possible because
$\beta(w,w)=1$ and $\langle\chi\rangle\cap Z=\langle w\rangle$.
Put $V_0=fU_w$. Then $P_0$ (the descended invertible solution above)
commutes with $V_0$. By the cyclic array condition, $P_0$ induces the nontrivial automorphism of
$FT/F$. Some $fU_z$ conjugates $V_0$ to $-V_0$ and fixes $FT$ pointwise,
as $w\notin R$.

We have $V_0^2=df$ for $d\in F^\times$. In fact over algebraically closed
constants the corner is spanned over the extended centre by compressions
of $b m_x$ with $b$ constant and $x\in Y$. A weight carrying either
of the two geometric factors to one of them is in
$Z\cup\chi Z\cup\chi^{-1}Z$. For those weights $\lambda_w(x)^2=1$.
Equation \eqref{D:eigen} proves centrality.

\paragraph{Why $d$ is a sum of two squares.}
We give the field argument in detail. Let $E^{\rm nr}$ denote the union
of finite unramified extensions in a fixed algebraic closure. Choose an
absolute constituent $\eta$ on $N_H$ in our orbit and write $W\le D$
for its stabilizer. Over $E^{\rm nr}$ use the representation on the
induced space of $\eta$, with the variable field acting by conjugate
scalars on the cosets of $N_H$. This embeds $F$ in $E^{\rm nr}(U)$.
After extending constants the centre in this embedding is
$E^{\rm nr}(U)^W$. On splitting over the variable field the factors
are labelled by the conjugates of $\eta$, so taking invariants identifies
a central element with its scalar at $\eta$, fixed by $W$.
The Galois group $\Pi$ of $E^{\rm nr}(U)/F$ is consequently abelian
with exact sequence
\begin{equation}\label{D:absseq}
 1\longrightarrow W\longrightarrow\Pi\longrightarrow
 \widehat{\Z}\longrightarrow1 .
\end{equation}
Indeed it is a closed subgroup of
$D\times\Gal(E^{\rm nr}/E)$ over $E(U)^D$, and the last map is onto
because $F$ is regular over $E$.

In this representation the matrix of $V_0$ has the form
$u m_w C$ with $u\in (E^{\rm nr}(U)^W)^\times$ and $C$ a constant
matrix. Here $u$ is the central rescaling in Hilbert 90 and the
diagonal entries for $m_w$ are root-of-unity multiples of $m_w$.
All choices can be made over finite unramified constants. Moreover,
before central rescaling, $C$ is invertible on the image of $f$ with
integral inverse there. To see this, use integral matrix units of the
split group algebra over unramified integers and an integral primitive
$f$. The twist automorphisms preserve the integral matrix factors.
An implementing matrix on one factor can be taken in the integral
general linear group since it carries a system of matrix units to
another. Transport to the remaining factors uses only integral
automorphisms and roots of unity. Choose $m_w$ in the rational variable
field over a finite unramified splitting field, possible by the weight
decomposition. The diagonal matrix after removing $m_w$ is integral
and invertible. The resulting constant operator commutes with $f$ and
restricts invertibly to its image on an integral induced lattice.
These choices also justify using only unramified constants in the
central rescaling.

Since $C^2$ on that image is the scalar $d/(u m_w)^2$, this scalar
is a constant unit. It is a square in $E^{\rm nr}$, as $p$ is odd.
Thus $\sqrt d$ lies in $E^{\rm nr}(U)$, and its character on $W$ is
$w|_W$ up to inversion. In particular $w^2$ kills $W$, so $w|_W$ is the square of a character of order dividing
four on $W$, by taking $\chi^{r/2}|_W$ (or its inverse). The character
of $\sqrt d$ on all of $\Pi$ therefore lifts from $C_2$ to $C_4$. Indeed,
\eqref{D:absseq} splits by lifting a topological generator, the group is
abelian, and every quadratic character of $\widehat{\Z}$ lifts.
Here the character values are abstract cyclic groups, with trivial
Galois action.

If $d$ is nonsquare, $F(\sqrt d)$ consequently lies in a cyclic
quartic extension. In particular $-1$ is a norm from $F(\sqrt d)$.
Indeed, write the quartic field as $F(\sqrt d)(\sqrt a)$.
For a generator $\gamma$ the ratio $\gamma(\sqrt a)/\sqrt a$
lies in the quadratic subfield and has norm $-1$ there since
$\gamma^2(\sqrt a)=-\sqrt a$. Writing this norm as $x^2-dy^2=-1$
gives $d=(x/y)^2+(1/y)^2$ since $i\notin F$.
For square $d$ the conclusion is immediate. In either case $d$ is a
norm from $FT/F$.

\paragraph{The last commutator.}
Let $b$ generate the Teichm\"uller group of $T$ and put
$a=b^{(q-1)/2}$. Then $N_{T/E}(a)=-1$ and $\sigma(b)/b=a^2$.
We show that some $l\in(FT[V_0])^\times$ has norm $bc$ to $FT$,
$c\in F^\times$, for the involution $V_0\mapsto -V_0$.
This quadratic algebra is \'etale since $V_0^2=d$ and $V_0$ is conjugate
to its negative over $FT$. The split case is immediate.
Otherwise take a nonzero linear form $L_0:FT\to F$ killing $b$.
The binary form $L_0(x^2)$ is a scalar multiple, after change of
variables over $F$, of the norm from $FT/F$. Indeed for
$b=b_1+i b_2$, use $L_0(X+iY)=b_2 X-b_1 Y$. The form is
$b_2(X^2-Y^2)-2b_1XY$, of discriminant $4N_{T/E}(b)$.
The latter has the square class of $-1$ since $N_{T/E}(b)$ is a
primitive residue unit and $q\equiv3\bmod4$.
As $d$ is a norm, we can find nonzero $x,y\in FT$ with
$L_0(x^2)=dL_0(y^2)$. Hence $l=x+yV_0$ has the required nonzero norm.
Now $(P_0 lP_0^{-1})l^{-1}$ has norm $\sigma(b)/b=a^2$.
Dividing it by $a$ gives norm one, hence a commutator by Hilbert 90
and the sign-changing $fU_z$ above, also in the split case. Thus $a$
is trivial in the corner's $K_1$. Its norm parameter is $-1$, as
required. This completes the proof for every coefficient field.
\end{proof}

\begin{cor}\label{D:extra}
For abelian $S$ and every $K$, the common kernel has trivial $\ell$-part
for all groups realizing a fixed faithful action if and only if $S$
has at most two generators. This always holds for abelian $S$ if $d\le2$.
\end{cor}
\begin{proof}
Use $B(S)=1$ and the fact that a faithful diagonal representation over
an algebraic closure has at least as many weights as the generator rank.
\end{proof}
\begin{cor}[Persistence]\label{D:pers}
If $V$ contains $C_\ell^4$, any fixed faithful lattice action of $V$
occurs in a split lattice extension whose common kernel has nontrivial
$\ell$-part over every sufficiently large coefficient field.
\end{cor}
\begin{proof}
Apply the construction of Theorem~\ref{D:optimal} to this subgroup.
Here $R_0=1$ and the projective pairing is perfect on $C_\ell^4$.
Keep the constructed group fixed. Over any sufficiently large field
the selected faithful kernel character is rational, with the same
stabilizer. In its corner $t=1$, $h=\ell^2$, $j=\ell$ and the
field contains $\mu_{\ell^2}$. Formula \eqref{D:single} gives $C_\ell$.
\end{proof}
\section{The low-dimensional problem for projective representations}
\label{D:sec:small}
In this and the following sections enlarge the constants sufficiently.
For every test group take splitting fields for it and its subgroups
and for the twisted group algebras used below. Intertwiners may be
chosen with root-of-unity multipliers. Normalizing their determinants
to one gives this immediately. Include the roots for all finite
character groups in use, the roots of orders $\ell h$ occurring below
and the square or cube roots for the finitely many scalar normalizations
in the proof. These choices can be made over a fixed finite extension
before further base change. They can even be made by adjoining roots
of unity in the scalar normalizations when the scalar is a product of
finite-order weights and multiplier values. It suffices to use one
selected presentation and set of choices per case.

By Proposition~\ref{D:detect}, take $p\nmid |H|$ and $S_H$ an $\ell$-group.
Fix $\eta\in\Irr(N_H)$ and let $W\le S_H$ be its stabilizer. Over
$M_0=K(U)$, compress by the idempotent of $\eta$ and then by a
primitive idempotent of its matrix component. One obtains the pair
\begin{equation}\label{D:pair}
 B_W=K^\alpha W\ \subset\ A_W=M_0*_\alpha W.
\end{equation}
Indeed elements outside the stabilizer give zero on compression,
and in the stabilizer multiplying each lift by an inverse intertwining
matrix makes it centralize the matrix units. The remaining products
have scalar factor set $\alpha$. The two compressions are full on the
orbit summand, for constants and generically. This also shows that
the map on $K_1$ is the one from \eqref{D:pair}. The action on $M_0$ is
faithful, so $A_W$ is central simple over $M_0^W$. The representation
independence argument of Section 2 works verbatim with the scalar
cocycle. We may use any faithful representation of $W$ on at most
three variables, padding by trivial variables if necessary.

The generic reduced rank of a primitive idempotent of a split constant
factor of degree $r$ is $r$ since after splitting by $M_0$ the action on
constants is the twisted regular representation. Write $d_0$ for the
least projective irreducible degree for $\alpha$. The cases below give
directly that all degrees are multiples of $d_0$. Thus for a primitive
idempotent $e$ of that least degree all constant classes are of the form
\[
 [a]_e=[1-e+ae]\qquad(a\in K^\times)
\]
in $K_1(A_W)$. Indeed, idempotents of equal reduced rank in a central
simple algebra are equivalent, also after stabilization. The norm is
$a^{d_0}$. We must show that $[a]_e=1$ for $a\in\mu_{d_0}$.

\paragraph{Monomial structure.}
Over sufficiently large constants a nonabelian $\ell$-group with this
faithful representation can occur only for $\ell=2,3$. The nonlinear
constituent has dimension $\ell$, since irreducible degrees of
$\ell$-groups are powers of $\ell$. In its image take a noncentral
abelian normal subgroup by adjoining to the centre an element central
modulo the centre. Its weight spaces give $\ell$ lines permuted
transitively, by irreducibility and faithfulness of the image action.
Any remaining constituent is linear. Thus $W$ has diagonal subgroup
$D$ with $W/D$ cyclic of order $\ell$. Let $t$ lift a generator and
write $t c$ for its conjugation action on $c\in D$, using additive
notation for $D$ where convenient. For $\ell=2$ it swaps the first two
weights and fixes the third. For $\ell=3$ it cycles all three. Coordinate
scalars in the monomial matrices may be taken to be roots of unity by
rescaling the basis along the cycles.

Let $u_c$ be the twisted group units. On $D$ put
\[
 \beta(c,c')=[u_c,u_{c'}],\quad R=\rad\beta,\quad
 E=D/R,\quad h=\sqrt{|E|}.
\]
We use $E$ here for a group. Since $D$ has at most three generators,
$E\simeq C_h^2$ by alternating elementary divisors. Every simple
component of $B_D$ is a matrix algebra of degree $h$ corresponding to a
character of its centre with basis $u_r$ for $r\in R$. These characters
form a torsor for $\widehat R$. If some such character is fixed by $t$,
$d_0=h$ and all irreducible degrees are $h$ or $\ell h$. Otherwise all
degrees are $\ell h$. Indeed the moving orbits give induced matrix
blocks, and the fixed blocks extend by an intertwiner whose $\ell$-th
power is corrected by a scalar to agree with the lifted power.
Equivalently their compressed algebra over constants is a split twisted
cyclic algebra of dimension $\ell$.

\begin{lem}[The diagonal corner]\label{D:diag}
For a primitive idempotent $f$ of $B_D$, $D_f=f A_D f$ is a division
algebra over $M_0^D$. It is a direct sum of one-dimensional spaces over
this field labelled by $E$. For $c\in D$ the space labelled by its
class contains the compression of
\[
 U_c=y u_c,\qquad z(y)/y=\beta(z,c)^{-1}\quad(z\in D),
\]
where $y$ can be any Laurent monomial with this character in the variables.
Two such units for $c,c'$ have commutator $\beta(c,c')^{-1}$.
\end{lem}
\begin{proof}
The weights generate $\widehat D$. Each $U_c$ centralizes $B_D$, and
multiplication gives the stated commutator. Decomposing in Laurent
monomials as in Section 3, a weight preserves the selected factor
exactly when it kills $R$. Each such weight has the displayed form
uniquely modulo $R$. The corner at each exponent is one-dimensional
over $K$ and its nonzero terms are invertible. The leading-term argument
of that section gives a division ring. In particular one may use any
additive monomial order to compare the values of these units.
\end{proof}

If $W$ is abelian, use the same argument with $D=W$. The scalar
commutators give $\mu_h$ and $d_0=h$, proving the claim. Assume from
now on that $W$ is nonabelian.

\paragraph{Returning a corner to itself.}
Choose a Laurent monomial $b$ such that conjugation by $b u_t$ preserves
the chosen factor of $B_D$. This is possible since any character of
$R$ extends to $D$ and is realized by a monomial. Take $b=1$ for a
fixed factor. A further constant unit $s\in B_D^\times$ makes
$s b u_t$ preserve $f$. Let
\[
 T=f s b u_t f,\qquad \tau=\Ad(T)|_{D_f}.
\]
This is a unit of $f A_W f$ acting by $t$ on the centre $M_0^D$.
The map $\tau$ sends the line of $c$ to that of $tc$. On the above
monomial representatives it acts by conjugation by $b u_t$ before
compression, because the result still centralizes $B_D$. In particular,
for $\chi'(z)=z(b)/b$ we have, when $\ell=2$,
\begin{equation}\label{D:square}
 \tau^2(U_c)=\chi'(c+tc)^{-1} U_c
\end{equation}
inside the corner, since $u_t^2\in B_D$. We suppress $f$ when working
in this corner.

\section{A fixed simple component}
Take a fixed factor, with $b=1$. We have $T^\ell\in K^\times f$.
Normalize $T$ by a scalar so $T^\ell=f$. The idempotent
$e=\ell^{-1}(f+T+\cdots+T^{\ell-1})$ is primitive in $B_W$ of
reduced rank $h$ since $fB_W f$ is the split cyclic algebra generated
by $T$ with powers independent in their coset spaces. Any unit of
$D_f$ fixed by $\tau$ commutes with $e$ and restricts to a unit in
$eA_W e$. We seek a fixed pair with primitive $h$-th scalar commutator.
This distinction between $f$ and $e$ matters, since $f$ itself has
reduced rank $\ell h$. If $h=1$ there is nothing to prove.

If $E$ has a $t$-fixed element $v$ of order $h$, choose its partner
$x$ for the pairing. Cyclic Hilbert 90 on $M_0^D/M_0^W$ gives a
nonzero fixed element on the line of $v$. The direct sum of the lines
in the $t$-orbit of $x$ has a nonzero fixed vector by semilinear
descent. It is a unit by Lemma~\ref{D:diag}. All those lines commute with
the chosen first element up to the same primitive root. For $\ell=2$
this suffices, since $D/D^t$ embeds into the cyclic group of ratios of
the two swapped weights. Thus the image of $D^t$ in $C_h^2$ has cyclic
quotient and contains an element of order $h$.

Suppose $\ell=3$. If $t$ acts trivially on $E/3E$, then for $h=3$
we are done. For $9\mid h$ the operator $1+t+t^2$ on $E/9E$ would be
$3I$, whose image is noncyclic. But it factors through the image of
$D^t$, a cyclic scalar group. In the remaining case take $x$ such that
$x,tx$ are a basis modulo $3$, hence a basis of $E$. As $t$ preserves
the pairing it has determinant one. By Cayley--Hamilton,
$1+t+t^2=(1+\operatorname{tr}t)t$. The image is fixed by $t$ and
$t^2x-tx$ is primitive, so $1+t+t^2=0$ on $E$.

Choose a monomial representative $U_0$ on the line of $x$ and put
$U_1=\tau U_0$, $U_2=\tau^2 U_0$. Then for indices modulo three,
\[
 U_iU_{i+1}=qU_{i+1}U_i,\quad \ord(q)=h,\qquad
 P=U_0U_1U_2\in (M_0^D)^\times .
\]
The three exponent vectors are distinct, since their characters are
distinct, and are cyclic permutations. Choose an additive total order
so their values satisfy $u_0<u_1<u_2$. Indeed the cyclic orbit of a
nonconstant triple is a nondegenerate triangle in the plane of fixed
coordinate sum, so a linear functional can order them as prescribed.

\begin{lem}[Cyclic triple]\label{D:triple}
In this situation the fixed division ring contains a pair of units
$F,g$ with $Fg=qgF$.
\end{lem}
\begin{proof}
We adapt the expressions of Fryer \cite[Proposition 3.3]{D:Fryer}.
We check them with central product $P$ and $q$ a root of unity.
For a primitive cube root $\omega$ put
\[
 A=\sum_{i=0}^2\omega^i U_i,\quad B=\sum_{i=0}^2\omega^i U_i^{-1},
 \quad X=\sum_i U_i,\quad Y=\sum_i U_i^{-1},\quad g=A^{-1}B .
\]
Both $A$ and $B$ are nonzero by the term order and transform by
$\omega^2$, so $g$ is fixed. Set
\begin{equation}\label{D:F}
 F=Y-\omega^2 Xg-(\omega-\omega^2)
       \left(qP^{-1}g^{-1}+\omega^2Pq^{-1}g^2\right).
\end{equation}
All its terms are fixed. Write $s=(\omega-\omega^2)(1-q^{-1})$ and
$C=AY-qYA$. Expanding the three cyclic pairs gives
\[
 AX-XA=sPB,\qquad YB-BY=-sqP^{-1}A,\qquad XB-qBX=\omega C.
\]
Indeed the coefficient at $U_iU_{i+1}$ in the first difference is
$\omega^i(1-\omega)(1-q^{-1})$, and
$U_i^{-1}U_{i+1}^{-1}=qP^{-1}U_{i+2}$ gives the second identity.
In the last one the diagonal terms sum to zero, and only
$U_iU_{i+1}^{-1}$ survives with coefficient
$\omega^{i+1}(1-q^2)$. Substitution gives
\[
 \begin{split}
 qgX &= Xg-sP g^2-\omega A^{-1} C,\\
 qgY &= Yg-A^{-1} C g+sq^2P^{-1},\\
 qg(Y-\omega^2Xg)-(Y-\omega^2Xg)g
   &=sq^2P^{-1}+\omega^2sP g^3.
 \end{split}
\]
The correction in \eqref{D:F} cancels this expression. Finally $g$ has
value $-u_0-u_2$. The two correction terms have values
$-u_1$ and $u_1-u_0-u_2$, both greater than $-u_2$. The leading term
of $Y-\omega^2Xg$ is $(1-\omega)U_2^{-1}$, so $F$ is a unit.
\end{proof}
Compression to $e$ kills $[q]_e$ and settles the fixed case.

\section{Moving simple components}
Suppose now no factor of $B_D$ is fixed. Then $f$ itself is primitive
in $B_W$ with reduced rank $\ell h$. If $h=1$, an element of
$(M_0^D)^\times$ transforming by a primitive $\ell$-th root under $t$
exists by the normal basis theorem and gives that root as a commutator
with $T$. Hence assume $h>1$. Write $A_0=D^t$ and
$\gamma(r)=[u_t,u_r]$ for $r\in A_0$. This is a character on $A_0$.
We will use
\begin{equation}\label{D:moving}
 \gamma|_{R^t}\ne1,\qquad
 \chi'|_{R^t}=\gamma|_{R^t},\qquad
 \gamma(r)^\ell=\beta(t^\ell,r)\quad(r\in A_0).
\end{equation}
Indeed a fixed central character exists exactly when the discrepancy
of one character and its translate on $R$ is trivial on $R^t$.
This follows by dualizing $t-1$ on $R$, and on fixed elements the
discrepancy is $\gamma$ up to inversion. The second identity follows by
applying $\tau$ to $u_r f$, a nonzero scalar in the corner for $r\in R^t$.
The last is conjugation by the lifted power.

\subsection{Three cyclically permuted variables}
Here $A_0$ is cyclic and contains $t^3$. Thus $\gamma^3=1$ on $A_0$.
By \eqref{D:moving}, $R^t=A_0$. The two ratios of consecutive variables
give characters generating $\widehat{D/A_0}$, since their common kernel is
$A_0$. As a module with the cyclic action it is generated by one such
ratio over $\Z_3[T_0]/(1+T_0+T_0^2)$, where $T_0$ acts by $t$.
This ring is a discrete valuation ring by the Eisenstein polynomial
after translating $T_0$ by $1$. Hence its submodule $\widehat{D/R}$ is
also cyclic over this ring, generated by a character realized by a
total-degree-zero Laurent monomial $y$. This character and its translate
generate the full dual. Use $U=y u_c$ in the corner as in Lemma~\ref{D:diag}
and $V_1=\tau U$. Then $UV_1=q V_1U$ for a primitive $h$-th root $q$.
The product $UV_1\tau V_1$ is constant in the corner, since
$y\,t(y)\,t^2(y)$ is constant and $c+tc+t^2c\in A_0\subset R$.
Scale $U$ so the product is one.

For $a$ a primitive $3h$-th root, or $a=1$, choose $j$ with
$q^{-j}=a^{-3}$. In $D_f$ put $H_a=1+aU+a^2UV_1$. It is nonzero
because the exponents of $1,U,UV_1$ are distinct. Direct multiplication
gives
\[
 U\tau(H_a)=U+aUV_1+a^2=a^2\Ad(V_1^j)(H_a).
\]
Since $\tau$ is inner in $fA_Wf$, comparison in $K_1$ with the
identity at $a=1$ gives $[a^2]_f=1$. This kills $\mu_{3h}$.

\subsection{Two swapped variables}
Put $H_0=\im(A_0\to E)$ and $k_0=[E:H_0]$. The quotient is cyclic
since $D/A_0$ is cyclic, so $k_0\mid h$. If $k_0=h$, a power $y$ of
the ratio of the swapped variables realizes a character of $D$ with
kernel containing $R+A_0$ and order $h$. Take the corresponding
$U=y u_c$. As $t$ negates this character, $tc=-c$ modulo $R$.
Consequently $U\tau U$ is constant, and after scaling $\tau U=U^{-1}$.
There is a $V_1$ in $D_f$ with $UV_1=qV_1U$ for a primitive $h$-th
root. For $a$ primitive of order $2h$ or $a=1$, take $q^{-j}=a^{-2}$.
Then
\[
 U\tau(1+aU)=U+a=a\Ad(V_1^j)(1+aU).
\]
Both $1+aU$ and $1+U$ are nonzero by their distinct monomial terms.
This gives $[a]_f=1$.

Suppose $k_0<h$. Choose a basis $x,y$ of $E$ with
$H_0=\langle k_0x,y\rangle$. We have $ty=y$ and $tx=x+B y$
by preservation of the pairing. Since $t^2$ acts trivially on $E$,
$2B=0\bmod h$. Also $x+tx\in H_0$, giving $k_0\mid2$. We claim that
there exists $c\in D$ with $\chi'(c+tc)$ of order $h$.

If $k_0=1$, $A_0$ has at most two generators and maps onto $C_h^2$.
The induced map $A_0/hA_0\to E$ is an isomorphism by counting,
so $R^t=h A_0$. Choose $r=hc$ in $R^t$ with $\gamma(r)=-1$ by
\eqref{D:moving}. Then $\chi'(2c)$ has order $h$.

If $k_0=2$, then $4\mid h$. Since $A_0$ has at most two generators
and $H_0$ has rank two, their quotients modulo two are isomorphic.
Choose $r=2s_0\in R^t$ with $\gamma(r)=-1$, $s_0\in A_0$.
Write the images of $t^2$ and $s_0$ as
$2m x+n y$ and $(h/2)(\delta x+\epsilon y)$. Since
$\beta(t^2,s_0)=\gamma(2s_0)=-1$, both $n$ and $\delta$ are odd.
Lift $x$ to $c\in D$. The element
$s_1=(h/4)(c+tc)$ is fixed and has image
$(h/2)(x+(B/2)y)$ since $B$ is even. Thus
$2s_1\in R^t$ and $\gamma(2s_1)=\beta(t^2,s_1)=-1$.
By \eqref{D:moving}, $\chi'(c+tc)^{h/2}=-1$, proving the claim.

For this $c$, \eqref{D:square} shows that $\tau^2(U_c)=\lambda^2 U_c$
for some primitive $2h$-th root $\lambda$. At least one of
$U_c\pm\lambda^{-1}\tau U_c$ is nonzero, hence a unit of $D_f$.
Its $\tau$-eigenvalue is $\lambda$ or $-\lambda$, both primitive
since $h$ is even. Its commutator with $T$ kills $\mu_{2h}$.
This exhausts all cases and proves Theorem~\ref{D:small}.

\paragraph{Two quantifiers in the examples.}
For $m=4$, the group of Theorem~\ref{D:family} has lattice rank three,
$|\Delta|=256$ and $p=5$. For its fixed extension the groups over the
unramified tower are
\[
 \begin{array}{c|ccc}
 b & 1 & 2 & 4\\ \hline
 \J_K(G) & C_2\times C_4^2 & C_2^2 & 1 .
 \end{array}
\]
Here $C_4^2$ denotes the product of two copies of $C_4$. Nevertheless
at each fixed $K$ in this table the largest possible exponent for the
same action, allowing a different finite kernel, is four by
Theorem~\ref{D:rootfree}. No single finite coefficient extension suffices
uniformly over the finite kernels for this action. By contrast,
Corollary~\ref{D:pers} gives an obstruction in rank four that survives
all sufficiently large extensions even with the finite kernel fixed.

\paragraph{Checks.}
The accompanying finite checks cover the $m=2$ group law, sample
elementary-divisor lists, the exceptional residue quadratic form,
and clock and shift matrix specializations of the two order-three
identities. These checks do not certify descent, commutator
nonmembership, or the infinite family.

\section{Scope and comparisons}

The finite-data assertion holds for arbitrary coefficients. The explicit
finite test needs the roots of unity for $S$ and commutativity of $S$.
The optimum in Theorem~\ref{D:rootfree} is uniform over finite kernels. For a fixed kernel and action we have no general small-field formula without the root hypothesis. The dimension theorem for general $S$ uses sufficiently large
coefficients. Formula \eqref{D:formula} prevents removing that condition
even for abelian actions. In particular the threshold over splitting
fields is not a threshold over the ground field. We do not settle the
noncentral $p$-primary problem, a full classification of nonabelian
Sylow groups, or arithmetic existence.

The first edition of \cite{D:RU} gives the open-centre case and, for
abelian Sylow subgroups over splitting coefficients, a product of cyclic
groups from modular Clifford pairings. The calculation here uses rational
simple factors of prime-to-$p$ subgroups. Their twist stabilizers retain
the arithmetic shift $Y/Z$ that disappears on splitting. The proof of the
dimension theorem for nonabelian groups uses two different corners
according as a simple factor is fixed or moves. The rank-three
open-centre criterion of \cite{D:Inertia} concerns absolute norm injectivity
and a Laurent completion. The one-dimensional problem in \cite{U:RW}
and the Wedderburn decomposition for a finite group acted on by
$\Z_p^d$ in \cite{U:For} have different hypotheses.

The norm and commutator calculation in Section 3 is related to the
graded division algebra description in \cite[Theorem 3.4]{U:HW}.
We need only the leading terms of products of commutators of constants
in a specific corner, which we calculate directly. The cyclic
formula in Lemma~\ref{D:triple} is a homogeneous version of
\cite[Proposition 3.3]{D:Fryer}. Its use here requires nonvanishing in
a root-of-unity division algebra with an arbitrary central product.
No fixed-field generation result is used.

\beginpaperpart{Integral existence at the prime two}

\section{Statement and arithmetic normalization}
Let \(K\) and \(\mathcal L\) be totally real, with
\(\mathcal L/K\) Galois and finite over the cyclotomic
\(\Z_2\)-extension \(K_\infty\). Put \(G=\Gal(\mathcal L/K)\),
\(r_K=[K:\Q]\). Write \(\Gamma_K=\Gal(K_\infty/K)\). Choose a
central open subgroup \(\Gamma_0\) of a procyclic lift of
\(\Gamma_K\); such a lift is obtained by lifting a generator
in a pro-\(2\) Sylow subgroup, and a power centralizes the finite
kernel. Put \(R_0=\Z_2[[\Gamma_0]]\), \(\Lambda=\Z_2[[G]]\),
and \(\mathcal Q=\operatorname{Frac}(R_0)\otimes_{R_0}\Lambda\).
Let \(S\) contain the archimedean places, the dyadic places, and
all ramified places, with finite part \(S_f\). Define
\[
 C^+=R\Gamma(\Gal(K_{S_f}/\mathcal L),\Q_2/\Z_2)^\vee,\qquad
 C=\tau_{\ge-1}R\Gamma(\Gal(K_S/\mathcal L),\Q_2/\Z_2)^\vee.
\]
Omitting a real place imposes splitting at it. Pontryagin duals
are in nonpositive degrees with the derived quotient action.
The boundary convention sends an injective lattice endomorphism
to its positive cokernel class. In the Artin convention, the
\(\rho\)-coordinate of the prescribed analytic data \(\Phi_S\)
interpolates \(L_S(1-m,\rho)\) for positive even \(m\), under the
evaluation obtained from \(g\mapsto\rho(g)\bar g\), where \(\bar g\)
is the cyclotomic image. No inverse-character convention is used.

\begin{thm}\label{Dy:exist}
There is \(z\in K_1(\mathcal Q)\) with
\[
                    \nr(z)=\Phi_S,\qquad \partial z=-[C].
\]
The normalized class \([2]^{-r_K}z\) has boundary \(-[C^+]\)
and analytic coordinates \(2^{-r_K\dim\rho}\Phi_{S,\rho}\).
\end{thm}

\emph{Strict and ordinary complexes.}
By continuous Shapiro, \(C^+\) is derived base change of the
trivial module along the quotient from the strict global Galois
group of \(K\). Restricting to an open subgroup uses the finite
coset decomposition of the free resolution, and deflation by a
finite normal subgroup uses associativity of derived base change.
These give the strict complexes of the corresponding towers.
For finiteness, restrict to an open pro-\(2\) Sylow subgroup of
\(G\), with fixed field \(F\). The degree \([F:K]\) is odd.
Schmidt's Theorems 1 and 5 \cite{Dy:schmidt} give the strict finite
free pro-\(2\) resolution of the trivial module in degrees
\(0,1,2\), with Euler characteristic zero. Inflation applies
over the finite Galois \(2\)-subextensions of \(\mathcal L/F\):
the conjugate compositum of any allowable pro-\(2\) extension
there is again pro-\(2\) over \(F\). Direct limits with discrete
coefficients give the comparison over \(\mathcal L\).
The cohomology of the strict dual is \(X^+\) in degree \(-1\)
and \(\Z_2\) in degree \(0\), by weak Leopoldt, in Schmidt's
Proposition 4.3. Euler characteristic zero implies
\(R_0\)-torsion of \(X^+\). Induction back and the coset-average
splitting (the index is odd) exhibit \(C^+\) as a direct
summand of a perfect complex over \(\Lambda\).

Schmidt's Theorem 2 gives the ordinary-to-strict kernel as a
free pro-\(2\) product of real inertia groups. Its
abelianization is the completed \(\mathbf F_2\)-permutation
module of real places: this follows by testing maps to finite
abelian modules. In the five-term sequence over \(\mathcal L\),
\(H_2\) of the strict group vanishes by Proposition 4.3 and
Pontryagin duality. The coinvariants of the permutation module
are one copy of \(\Lambda/2\) for each real place of \(K\),
because its decomposition group in the tower is trivial.
This computation over the Sylow subgroup is equivariant with
the original local maps, so it proves the exact sequence
over \(G\). Equivalently there is a triangle
\[
 (\Lambda/2)^{r_K}[1]\longrightarrow C
       \longrightarrow C^+\longrightarrow(\Lambda/2)^{r_K}[2].
\]
In particular \(C\) is perfect and
\begin{equation}
                       -[C]=-[C^+]+r_K\partial[2].              \tag{1}
\end{equation}

For clarity, the compact-support convention gives the same
truncation here. Apply Lim's duality
\cite[Theorems 4.2.5--6 and \S5.3]{Dy:lim} to
\(\Lambda^\#(1)\), using ordinary local cochains away from
infinity. If \(D_T\) and \(D_o\) are the compact-support models
using Tate and ordinary cochains at real places, respectively,
then \(D_T[3]\) is the full ordinary global dual. The real action
on \(\Lambda^\#(1)\) is by the sign. Ordinary and Tate \(H^0\)
both vanish and positive cohomology agrees. The difference triangle
is \(D_o\to D_T\to J[-1]\), with \(J\) the cone of ordinary to
Tate real cochains. The map \(H^0(D_T)\to H^{-1}(J)\) is dual to
the restriction in degree three from the global group to the
real groups. It is an isomorphism: the finite-coefficient high-degree localization theorem
\cite[Theorem 1.2.1]{Dy:conrad}, followed by direct limits,
gives the assertion at finite layers and over the tower. Also \(H^1(D_T)=0\) by weak
Leopoldt, and \(H^{\le0}(D_o)=0\) from the ordinary cone
(the map of degree-zero invariants to the finite local
invariants is injective). The map \(D_o[3]\to D_T[3]\) thus
identifies the former with the specified truncation. This
argument does not treat the untruncated dual as perfect.

\emph{The abelian ratios.}
Choose \(y\) with \(\partial y=-[C^+]\), using
\cite[(4.2)]{Dy:jn}. For each open \(V\) let \(y_V\) denote the
restricted and abelianized determinant, let \(\lambda_V\)
be the abelian pseudomeasure divided by \(2^{[\mathcal L^V:\Q]}\),
and put \(u_V=\lambda_V/y_V\). Then
\begin{equation}
                  u_V\in\Z_2[[V^{\rm ab}]]^\times .             \tag{2}
\end{equation}
Indeed the open base is totally real, \(V'\) is finite, and a
finite abelian extension with its cyclotomic tower is the setting
of Kurihara's Theorem 4.1 \cite{Dy:kurihara}. Away from \(2\) one
compares the length of the ordinary module minus the trivial
module at the height-one discrete valuation rings of the
abelian algebra, after splitting coefficients if necessary.
The strict and ordinary modules agree there. At the central
prime \((2)\) the trivial module disappears and each of the
ordinary and strict complexes has only its class module. Their
difference is \((\Lambda_V^{\rm ab}/2)^{[\mathcal L^V:\Q]}\),
by (1), so the ratio of determinant lines is the stated power
of \(2\). A module which is the sole cohomology of a perfect
complex has a finite projective resolution here, so this is
also the comparison at the nonnormal prime. Intersect the two
localizations coefficientwise, for both the ratio and its
inverse. This proves (2) directly from the cohomological
comparison, without using the stronger compact-support
identification above.

Adding a finite prime \(v\notin S\) replaces \(y\) by
\(y[1-q^{-1}f]\), with \(q=Nv\) and arithmetic Frobenius \(f\).
Schmidt's tame free product and the five-term sequence give
the new kernel in \(X^+\) as the induced \(\Z_2(1)\) on the
decomposition group \(\overline{\langle f\rangle}\).
Its presentation is multiplication by \(1-q^{-1}f\):
evaluation \(f\mapsto q\) imposes exactly the tame relation,
and a positive central power of \(f\) proves regularity of
this element. The analytic abelian determinants acquire
the same Euler factor. Thus the ratios \(u_V\) do not change.

\section{Transfer and the auxiliary prime}
For an open normal abelian \(H\subseteq G\) with \(Q=G/H\)
a finite \(2\)-group, let \(V\) denote the inverse image of
\(U\le Q\). Write \(R_H=\Z_2[[H]]_{(2)}\), with central
localization, and \(\mu\) for the subgroup-lattice M\"obius
function. Ritter--Weiss \cite[Theorem, p.~2]{Dy:rw} in its
totally real, normalized formulation gives
\begin{equation}
                 \sum_{U\le Q}\mu(1,U)\ver_{V,H}\lambda_V
                   \in\tr_Q R_H .                             \tag{3}
\end{equation}
The theorem is stated for a fixed prime, and applies after
projection to the totally real quotient. Its smoothed version
has a common transferred factor \(1-h\) with nontrivial
cyclotomic image. A positive central power of \(h\) shows
\(1-h\) is an invariant unit after central \((2)\)-localization:
the reduction of \(1-h^m\) in the Laurent-series field is
nonzero. This proves (3) without choosing new cusps.

\begin{lem}[Auxiliary prime]\label{aux}
Let \(F\) be totally real, let \(D/F\) be a totally real odd-degree
cyclic extension with group \(\Delta\) (possibly trivial), and
fix a character \(\eta\), with unramified coefficient ring
\(O=\Z_2[\eta]\), residue field \(k\), and
\(B_0=k((T))\), \(T=\gamma-1\) in the cyclotomic direction.
For every sufficiently large \(h\) there is a totally real cyclic
extension \(E/F\) of degree \(2^h\), split at the old \(S\), fully
ramified at one new prime \(v\), and unramified elsewhere.
The normalized \(\eta\)-pseudomeasure of \(DEF_\infty/F\),
after \((2)\)-localization and reduction, has order \(d\) in
\(B_0[X]/(X^{2^h})\), where \(X=\sigma-1\) for a generator
of \(\Gal(E/F)\). The integer \(d\) is independent of \(h\).
\end{lem}

\emph{Proof.}
Use \(N(g)=\bar\eta(g)\bar g\), and \(M=N^{-1}\), as
one-dimensional characters over \(B_0\). Here the cyclotomic
projection acts by its group-ring unit. Let \(\mathscr G\)
allow real ramification and \(\mathscr G^+\) impose real
splitting. Define
\[
 W=\ker\bigl(H^1(\mathscr G,N)\to\!\bigoplus_{w\mid\infty}H^1(F_w,N)\bigr),
 \quad
 V_0'=\ker\bigl(H^1(\mathscr G,M)\to\!\bigoplus_{w\in S_f}H^1(F_w,M)\bigr).
\]
Real inertia acts trivially on \(N\), so \(W=H^1(\mathscr G^+,N)\);
put \(d=\dim W\). At a newly added odd prime the unramified
character on both modules has Frobenius with cyclotomic image
of infinite order. The Frobenius-minus-one operator is invertible
over \(B_0\), on the unramified and tame inertia terms (the
mod-\(2\) tame twist is trivial). The local complexes are therefore
acyclic over \(B_0\), as is their unramified part. Equivalently
Schmidt's free-product description for adding that prime
has induced tame terms killed by the same operator. Hence
adding such a prime changes neither of the indicated spaces.

We give the coefficient comparison explicitly. On
\(k[[T]][\Gal(E/F)]/(T^i)\), first restrict to \(D\), where \(\eta\)
is trivial and the remaining action factors through the strict
pro-\(2\) quotient. Apply Schmidt's inflation theorem there.
Return to the \(\eta\)-part by the odd group idempotent;
higher \(\Delta\)-cohomology vanishes by averaging.
The tensors of the strict resolution are identified with dual
cochains by tensor--Hom adjunction, first on these finite
modules, then on the lattices. The finite cohomology groups
satisfy the Mittag--Leffler condition. Cochains on a compact
domain with values in \(k((T))\) have uniformly bounded
denominators, so inverting \(T\) commutes with taking the
continuous cochains and then cohomology. The comparison is
natural at \(X=0\) and \(X^2=0\). Thus the transpose of the
reduced strict presentation computes the character
\(N(g)(1+X)^{\tilde a(g)}\), where \(\tilde a\) is the cyclic
character of \(E\). In the localized integral group ring the
degree-zero differential splits onto its target, since the
trivial module has vanished. The remaining perfect complex is
a square two-term free presentation (both ranks agree after
rationalization), and (2) identifies its determinant up to
a unit with the normalized pseudomeasure. On reduction at
\(X=0\), its minimal presentation has size \(d\).

We also have \(\dim V_0'=d\). Here is the real-place rank
calculation. If \(b_i=\dim H^i(\mathscr G,N)\), \(t\) is the
rank of restriction of \(H^1(\mathscr G,N)\) at infinity, and
\(r=[F:\Q]\), then \(b_1=b_2\) by the global Euler formula:
real action is trivial and \(H^0\) has rank zero.
On the finite \(T^i\) quotients the perfect Cartier pairing
is the absolute trace of the coefficient of \(T^{i-1}\)
in the product, and the adjoint transitions are multiplication
by \(T\). Thus finite Poitou--Tate with Tate cohomology at the
real places passes to ranks. More explicitly, finite-level
lengths differ from \(i\) times lattice ranks by \(O(1)\),
using the exact sequence for multiplication by \(T^i\) and
finite generation of the lattice cohomology (finite
reduction and compact Nakayama). The same holds for images
and kernels by Smith form. Finite-place \(H^0,H^2\) and global \(H^0\) have rank zero; their finite-level terms have bounded
length. The real Tate groups in degrees \(1,2\) have rank
\(r\). Exactness and duality \cite[Theorems 4.2.5--6]{Dy:lim}
give rank \(b_2-r\) to the everywhere locally trivial part of
\(H^1(\mathscr G,M)\). The local image of \(V_0'\) at infinity
is the annihilator of the real image of \(H^1(\mathscr G,N)\),
of rank \(r-t\). Their sum is \(b_1-t=d\).

Enlarge \(S\) temporarily to kill the \(2\)-part of the
\(S\)-ideal class group (add odd primes representing
generators). This does not change the localized spaces just
described, nor the final ratios by the Euler-factor calculation. At the primes added in this preliminary enlargement the eventual auxiliary field splits, so the corresponding local Euler factors in the normalized abelian pseudomeasure reduce to cyclotomic units in the localized truncated ring. Thus they do not affect its order in the auxiliary variable.
For \(\beta\in W,\alpha\in V_0'\), choose cocycles and a
bilinear cochain \(c\) with \(dc=\beta\smile\alpha\).
Indeed the cup product is locally zero at every old place:
\(\beta\) is strict and \(\alpha\) is locally zero at the finite
places. For the trivial twist \(B_0(1)\) in characteristic \(2\)
the localization kernel in \(H^2\) is zero by Poitou--Tate:
its dual is the everywhere locally trivial unramified
quadratic character space, killed by the choice of \(S\).
The statement extends from finite trivial coefficients to
\(k[[T]]\) by inverse limits and then to \(B_0\).
Bilinearity follows by choosing the primitives on pairs of bases.

Let \(a\) be the reduction of a cyclic character for \(E\)
splitting at the old \(S\). A lift of a strict class \(\beta\)
to the first-order deformation would have form \(\beta+Xb\)
with \(db=a\smile\beta\) and \(b=0\) on real inertia.
The \(2\)-cocycle \(b\smile\alpha+a\smile c\) is locally
trivial at all old places. At \(v\), write
\(\alpha=dx\) for \(x=\alpha(g)/(M(g)-1)\), with \(g\) an
arithmetic Frobenius. Subtracting \(d(b\smile x)\) gives
\(a\smile(c+\beta\smile x)\). The second factor is
unramified. A ramified character \(a\) with nontrivial
inertia pairs nontrivially with the unramified line under
local duality. Reciprocity forces
\begin{equation}
       c(g)+\beta(g)\frac{M(g)\alpha(g)}{M(g)-1}=0
         \qquad(\alpha\in V_0').                              \tag{4}
\end{equation}
Here the factor \(M(g)\) is from the cup convention.

To choose one prime for all pairs, let \(J_0\) be a finite
Galois extension containing \(D,\mu_{2^h}\) and \(2^h\)-th roots
of the \(S\)-units. It is unramified outside the old \(S\).
For a prime split in it, the ordinary ray group modulo \(v\)
with the old \(S\) split has \(2\)-part that of the residue group
modulo \(S\)-units; it has a quotient \(C_{2^h}\). Its ray field
therefore provides the required \(E\), fully ramified there.
Write \(H_*=\Gal(F_S/J_0F_\infty)\). Choose \(g\) mapping
trivially on \(J_0\) and with infinite cyclotomic image. Its
image in \(\Gal(J_0F_\infty/F)\) is central and acts by the
scalar \(u=N(g)\), or \(u^{-1}\), neither equal to \(1\).
Thus the quotient has zero \(H^1\) for both coefficients
(compare a cocycle on \(gz\) and \(zg\)). Restriction of both
spaces to \(H_*\) is injective. Choose \(s_i,t_i\in H_*\)
such that the evaluation columns of bases \(\bm\beta\)
and \(\bm\alpha\) at \(s_i,t_i\), respectively, form
bases. Replacing \(g\) by \(g\prod_i[g^{n_i}s_i g^{-n_i},t_i]\)
does not change the two cocycle values at \(g\). Expanding
\(dc=\beta\smile\alpha\) on the commutators adds to the matrix in
(4) the sum
\[
 \sum_i\left(u^{n_i}\bm\beta(s_i)\bm\alpha(t_i)^t
       +u^{-n_i}\bm\beta(t_i)\bm\alpha(s_i)^t\right).
\]
In the determinant as a Laurent polynomial in \(z_i=u^{n_i}\)
the coefficient of \(\prod_i z_i\) is the product of the two
basis determinants, hence nonzero. Specialize on the infinite
sets of powers of \(u\) to obtain an invertible matrix.
Invertibility is open, so Chebotarev in a finite quotient gives
a prime with this property, with its Frobenius representative
chosen in the required open coset. It is split in \(J_0\).
When \(d=0\) only the splitting condition is needed.
Equation (4) now makes the first-order obstruction map
injective, and equality of dimensions makes it an isomorphism.
For the minimal presentation \(XU_1+O(X^2)\) this says
\(U_1\) is invertible. The determinant has order \(d\) when
\(2^h>d\), proving the lemma.

\section{Integral transfer}
We give the determinant and cancellation steps in a form that
keeps the sign at \(2\). If \(Q\) acts on a commutative ring
\(R'\), consider equivariant arrays \(x_U\in (R')^U\) on its
subgroups, with
\[
        a_J(x)=\sum_{U\ge J}\mu(J,U)x_U
         \ \in\ \tr_{N_Q(J)/J}(R')^J.                         \tag{5}
\]
These are the fixed-point arrays of virtual \(Q\)-sets with
equivariant additive \(R'\)-labels. Indeed M\"obius inversion
counts exact stabilizers, and a trace preimage labels an
orbit \(Q/J\). Direct sum, formal subtraction, and Cartesian
product show closure under addition and multiplication.
When \(R'\) is finite free over a fixed discrete valuation
ring, a coordinatewise unit array in (5) has its inverse
there as well. The congruence lattice contains \(|Q|\)
times the full invariant lattice; multiplication has the
same determinant on both lattices, and a coordinatewise
unit gives unit determinant.

Let \(C\triangleleft D_0\) with \(Q=D_0/C\) a finite
\(2\)-group, initially all finite. For a square integral
matrix over \(O[D_0]\), with \(O\) unramified and Frobenius
\(\varphi\), denote its abelianized restriction determinants
by \(b_V\). The array
\begin{equation}
                 x_U=\varphi^{\log_2|U|}\ver_{V,C}b_V           \tag{6}
\end{equation}
satisfies (5). To prove it, quotient by \(C'\).
Expand the coefficient entries into sums of Teichm\"uller
monomials, with repeated summands distinguished. In the
restriction determinant a term is a permutation of the
positions \((i,q)\) with a chosen monomial on each arrow.
The product of labels is equivariant for right translation
of \(q\). A term fixed by \(U\) descends to a term of the
restriction to \(V\). A labelled arrow over a \(U\)-orbit
contributes the \(|U|\)-th power of its Teichm\"uller
coefficient and the transfer of its group label: this is
the product \( \prod_{u\in U}r_{\bar v u}^{-1}vr_u\) in
\(C^{\rm ab}\), with \(r_u\) coset representatives and \(v\)
the descended arrow. The first contribution is precisely
the Frobenius in (6).
For a term with stabilizer \(P_0\le Q\), let \(E_-\)
be the \((-1)\)-eigenspace of its permutation in the
real permutation representation. Its sign on \(U\)-orbits
is \((-1)^{\dim E_-^U}\) since the orbit sums span the fixed
subspace. This sign is the fixed-point mark of
\(1-\chi_{P_0}(S(E_-))\), using a finite equivariant
triangulation of the sphere (including the empty fixed
sphere). Induce this virtual labelled set from \(P_0\) to
\(Q\) and sum over term orbits. This proves (6) with signs,
not merely modulo \(2\). Finite sums approximate all
coefficients. For an open central torsion-free procyclic
subgroup, pass through its finite quotients; coset
representatives on \(C/\Gamma_0\) can be chosen equivariantly
since a stabilizer changing a representative by a central
torsion-free element has to fix it. Trace preimages pass
to the limit by compactness. To localize, clear central
denominators in the matrix and divide in the array ring
by (6) for the scalar denominator. Its array is a unit:
the coefficient residue substitution is a positive
\(2\)-power substitution of the cyclotomic variable,
hence injective.

Now take \(G=\Delta\times\mathcal P\) with \(\Delta\) odd
cyclic and \(\mathcal P\) pro-\(2\). Let \(H\) be open
normal abelian containing \(\Delta\).
For \(U\le Q=G/H\) set
\[
 X_U=\ver_{V,H}u_V,\qquad Y_U=\ver_{V,H}y_V,\qquad
 Z_U=X_UY_U .
\]
The array \(Y\) satisfies (5) after localization. Indeed the
localized coefficient ring is a product of local rings
indexed by the unramified odd character components.
Modulo \(2\) its finite \(2\)-group-kernel augmentation
ideal is nilpotent, with quotient the cyclotomic field.
The strict complex has a square free presentation there;
\(y\) is its determinant class times a local integral
\(K_1\)-class, hence is represented by a square integral
matrix after stabilization. Apply (6) over \(\Z_2\) leaving
\(\Delta\) as part of the group ring; evaluation at an
odd character gives exactly the corresponding Frobenius.
By (3), \(a_1(Z)\) is a trace.

Induct on \(|Q|\) over all towers of this type. For \(J>1\)
with inverse image \(W\), apply induction to
\((N_G(W)/W', W/W')\), and compose with \(\ver_{W,H}\).
The strict restriction and deflation used above make the
abelianized ratios agree; for subgroups containing \(W\),
their abelianizations already kill \(W'\).
Only \(J\triangleleft U\) contribute to \(\mu(J,U)\):
in a finite \(2\)-group the lower subgroup must be an
intersection of maximal subgroups in the upper group.
Consequently this proves (5) for \(X\) at every \(J>1\).
Expanding the exact-stabilizer terms, one obtains modulo
the trace ideal
\[
 a_1(XY)=Y_1a_1(X)+X_1a_1(Y)-a_1(X)a_1(Y).
\]
Terms from two nontrivial stabilizers whose intersection is
trivial are already traces on the product orbit. Therefore
\begin{equation}
                          Y_1a_1(X)\in\tr_Q R_H .              \tag{7}
\end{equation}
Replacing \(y\) by another lift changes \(a_1(X)\) modulo
the trace by multiplication by an invariant unit: apply
the same identity to the array for the integral unit ratio
(from (6)), or its inverse. Thus trace membership is
independent of this choice.

We remove the multiplier in (7). Fix an odd character
component \(\eta\), and take the auxiliary cyclic group
\(A=C_{2^h}\) of Lemma~\ref{aux}. Its field is disjoint
from the old tower because it is fully ramified at a new
prime unramified there. Apply (7) with \(G\times A\),
\(H\times A\). When \(A\) is augmented, the boundary lift
becomes a lift for the old tower with the new prime in
\(S\). By the Euler-factor comparison and the preceding
unit invariance this recovers the same trace-membership
test. Denote the augmented-family multipliers before
augmentation by \(Y_{h,1}\).
In the fully abelian cyclotomic-\(A\) quotient, modulo \(2\),
this is the \(|Q|\)-th power of the corresponding
determinant of \(y_h\): restriction amounts to tensoring
with the regular representation of \(Q\), which in
characteristic \(2\) has a filtration of trivial
one-dimensional factors. By (2) and Lemma~\ref{aux},
its \(X\)-order is \(|Q|d\).

Choose \(2^e\) killing \((H\cap\mathcal P)/\Gamma_0\),
and let \(R_* = O[[\Gamma_0]]_{(2)}\) on the chosen component.
Then \(Y_{h,1}^{2^e}\) reduces modulo \(2\) to a scalar
in \((R_*/2)[A]\), with order \(D=2^e|Q|d\).
Indeed Frobenius sends the old coefficient group elements
to \(\Gamma_0\), and the scalar embeds in the abelian
cyclotomic-\(A\) coefficient field; thus the computed
order detects its first coefficient. Take \(2^h>D\).
Lift the scalar to \(c_h\in R_*[A]\). The trace quotient
of the invariants is killed by \(|Q|=2^s\), so (7)
implies that \(c_h^s\) annihilates the class of \(a_1(X_h)\):
the discrepancy from \(Y_{h,1}^{2^e}\) is twice an
invariant, and its \(s\)-th power acts by zero on that class.

The equivariant coset basis splits the trace quotient into
orbit components \(R_*[A]/2^b\), with \(2^b\) the
stabilizer order. For \(b>0\) and \(m_h=2^{h-b+1}\),
there is a map to \((R_*/2^b)[X]/X^{m_h}\) sending
\(\sigma\) to \(1+X\): the nonconstant coefficients
of \((1+X)^{2^h}-1\) below \(m_h\) are divisible by
\(2^b\). The multiplier has order \(sD\) modulo \(2\).
Thus a class annihilated by it is divisible by \(2\)
in degrees below \(m_h-sD\). Dividing there by \(2\)
and repeating gives zero in degrees below \(m_h-bsD\).
For large \(h\) its constant term is zero, which is
exactly augmentation of \(A\). Localized divisibility
of each orbit coefficient descends to the integral
ring since the central localization detects powers of \(2\).
This finishes the induction and proves
\begin{equation}
                  \sum_{U\le Q}\mu(1,U)\ver_{V,H}u_V
                     \in\tr_Q\Z_2[[H]].                        \tag{8}
\end{equation}
No compatibility of the auxiliary fields as \(h\) varies
is used. Only augmentation to the one fixed old tower is used.

\section{The integral determinant and passage to the tower}
\emph{Finite \(2\)-groups.}
Let \(P_2\) be finite. Suppose a Galois-equivariant
multiplicative character datum \(a\) admits the unit \(u_V\)
on each \(O[V^{\rm ab}]\) with the induction rule
\(a(\operatorname{Ind}_V^{P_2}\chi)=\chi(u_V)\) for linear
\(\chi\). Suppose also (5) for the arrays (6) made from these
units whenever \(1\ne C\triangleleft D_0\le P_2\).
We show \(a\) is an integral determinant. Lift
\(u_{P_2}\) to an integral unit and divide by its
determinant, so \(u_{P_2}=1\); (6) preserves the hypotheses.

For \(1\ne g\in P_2\) set \(C=\langle g\rangle\),
\(D_0=C_{P_2}(g)\), \(Q=D_0/C\). Apply (5) in this
case, where the action on \(O[C]\) is trivial. Let
\(\sigma\) be twisting by the sign of \(C/C^2\).
In the array ring \(\mathcal B\) from (5) one has
\[
           \tfrac12\log\bigl(x^2/(x\sigma(x))\bigr)\in\mathcal B.
\]
Indeed \(\sigma-1\) is \(-2\) times the coefficient
projection onto \(C\setminus C^2\), and that projection
preserves (5). The logarithm series divided by \(2\) has
termwise \(2\)-adic valuations at least \(n-1-v_2(n)\).
After evaluation it is the projection of \(\log x\) onto
the nonsquare coset. For \(\mu(1,U)\ne0\), \(U\) is
elementary abelian. In this central case
\(\ver(v)=v^{|U|}\); if that element generates \(C\)
then \(v\) generates \(V\), forcing \(|U|=2\) unless
\(U=1\). The coefficient of \(g\) in the trace condition
thus yields
\[
 [g]\log u_C-
    \sum_{t^2=g}\varphi([t]\log u_{\langle t\rangle})
                 \ \in |Q|O.
\]
Define \(Z\) in the coefficient-field span of conjugacy
classes by \(\chi(Z)=\log a(\chi)\). Character inversion
and the induction identity give
\([g]\log u_C=|C_{P_2}(g)/C|Z_{[g]}\).
A conjugacy class of a square root \(t\) contributes
\(|C_{P_2}(g)|/|C_{P_2}(t)|\) roots.
With \(\Psi(b[t])=\varphi(b)[t^2]\), it follows that
\((1-\Psi/2)Z\) belongs to the integral image in the
conjugacy-class module of the kernel of abelianization.
At the identity the integrality follows by augmentation
zero, and the vanishing of the abelianized image follows
from \(u_{P_2}=1\). This kernel is generated integrally by
differences of group elements with the same abelian image.
By Chinburg--Pappas--Taylor
\cite[(3.2), Lemma 3.2, Theorem 3.16]{Dy:cpt}, the group
logarithm supplies an integral unit \(v\) in one plus that
kernel with \((2-\Psi)\phi(\log v)=(2-\Psi)Z\), where
\(\phi\) projects to conjugacy classes. On the augmentation
kernel \(\Psi\) is nilpotent, so division by its determinant
removes all logarithms. Now descend on the orders of
subgroups: for \(C<P_2\), choose \(C\triangleleft D\)
of index \(2\). The known \(u_D=1\) forces augmentation
one for \(u_C\). Since its character values have logarithm
zero, \(u_C\) is torsion. The torsion theorem
\cite[Theorem 3.14]{Dy:cpt} in \(O[C^{\rm ab}]\) makes it a
group element. It is invariant under \(D/C\); if \(C\ne1\)
then \(u_C-1\) is a trace by (5), impossible for a
difference of distinct fixed basis elements. For \(C=1\)
augmentation suffices. Finite \(2\)-groups are monomial,
so this proves the determinant assertion.

\emph{Finite quotients.}
Set \(J_n=G/\Gamma_0^{2^n}\).
For a finite-image \(\rho\), let \(j_\rho(y)\) be the
determinant of \(g\mapsto\rho(g)\bar g\) evaluated at \(y\),
with its cyclotomic variable left formal. Central
denominators stay nonzero by finite-character twisting
and positive-power substitution.
The normalized analytic coordinate is defined by
Brauer induction from abelian interpolation. Independence
of the decomposition follows from Artin formalism at
positive even interpolation points and uniqueness of
the power series. Put \(D_\rho=j_\rho(\widetilde\Phi)/j_\rho(y)\).
For a linear induction from \(V\), this is the corresponding
evaluation of the unit \(u_V\) by change of coset basis
in the determinant, and by the matching normalization
of the Artin data. Brauer induction and monomiality of
elementary groups then express \(D_\rho\) as a product
of such units and their inverses. Thus \(D_\rho\) is an
integral power-series unit even when its two separately
written factors need not admit augmentation. Define
\(a_n(\rho)\) by cyclotomic augmentation of \(D_\rho\)
for \(\rho\) inflated from \(J_n\). These data are
Galois-equivariant and compatible under inflation.

On an elementary subgroup \(\Delta\times P_2\) of \(J_n\)
at \(2\), the inverse image is \(\Delta\times\mathcal P\).
The odd cyclic group lifts uniquely, since its inverse image
is an extension by a central procyclic \(2\)-group; the
odd lift commutes with the \(2\)-part. At each odd
character the groups \(\widehat C\triangleleft\widehat D\)
above \(C\triangleleft D\) satisfy (8) on their tower
quotient by \(\widehat C'\). Projection gives the
\(J=1\) instance of (5) for the finite units, and the
other instances follow by applying the same step in
the corresponding normalizers and composing transfer.
On odd-character coefficients transfer induces the required
Frobenius in (6). The finite \(2\)-group criterion thus
gives integral determinants on all elementary subgroups
at \(2\).

Choose an unramified coefficient field \(E_0/\Q_2\)
containing all odd roots of unity of order dividing
\(|J_n|\), with integers \(O\).
For an elementary subgroup at an odd prime \(\ell\),
write it as \(C_{2^a}\times H_o\), where the odd group
\(H_o\) is the product of an odd cyclic group and an
\(\ell\)-group. Its \(O\)-group ring is a product of
matrix rings over \(O\): the splitting roots are present
and the odd order is invertible. In each block the
irreducible character of \(H_o\) is induced from a
linear character of a subgroup. Evaluate its integral
unit in (2) in \(O[C_{2^a}]\) and put it in one
diagonal entry of the matrix block, leaving the others
equal to \(1\). This realizes the required determinant
on every block.

For the induction step over \(E_0\), the span of
inductions from the elementary subgroups at all primes
is an ideal of the representation ring by the projection
formula. If proper, it lies in a maximal ideal. The
character embedding in a product of rings of algebraic
integers is integral, so this maximal ideal is the
kernel of evaluation at some \(x\) followed by reduction
at a prime \(\ell\). Replace \(x\) by its \(\ell\)-regular
part, which has identical reductions of eigenvalues.
Put \(C=\langle x\rangle\), \(P_\ell\) a Sylow subgroup
of its centralizer and \(H=C\times P_\ell\).
Inducing a linear \(\theta\) on \(C\), inflated over
\(P_\ell\), has value
\[
 [C_{J_n}(x):H]\sum_{b\in B_x}\theta(x^b),\qquad
 B_x=\operatorname{im}(N_{J_n}(C)\to\operatorname{Aut}C).
\]
Sum the Galois conjugates over \(E_0\), with multiplicities
as in scalar restriction. Its Galois group \(A_x\) is
trivial for \(\ell=2\), and a \(2\)-group otherwise.
The coefficient multiplicity in the sum over \(A_xB_x\)
is \(|A_x\cap B_x|\), an \(\ell\)-unit, and so is the
centralizer index. Fourier inversion over the reduction
field (\(\ell\nmid|C|\)) shows some \(\theta\) gives
nonzero reduction. This contradicts maximal-ideal membership.
We obtain \(1=\sum_i\operatorname{Ind}_{H_i}^{J_n}\theta_i\)
with virtual \(E_0\)-characters \(\theta_i\).

Twist each known integral determinant on \(H_i\) by
\(\theta_i\), then include into \(O[J_n]\) and multiply.
For genuine summands use an invariant \(O\)-lattice,
and for negative summands use the inverse. On \(\rho\)
this produces the original datum, by applying it to
the projection formula identity for \(\rho\). This
determinant is coefficient-Galois invariant. Unramified
coefficient descent \cite[Theorem 1.5]{Dy:cpt} (the trace
is surjective and Frobenius lifts) gives an integral
determinant over \(\Z_2[J_n]\). Over this semilocal ring
the class is represented by a unit.

\emph{Restoring the cyclotomic variable.}
The maps \(\Lambda^\times\to\Z_2[J_n]^\times\)
are surjective because the central relation generating
the kernel belongs to the Jacobson radical. The subsets
of \(\Lambda^\times\) realizing the whole datum at level
\(n\) are nonempty, compact, and nested. Choose one unit
\(u\) in their intersection. For any fixed \(\rho\),
all its finite-order cyclotomic twists appear on some
finite quotient. They give all finite-order specializations
of \(D_\rho/j_\rho(u)-1\); those are zero. Weierstrass
preparation implies a nonzero integral series has only
finitely many zeros of this type; no interior accumulation
of the specialization points is assumed. Therefore the
two determinant series agree. These series detect the
reduced norm: over a splitting extension, prescribe the
scalar of \(\Gamma_0\), extend it to a cyclotomic
character and untwist; the resulting representation
factors through \(G/\Gamma_0\). This accounts for all
simple components. Hence \(z^+=y[u]\) has the normalized
analytic data and boundary \(-[C^+]\). Multiplying by
\([2]^{r_K}\) and using (1) proves the theorem.

\section{Scope and comparison}
Ritter--Weiss provide the analytic congruence, not the
integral common preimage with the real correction.
Kurihara proves the abelian case including \(2\).
The order-eight work of Roblot--Weiss \cite{Dy:roblot}
examines a localized congruence; the present theorem
imposes the integral relative boundary at the same time.
The auxiliary-prime and determinant method adapts the
odd-prime argument in \cite{Dy:prior}; here the real Selmer
conditions, integral permutation signs, and the torsion
step at \(2\) are used explicitly. The open-center
relative uniqueness theorem in Theorem~\ref{U:main}
applies to the same pair of invariants. The existence
theorem does not assert an arbitrary-dimensional result
or an integral finite-layer Tamagawa number conjecture.

\par\smallskip\noindent AI tools used: ChatGPT.
\end{document}